\documentclass[11pt,letterpaper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.2in,textheight=9.05in,centering,headsep=16pt]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs,tabularx,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks,linktoc=all,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdfauthor={Dian Shao and Luoyao Zhao},
  pdftitle={Finite-dimensional simple Lie algebras in characteristic two},
  pdfsubject={A proposed classification by binary sections, vector fields and exterior algebras},
  pdfkeywords={modular Lie algebras, characteristic two, absolute toral rank, simple Lie algebras}
}
\newtheorem{result}{Theorem}
\newtheorem{prop}[result]{Proposition}
\newtheorem{lem}[result]{Lemma}
\newtheorem{cor}[result]{Corollary}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\eps}{\varepsilon}
\newcommand{\firstminor}[1]{\textbf{#1.}\enspace\ignorespaces}
\newcommand{\minor}[1]{\par\medskip\noindent\firstminor{#1}}
\newcommand{\stag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\texttt{#1}}}

\title[Simple Lie algebras in characteristic two]
  {Finite-dimensional simple Lie algebras\\in characteristic two}
\dedicatory{A proposed classification by binary sections, vector fields and exterior algebras}
\author{Dian Shao}
\address[Dian Shao]{School of Science, Jimei University, Xiamen, Fujian, 361021, P. R. China}
\email{shaodian2017612@hotmail.com}

\author{Luoyao Zhao}
\address[Luoyao Zhao]{School of Mathematics and Statistics, Xinyang Normal University,
  \newline\hspace*{\parindent}Xinyang, Henan 464000, P. R. China}
\email{1095263830@qq.com}
\date{}

\begin{document}
\begin{abstract}
We propose a classification of finite-dimensional nonabelian simple Lie algebras
over an algebraically closed field of characteristic two. The nine families
represent every ordinary isomorphism class, possibly more than once.
At absolute toral rank two, there are exactly four classes, of dimensions
$3$, $8$, $14$ and $26$. The $26$-dimensional algebra has three nonzero roots,
each of multiplicity $8$.
\end{abstract}
\pdfbookmark[1]{Title, abstract and contents}{firstpage}
\maketitle
\begingroup
\small
\setlength{\baselineskip}{12.0pt}
\tableofcontents
\endgroup
\clearpage

\section{The family theorem and its meaning}\label{main}
Let $k$ be algebraically closed of characteristic two. Simplicity means ordinary nonabelian
simplicity. Write $P$ for the restricted closure of $\ad L$ in $\End_k L$ and $r$ for the
maximum dimension of a torus in $P$. A marking is an ordered basis of commuting idempotents of
such a maximum torus. It gives labels in $\Gamma=\mathbb F_2^r$. Identify the torus with
$T=\operatorname{Hom}_{\mathbb F_2}(\Gamma,k)$, write $X_b=X(b)$, $T_a=\ker a$ in $T$, and put
$H=L_0$. All Lie products are alternating, hence symmetric.

The restricted case for $p>7$ was treated by Block and Wilson \cite{bw}. Our standard of
comparison is the list of types in Premet and Strade \cite[Theorem~1.1]{ps}, following
\cite{psv}. For $p>3$ the alternatives are classical, filtered Cartan and, only for $p=5$,
Melikian. That theorem supplies no inference in characteristic two. Here we seek an exhaustive
family description with a converse. Allowing repetitions separates this problem from the
isomorphism problem for two sets of parameters.

In the full branch every nonzero label occurs. For distinct nonzero $a,b$ some $x\in L_a$
exchanges $L_b,L_{a+b}$ invertibly under $\ad x$. Such products are called mixed. Their
surjectivity gives a common block dimension $M$. For $U\le\Gamma$ of binary dimension $s\ge2$,
take the subalgebra generated by its nonzero blocks and then its unique simple quotient. Write
$M_s$ for the dimension of a surviving nonzero block, and $m=M_2$. The subspace $U$ is a plane
for $s=2$ and a three-space for $s=3$. All subscripts on $M$ refer to a general marking. The
reasons for these conventions are proved below.

\begin{result}[Family theorem, proposed]\label{recognition}
Every finite-dimensional simple $L$ over $k$ occurs up to ordinary isomorphism in the following
table, with the input conditions in the cited sections. Conversely, these constructions give
ordinary simple Lie algebras. The reduction column describes the route from a general marking of
the source. It need not be read off from an arbitrary choice of construction data.
\end{result}
\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.27}
\begin{tabularx}{\linewidth}{@{}cl>{\raggedright\arraybackslash}Xr@{}}\toprule
\textbf{No.}&\textbf{Reduction}&\textbf{Construction}&\textbf{Section}\\\midrule
1&$r=2$&Three cyclic lines, or a split composition algebra with the associated torus&\ref{sec}\\
2&Alternating support&Connected symplectic support with compatible plane products&\ref{front}\\
3&$M=m$&Matrices from composition products at basis labels&\ref{rowthree}\\
4&$m=1<M$&Two-dimensional local blocks, divergence-free fields, vector fields with forms, or scalar exterior spaces&\ref{rowfour}--\ref{scalar}\\
5&$m=2<M$&Vector fields $L(D,v)$&\ref{rowfive}\\
6&$m=4,\ M_3=6$&Fields over the dual numbers, local or global&\ref{six}, \ref{gluing}\\
7&$m=4,\ M_3=8$&Exterior spaces over the dual numbers&\ref{reverse}\\
8&$m=8,\ M=M_3=16$&Compatible local two-variable exterior spaces&\ref{local}, \ref{gluing}\\
9&$m=8,\ M>M_3=16$&Global two-variable exterior spaces&\ref{reverse}\\\bottomrule
\end{tabularx}
\end{center}

\minor{How to read the table}
Rows 2--9 have $r\ge3$ on the source side. Rows 3--9 use the full branch. In construction
formulas $r$ denotes the dimension of the input binary space. Separation of $j$ labels on
$E\subseteq T$ means that independent binary labels of that number restrict to $k$-linearly
independent functions on $E$. Group monomials satisfy $z_a z_b=z_{a+b}$ in the group algebra
$k[\Gamma]$. An exterior algebra is commutative in this characteristic, with each degree-one
generator of square zero. The operator $i_a$ is contraction by the label $a$ on a vector space
of directions. It squares to zero.

There are two uses of local data. In a gluing construction one transports mixed products by
isomorphisms of the nonzero blocks, then recovers the neutral action. In an exterior
construction the ambient product is fixed by an operator and a factor. One chooses subspaces
with specified leading terms and checks inclusion of their products. Neither construction takes
an arbitrary Lie bracket on the output as input.

\minor{Proof dependencies}
Section~\ref{sec} treats the smallest ranks of the envelope and gives the simple section
quotient. Section~\ref{front} proves the support dichotomy and constructs the alternating
family. Section~\ref{pre} transfers general position to the quotients. Section~\ref{rowthree}
settles the case in which the plane quotient loses no dimension. The scalar quotient argument is
in Sections~\ref{rowfour}--\ref{scalar}. Its lifting theorem also applies to the last three rows.

For the remaining cases Sections~\ref{pencil}--\ref{symbols} prove the coefficient alternatives
and determine the possible three-section sizes. Sections~\ref{rowfive} and \ref{six} recover
fields. Sections~\ref{line}--\ref{global} recover the exterior operator, including the common
choice of coordinates. Sections~\ref{reverse} and \ref{gluing} supply the converse constructions.

Two classification results enter the proof in Section~\ref{sec}. The result of Grishkov and
Zusmanovich \cite[Theorem~5.1]{gz} applies once a Cartan subalgebra of relative toral rank one
has been found in a simple algebra of absolute rank two. We use Elduque \cite[Theorem~2.11]{eld}
after constructing a unit and a nonsingular isotropic multiplicative norm. The remaining
sections use the resulting plane products.

\minor{Relation to earlier work}
Our $r$ is Strade's absolute toral rank \cite{str}. For a semisimple Lie algebra the adjoint
envelope used here is minimal and centreless \cite[\S2.2, especially (2.2.3) and
Definition~3]{survey}. A usual section includes the entire zero space. In Section~\ref{sec} we
instead generate $K_U$ from its prescribed nonzero spaces. The claims about its largest proper
ideal and the rank of its simple quotient require a separate argument.

Two results at rank three illustrate the role of the hypotheses. The seven-dimensional problem
at absolute rank three is studied in \cite{gga}. For a simple restricted algebra with a
triangulable Cartan subalgebra of toral rank three, Benitez, Payares Guevara and Quintero
Vanegas \cite[Theorem~3.5 and Corollary~3.6]{bpq} obtain equal nonzero weight dimensions and
exclude dimensions at most sixteen. Here $L$ is ordinary simple. Its restricted envelope $P$
acts on $L$ and may be strictly larger than $\ad L$.

The difference between presentations and isomorphism classes already occurs in dimension
fifteen. Grishkov, Guzzo Jr., Rasskazova and Zusmanovich \cite[Theorems~1 and~2, \S3.4]{ggrz}
identify the members of their two-parameter family with the same Skryabin algebra and exhibit a
thin decomposition at rank four. A single thin decomposition gives no general-position assertion
about a chosen marking. For computations with known examples over $\mathbb F_2$ see Eick and
Moede \cite{em}. Cushing, Stagg and Stewart \cite[\S\S2 and~5]{css} also obtain infinite
families, with absolute simplicity proved in Theorems~5.2 and 5.3 for the algebra or its derived
algebra as appropriate. Isomorphism classes over the prime field may merge after scalar extension.

A second comparison concerns the models themselves. The scalar alternating product in
Section~\ref{front} is a $J$-system product. The vector fields in Sections~\ref{rowfour},
\ref{rowfive} and \ref{six} have familiar full-direction specializations. The form and operator
constructions also have precedents. We give the identifications at the relevant formulas, since
they depend on the choice of volume, on which labels are retained and on the neutral projection.

\emph{Citation convention.} For a work listed with an arXiv version, locators refer to that
version unless specified otherwise. Linked four-character tags refer to the Stacks Project
\cite{stacks}.

\section{Tori, simple sections and the plane theorem}\label{sec}

The absolute toral rank here is the largest dimension of a subspace spanned by commuting
idempotents in the restricted closure of the adjoint matrices. We give two linear algebra facts
that will also remove a genericity issue in comparing markings.

\begin{prop}\label{moore}
For a restricted matrix Lie algebra $\mathfrak p$ acting faithfully on a finite-dimensional
space $W$, take $2^m\ge\dim W$. The maximum, over $x\in\mathfrak p$, of the dimension of the span of
$x^{2^m},x^{2^{m+1}},\ldots$ equals its toral rank. This maximum is attained on a nonempty open
set. Passing to the image on an invariant subquotient cannot increase rank.
\end{prop}
\begin{proof}
The first high power is semisimple by Jordan form. Write its eigenvalues in a binary basis
$\alpha_1,\ldots,\alpha_s$ of their span. It is a linear combination of $s$ commuting
idempotents recording binary coordinates. Those idempotents are independent since the
eigenvalues span. The first $s$ successive powers of two starting with this power span the
idempotents. The case $s=0$ is immediate. A dependence among the rows of the Moore matrix
\cite{moore} would give a nonzero additive polynomial of degree at most $2^{s-1}$ vanishing at
all $2^s$ binary combinations. Thus the span is a torus in $\mathfrak p$. Conversely take a
basis of commuting idempotents of a torus and combine them with binary independent coefficients.
The same calculation recovers that torus. Indeed simultaneous diagonalization gives a binary
matrix of eigenvalues of the idempotents with full column rank by faithfulness. Its row span
over $\mathbb F_2$ is the entire coordinate space. Minors detect maximal rank, and a lift of any
matrix on the subquotient has at least the dimension of the high-power span of its image, using
a common $m$.
\end{proof}

Let $L$ be simple and let a maximum torus of its adjoint envelope give full support. For
distinct nonzero $a,b$ assume some $x\in L_a$ exchanges $L_b,L_{a+b}$ invertibly by its adjoint.
For each $x\in L_a$, $a\ne0$, assume $(\ad x)^2$ has a single eigenvalue on each block, zero on
$L_0,L_a$. Fix $U$ of binary dimension $s\ge2$. Let $K_U$ be generated by its nonzero blocks.
\begin{result}\label{sectionthm}
There is a unique maximal proper ordinary ideal $J_U$ of $K_U$. The quotient is simple of
absolute rank $s$. In an algebraic family of such markings of $L$ with nonzero block dimension
$M$ fixed, its surviving nonzero block dimension is lower semicontinuous on the base.
\end{result}
\begin{proof}
The nonzero blocks have the same dimension and the mixed products are onto by exchange. The
neutral part is the sum of $I_a=[L_a,L_a]$ in $U$ by Jacobi. Moreover $I_{a+b}\subseteq I_a+I_b$
by expanding a bracket with one entry in $[L_a,L_b]$. Thus the $I_a$ on a basis suffice. All
nonzero blocks in $U$ are mixed products, so $K_U$ is perfect.

For fixed $a$ the choices exchanging each other pair form finitely many nonempty opens of $L_a$
with nonempty intersection. A sufficiently high power of two of such an adjoint is scalar on
each block by the spectral hypothesis, zero on the neutral block, and has binary kernel
$\{0,a\}$ on labels. The scalar function is additive by the derivation identity and
surjectivity. The Moore calculation of Proposition \ref{moore} recovers all binary functionals
killing $a$ on $U$. Varying $a$ supplies every binary functional since $s\ge2$. All ordinary
ideals are graded by interpolation. The diagonal operators just obtained act in the restricted
closure of the adjoints of $K_U$ on itself because their restrictions are linear combinations of
powers of the chosen inner derivations. A proper ideal cannot contain any whole nonzero block,
since exchanges then give all generators. Any two proper ideals $I,J$ have proper sum. Indeed
otherwise every $x\in L_a$ is $y+z$ with $y\in I\cap L_a$, $z\in J\cap L_a$. The square of $\ad
y$ has only eigenvalue zero on every block, since it kills the corresponding nonzero quotient
block modulo $I$. Thus on $K_U/J$ the action of $x$ would be nilpotent, contradicting an
invertible exchange there. The exchange descends invertibly because each of its two maps
preserves the ideal and their composition is an invertible endomorphism preserving the
intersection. Finite dimension now gives a largest proper ideal. Perfectness excludes an abelian
simple quotient.

The label derivations survive on the quotient, giving rank at least $s$. Here a label derivation
acts on the $b$-block by a scalar additive in $b$. The binary ones just constructed are
commuting idempotents. Independence on the quotient follows because every nonzero block
survives. For the upper bound let $\mathfrak q$ be generated restrictively by $\ad K_U$ in the
original envelope. It commutes with the $(r-s)$-torus annihilating $U$, which kills $K_U$.
Choose a lift in $\mathfrak q$ of a general element of the quotient envelope. By Proposition
\ref{moore} the torus of its high powers maps onto a torus of the full quotient rank. Inside
that torus select idempotents with independent images of the required dimension. Together with
the annihilating torus they give a torus of dimension at most $r$. This proves the reverse
inequality even if the whole lifted torus has a nontrivial kernel.

We record the generality of this bound. For \emph{any} subalgebra $K\subset L$ annihilated by an
$e$-torus of $P$, and any ordinary ideal $J$ in $K$, the restricted closure of $\ad K$ in $P$
acts on $K/J$ with image exactly its adjoint envelope. Indeed taking brackets and squares
commutes with the map on the stabilizer of the pair $J\subseteq K$, and the images of the
generators are all the inner actions. The lifted torus argument gives $\operatorname{TR}(K/J)\le
r-e$ if $K/J$ is simple. It uses no exchange or spectral condition on $K$.

For the last assertion choose $0\le q<M$. On the product of relative Grassmannians of $q$-planes
$W_a\subset L_a$ over the base impose
\[
 [L_a,W_b]\subset W_{a+b}\qquad (a,b\in U\setminus\{0\},\ a\ne b).
\]
The weight projectors are polynomial in the marked idempotents and of constant rank, hence give
vector bundles. Each condition is the vanishing of a map to a quotient bundle, so the locus is
closed and has closed image $Z_q$ by projectivity. For the Grassmannian functor and properness
see \cite{stacks}, Tags \stag{089R} and \stag{01WC}. Locally on the base, the Pl\"ucker image
consists of lines through decomposable $q$-vectors. For $q>0$ and $w\ne0$, decomposability is
the closed rank condition $\dim\ker(v\mapsto v\wedge w)\ge q$. Indeed, extending $q$ independent
kernel vectors to a basis shows that their wedge divides every term of $w$. The inverse on each
nonzero Pl\"ucker chart is obtained by row reduction. For $q=0$ the fibre is a point. Such a
tuple gives an ideal with the indicated nonzero parts and neutral part $\sum_b[W_b,L_b]$. To see
stability under $L_c$, use Jacobi on $[[W_b,L_b],L_c]$ for $c\ne b$. Both terms land in $W_c$.
For $c=b$ express $L_b=[L_d,L_{b+d}]$ and apply the already checked two cases and the mixed
inclusions. Stability under generators suffices. Conversely the maximal ideal has equal
intersection dimensions by exchanges. Consequently for the surviving multiplicity $m_U$,
\[
 \{m_U\le h\}=\bigcup_{M-h\le q<M,\ q\ge0}Z_q .
\]
The union is finite. Simultaneous maximization of finitely many such functions holds on each
irreducible component on which the hypotheses hold. Equality of maxima between different
components requires a separate argument concerning markings.
\end{proof}

Here $P$ is the restricted closure of $\ad L$, with $L$ identified with its adjoint image. It
lies in $\operatorname{Der}L$. The span of the iterated squares of elements of $L$ is already
$P$, since $[x^{2^j},y]=(\ad x)^{2^j}y$ and polarization handles the square of a sum. In
particular $[P,P]\subseteq L$. We supply the low-rank arguments since using a plane quotient as
a composition algebra before eliminating its nilpotent operators would be circular.

\begin{prop}\label{minrank}
Every finite-dimensional nonabelian simple $L$ has absolute rank at least two.
\end{prop}
\begin{proof}
We give the idempotent argument of Grishkov \cite[Theorem~1]{grnote} for Skryabin's rank bound
\cite{sky}. The journal references are \cite[Theorem~2]{gr} and \cite[Theorem~6.5]{sky}, as
cited in the proof of \cite[Theorem~5.1]{gz}. By Engel some adjoint is nonnilpotent, so
Proposition \ref{moore} gives an idempotent $t\ne0$. Suppose the rank is one. Decompose
$P=P_0\oplus V$ by $\ad t$. Then $V\subset L$ is nonzero, $P_0$ centralizes $t$, and every
sufficiently high two-power of any element of $P_0$ lies in $kt$. For $a\in V$, $a^2\in P_0$ and
its powers commute with $a$, so $a$ is nilpotent. This holds for every choice of nonzero
idempotent in place of $t$.

The subspace $V+[V,V]$ is a nonzero ideal of $L$. Thus $P_0$ is generated restrictively by all
$a^2$, since adjoining $V$ to their restricted span gives a restricted algebra containing $L$.
Its adjoint action on itself is nilpotent by the high powers, so $P_0$ is nilpotent by Engel.
Take a simple module quotient $M=V/U$ for this action on $V$, with representation $\rho$. The
center of the image is $kI$ by Schur and $\rho(t)=I$. The image is larger since otherwise its
nilpotent generators would all vanish. Take $e$ with image central modulo $kI$ but nonscalar.
Its image square is scalar, so shift by a multiple of $t$ to make $\rho(e)^2=0$. Some
$\rho([a^2,e])$ is a nonzero scalar since the squares generate. In fact, if all the generating
squares commuted with $\rho(e)$, so would the subalgebra obtained by closing them under brackets
and squares, contradicting the choice of $e$. The shift of $e$ above is permitted since
$[\rho(e),\rho(P_0)]$ is scalar, whence $\rho(e)^2$ commutes with the whole image. This is open
in $a$, hence we may also take $a\notin U$. Scale $e$ to make that scalar one. Put $b=[a,e]$. Then
\[
 \rho([a,b])=I,\quad [e,b]\in U,\quad
 [a,b^2]\equiv b,\quad [b,a^2]\equiv a\pmod U .
\]
The first is $[a,[a,e]]=[a^2,e]$. The last two follow by applying $[a,b]$ to $b,a$. Repeating
$b^2,a^2$ respectively gives zero modulo $U$, since these operators preserve $U$ and kill $b,a$
respectively.

For nilpotent $w$ put $F(w)=\sum_{j\ge0}w^{2^j}$. Then $F(w)^2=F(w)+w$. The elements
$x=t+F(a),y=t+F(b)$ are idempotent by expansion. Each is nonzero since a nilpotent matrix cannot
cancel a nonzero idempotent. They are distinct since $\rho(e)(a+U)=b+U\ne a+U$. Put $z=[x,y]$.
It has weight one for $x,y$ and is therefore nilpotent. In fact $[x,z]=[y,z]=z$ and $x,y$
commute with $z^2$. Thus $[x,F(z)]=[y,F(z)]=z$ and
\[
 (x+y+F(z))^2=x+y+z+F(z)+z=x+y+F(z).
\]
This idempotent commutes with both. It is zero since a nonzero idempotent commuting with both
would by rank one have to equal both. But modulo $P_0+U$ the only surviving contributions to $z$
are $a+b+[a,b^2]+[b,a^2]$, whose sum is zero. Indeed higher terms vanish by the preceding
repeated actions and the even-even terms belong to $P_0$. The space $P_0+U$ is closed under
brackets and squares. Thus $x+y=F(z)$ belongs to it, contrary to $a+b\notin U$.
\end{proof}

\minor{Centralizers in any rank}
For a maximum torus $T$ write $Q=C_P(T)$, $H=Q\cap L$. Every element $q$ of $Q$ has semisimple
part in $T$ by the high-power argument and maximality. Indeed the torus of its high powers
commutes with $T$, so is contained in $T$. The semisimple part lies in that torus since squaring
is bijective there and eigenvalues have unique square roots. Thus it has a single eigenvalue per
block, zero on $H$. No linearity in the element is assumed here. For $a\ne0$ set
$I_a=[L_a,L_a]$, $Q_a=\langle x^2:x\in L_a\rangle_{\rm res}$. These are ideals of $Q$ since
$[q,x^2]=[[q,x],x]$, and $I_a\subseteq Q_a$. For any binary hyperplane $U$ the sum $V$ of blocks
outside it is nonzero by faithfulness. As before $V+[V,V]=L$, so
\[
 H=\sum_{a\notin U} I_a,\qquad Q=\sum_{a\ne0}Q_a .
\]
For the bisection identity, the complementary even part preserves $V$ and $[V,V]$, while
$[[V,V],V]\subseteq V$. For the second equality, adjoin all nonzero blocks to the sum on the
right. This gives a restricted algebra containing $L$ since self-brackets and squares belong to
the respective $Q_a$. Every $Q_a$ acts nilpotently on $L_a$. In fact it maps $L_a$ into
$[I_a,L_a]$ by the square formula. If any element acted invertibly, $L_a+I_a$ would be perfect
and would have a nonabelian simple quotient. Its rank is at most one by the annihilating-torus
argument of Theorem \ref{sectionthm}, which uses only the support of the subalgebra for this
upper bound. This contradicts Proposition \ref{minrank}. In particular the spectral assumptions
of Theorem \ref{sectionthm} follow for a maximum torus.

We use two elementary nilpotence facts. A sum of ideals of nilpotent operators again acts
nilpotently. Take the common kernel for the first by Engel, which is stable under the others,
and continue, then pass to the quotient to form a flag. Also if homogeneous elements act
nilpotently on a graded module and in the adjoint representation, there is a homogeneous common
zero vector on every nonzero graded module with this property. Induct on the dimension of the
acting algebra. A maximal proper graded subalgebra acts on the quotient by itself, so the
normalizer is larger by induction. It is therefore an ideal of codimension one, since a
homogeneous line is a subalgebra in the quotient. By induction its common kernel in the original
module is nonzero. This graded kernel is stable under the whole algebra because the subalgebra
is an ideal. A homogeneous complement acts there by a nilpotent operator and hence has nonzero
graded kernel. Iterating on quotients gives a strictly triangular representation.

\begin{cor}\label{Jnil}
In Theorem~\ref{sectionthm} the ideal $J_U$ acts strictly triangularly on $K_U$. More generally
the same conclusions hold when full support and exchanges are assumed only on $U$.
\end{cor}
\begin{proof}
Only the blocks in $U$ were used to construct the quotient and recover its torus. A homogeneous
$z\in J_U$ has zero induced adjoint on the quotient. For $z$ of nonzero degree, $(\ad z)^2$ has
a single eigenvalue per block and is zero on every surviving quotient block. Hence it is
nilpotent on all nonzero blocks. On the neutral block its sole eigenvalue is zero by the
centralizer calculation. For degree zero use that calculation directly for $\ad z$, with the
same conclusion. All these nilpotent operators restrict to nilpotent adjoints on $J_U$ itself.
Graded nilpotence for $J_U$ acting on $K_U$ now applies. This proves a simultaneous flag
statement without asserting triangularity on blocks outside $U$.
\end{proof}

\minor{The rank-two question}
Grishkov and Premet \cite[Theorem~1.1]{gp} announced classicality at absolute rank two. See also
\cite[\S6, Problem~1]{survey} and the introduction to \cite{gz}. Proposition~2.1 on p.~2 of the
seven-page announcement lists common nonzero root dimensions $1,2,4$. The list as printed lacks
$8$. The announcement uses the name ``type $D_4$'' in its Section~3 for the case of common
dimension four. Our comparison uses the matrix quotient and its actual weight spaces throughout,
independently of that terminology. We address the issue in two steps. We first analyze an
arbitrary simple algebra and remove its possible neutral nilpotent part. We then construct a
restricted simple example with multiplicities $8,8,8$ at absolute rank two
(p.~\pageref{matrixeight}). We use neither assertion of the announcement. The isomorphisms
between known fourteen-dimensional examples studied in \cite{kkc} address a separate comparison.

\begin{result}\label{ranktwo}
At absolute rank two the dimensions are $3,8,14,26$, with one ordinary class in each dimension.
\end{result}
\begin{proof}
Write the three nonzero blocks as $A,B,C$, and $t_A$ for the idempotent killing $A$ and acting
as identity on $B,C$, cyclically. Bisection as above gives $[B,C]=A$ and $H=I_B+I_C$,
cyclically. All three blocks occur since otherwise these equations and faithfulness are
incompatible. The intersection $Q_A\cap Q_B$ acts nilpotently on both blocks, hence on $C$ by
the derivation rule and on $H$ by the single-eigenvalue property. The three intersections sum to
an ideal of nilpotent operators. It contains $[H,H]$ since $[Q_A,H]\subseteq(Q_A\cap
Q_B)+(Q_A\cap Q_C)$. On each block the common kernel of $[H,H]$ is $H$-stable and admits a
common eigenvector for the commuting quotient action. Repeating on quotients triangularizes $H$.
Reading diagonal entries gives a linear semisimple-part map $\pi:H\to T$, kernel $N$,
annihilating $[H,H]$.

Set $\pi([x,y])=\beta_A(x,y)t_A$ on $A$ and cyclically. These alternating forms are
$H$-invariant. Projecting Jacobi for $a,b,c$ in the respective blocks gives
\begin{equation}\label{polartrip}
 \beta_A(a,[b,c])=\beta_B(b,[c,a])=\beta_C(c,[a,b]).
\end{equation}
Their radicals are stable under mixed products, hence give an ideal by adjoining brackets of
each radical against its whole block. The ideal argument of Theorem~\ref{sectionthm} only needs
mixed surjectivity here, which follows by bisection. Thus all forms vanish or all are nonsingular.

\minor{The zero-form alternative}
Here $H$ acts nilpotently. By the graded nilpotence fact some $x\in A$, after permutation, acts
nonnilpotently. Its square has semisimple part a nonzero multiple of $t_A$, so $x$ acts
invertibly on $B+C$. On $H+A$ every homogeneous element acts nilpotently, making this algebra
nilpotent. It is self-normalizing since $x$ is invertible on the complementary sum. Its
restricted closure acts strictly triangularly on $H+A$ and lies in $Q+A$. If $q+a$ in this
closure is idempotent, with $q\in Q$ and $a\in A$, then $q$ belongs to the closure since $a$
does. Its degree-$A$ equation is $[q,a]=a$. Nilpotence forces $a=0$. A remaining idempotent $q$
belongs to $T$ and must annihilate $A$, since it acts nilpotently there. Consequently $t_A$ is
the unique nonzero idempotent in this closure, and a scalar multiple of a sufficiently high
power of $x^2$ realizes it. Hence $H+A$ is nilpotent and self-normalizing and has relative toral
rank one in precisely the sense of \cite[Section 1.8]{gz}, using its restricted closure inside
the adjoint envelope of $L$. Theorem 5.1 of \cite{gz} now gives the three-dimensional algebra.
This is the only use of that theorem.

Here the original marking already exhibits three lines and no neutral space. In arbitrary
generators of these lines write $[a,b]=p c$, $[b,c]=q a$, $[c,a]=s b$. All constants are nonzero
by bisection. Put $a'=(ps)^{-1/2}a$, $b'=(pq)^{-1/2}b$ and $c'=[a',b']$. Then $[a',c']=b'$ and
$[b',c']=a'$. In particular the mixed square norms are squares of the three coordinates. This
normalization works at every maximum marking.

\minor{The nonsingular alternative}
On $B+C$ put $D_x=\ad x$ for $x\in A$. Applying \eqref{polartrip} twice to the Jacobi expansion
of $[[x,y],b]$ gives
\begin{equation}\label{transpose}
 \beta_B([[x,y],b],b')=\beta_A([[b,b'],x],y).
\end{equation}
Indeed the left side expands into the two pairings of $[y,b],[x,b']$ and $[x,b],[y,b']$ in $C$,
which are also the expansion on the right. Take an $H$-eigenvector $u\ne0$ in $A$ and
$\beta_A(u,v)=1$. The right side is $\beta_B(b,b')$ since the diagonal character of $[b,b']$ on
$A$ is that scalar. The same holds on $C$, so $[D_u,D_v]=I$. The bracket kills $A=[B,C]$ and
$t_A=[u,v]$ by faithfulness on the generating blocks. Thus $H=T\oplus N$. If neither $D_u$ nor
$D_v$ is invertible, their squares are nilpotent on this sum and commute by the scalar
commutator. Then $D_{u+v}^2=I+D_u^2+D_v^2$ is invertible. Cyclically all blocks have the same
even dimension $m$. Indeed a nonsingular alternating form has even dimension. An invertible
off-diagonal operator on $B+C$ identifies the two summands in opposite directions. In the
preceding argument the square of each $D_x$ has the same unique eigenvalue on $B$ and on $C$,
since its toral part kills $A$.

Build an isotropic flag $F_i$ of length $m/2$ in $A$ by taking common zero vectors of $N$ in
$F_i^\perp/F_i$. Choose adapted $u_i$ and symplectic partners $v_i$. Since $NF_i\subset
F_{i-1}$, equation \eqref{transpose} gives
\[
 [D_{u_i},D_{u_j}]=0,\qquad [D_{u_i},D_{v_j}]=\delta_{ij}I\quad(i\le j).
\]
The commutator formula follows by writing $[b,b']=\beta_B(b,b')t_B+n$ with $n\in N$ in
\eqref{transpose}. Then $nu_i$ pairs to zero with every $u_j$ and with $v_j$ for $j\ge i$. The
calculation on $C$ is identical.

\emph{Divisibility for ordered pairs of operators.}
Suppose $X_i,Y_i$ on a finite-dimensional space, $1\le i\le d$, satisfy
$[X_i,X_j]=0$ and $[X_i,Y_j]=\delta_{ij}I$ for $i\le j$.
Every common invariant subspace has dimension divisible by $2^d$.
Restrict to the subspace. Write $X_1$ in Jordan form. The diagonal block of $[X_1,Y_1]$ on a
Jordan string is the commutator of the corresponding diagonal blocks, even though $Y_1$ may mix
the strings. Its trace is zero. Since this block is an identity matrix, every string has even
length. For an eigenvalue $\lambda$ put $Z=X_1-\lambda I$. All remaining pairs commute with
$X_1$ and act on
\[
 \ker Z^\ell\big/\bigl(\ker Z^{\ell-1}+Z\ker Z^{\ell+1}\bigr).
\]
A shorter string is killed by the first denominator term, a longer one by the second, and a
string of length $\ell$ contributes a line. Induction gives divisibility of each multiplicity by
$2^{d-1}$. Summing length times multiplicity proves the claim. No commutators $[Y_i,Y_j]$ are needed.

Apply this to the flag operators on $B+C$. Write $m=2d$. The condition $2^d\mid4d$ permits
$d=1,2,4$ only, by inspection through $4$ and $2^d>4d$ thereafter. Thus $m=2,4,8$. If $m=8$, any
nonzero common invariant subspace of $B+C$ has dimension at least $16$, the entire dimension.
Consequently $N$ acts faithfully on $A$. An element of $N$ killing $A$ commutes on $B+C$ with
every $D_x$ by Jacobi. It is scalar there by Schur and nilpotent, hence zero. The three blocks
generate $L$. The same proof applies to $B$ and $C$ in place of $A$.

We also have $\beta_A(hx,x)=0$ for every $h\in H$. For $h=[b,b']$ this follows by setting $y=x$
in \eqref{transpose}. Use the other block and $H=I_B+I_C$ to conclude. This is stronger in
characteristic two than self-adjointness of the operator $h$.

\minor{Closing under squares}
In dimension greater than three every maximum torus lies in $L$ by the argument just given
applied at each marking. Write $x^2=q_A(x)t_A+n_x$ for $x\in A$ with $n_x$ nilpotent. It
commutes with $x$ and $T$. For $x\ne0$ take
\[
 R_\lambda=\sum_{i\ge0}\lambda^{2^{i+1}}n_x^{2^i},\qquad
 s_\lambda=t_B+\lambda x+R_\lambda+c t_A,\qquad c^2+c=\lambda^2 q_A(x).
\]
The sum terminates and $R_\lambda^2+R_\lambda=\lambda^2 n_x$. Thus $s_\lambda$ is idempotent,
independent of $t_A$ and commuting with it. Independence at $\lambda=0$ follows from the
coefficient of $t_B$ and otherwise from the nonzero $A$-component. These idempotents thus span a
maximum torus of $P$. The earlier conclusion that every such torus is contained in $L$ uses only
bisection, the zero-form case and the eigenvector construction $[u,v]=t_A$. In particular it
precedes any assumption of restrictedness. Consequently $R_\lambda\in L$ for every $\lambda$.
Taking polynomial coefficients modulo $L$ over the infinite field puts every $n_x^{2^i}$ in $H$,
hence every positive iterated square of $x$ in $H$. The same holds for the other blocks. The
self-brackets spanning $H$ are sums of such squares. Squaring such a sum again gives elements of
$H$ and commutators in $H$, so $H$ is closed under squaring. Polarization gives $P=L$. Since
$\pi$ is linear, applying it to $(x+y)^2=x^2+y^2+[x,y]$ and to $(\lambda x)^2=\lambda^2 x^2$
proves that $q_A$ is quadratic with polar $\beta_A$. Moreover $n_x$ belongs to $N$. The elements
\[
 n_{xy}=[x,y]+\beta_A(x,y)t_A=n_{x+y}+n_x+n_y,\quad N_A=I_A\cap N
\]
span $N_A$ as $x,y$ vary. Indeed the projection $H\to N$ along $T$ carries $I_A$ onto $N_A$,
because $t_A\in I_A$ and $\pi I_A=kt_A$. Applying this projection to $H=I_A+I_B$ and its cyclic
analogues gives $N=N_A+N_B=N_B+N_C=N_C+N_A$.

\minor{Removing the nilpotent action when $m=2,4$}
For $m=2$, $\beta_A(hx,x)=0$ makes the action scalar, so $N$ kills each block. For $m=4$ choose
a symplectic flag basis $e_1,e_2,f_2,f_1$. The $N$-action is strictly upper triangular, since it
lowers the flag and its orthogonal flag. Multiplication on the left by the antidiagonal Gram
matrix gives an alternating matrix, hence the action is in
$\langle e_1\wedge e_2,e_1\wedge f_2\rangle$, where $(u\wedge v)x=\beta_A(u,x)v+\beta_A(v,x)u$.
The two displayed operators commute, as both compositions equal $x\mapsto\beta_A(e_1,x)e_1$.
They have independent values when $\beta_A(e_1,x)\ne0$. Since $n_x x=0$, $n_x$ kills $A$ on this
open set and therefore for every $x$ by polynomiality. Polarization shows $N_A$ kills $A$. The
same computations on the other blocks imply $[N,N]=0$ by faithfulness.

Pairwise intersections of the three $N_A,N_B,N_C$ vanish since two blocks generate the third.
Thus all three have the same dimension. If positive take $0\ne z\in N_A$. Its actions on $B,C$
are nonzero of rank two by the wedge description. The four-dimensional kernel $W$ on $B+C$ is
stable under all $D_x$ and under $N$ by commutativity. The divisibility argument makes the $D_x$
irreducible on $W$. Hence $N_A$ kills $W$ by Schur. The action of $N_B$ on $C$ is contained in
that of $N_A$ since $N=N_A+N_C$, and it kills $B$. Thus $N_B$ kills $W$ too. For $v\in N_B$,
$D_{[v,x]}=[v,D_x]$ vanishes there. Commuting with $D_y$ gives $\beta_A([v,x],y)I_W=0$ since
$N_A$ kills $W$. By nondegeneracy $v$ kills $A$, so $v=0$, a contradiction.

\minor{Elimination of the neutral kernel at multiplicity eight}
Assume $m=8$. We prove $N=0$ using the original invariant pairing throughout the change of torus.

\emph{Step 1. Two maps on each exterior square.}
For $x,y\in A$ and $v\in N$ define
\[
 R_A(x\wedge y)=[x,y]+\beta_A(x,y)t_A,\qquad
 U_A(x\wedge y)(v)=\beta_A([v,x],y).
\]
They are well defined on $\Lambda^2 A$ by alternation of the two bilinear expressions, the
second by the last observation before closing under squares. The transpose of $U_A$ is injective
by faithfulness of $N$ on $A$ and nondegeneracy of $\beta_A$, so $U_A$ is onto $N^*$. Define
$R_B,U_B,R_C,U_C$ cyclically. Subtracting the toral terms from \eqref{transpose} cancels the
common product $\beta_A(x,y)\beta_B(b,b')$. Thus
\[
 U_A(\xi)(R_B(\tau))=U_B(\tau)(R_A(\xi)).
\]
If $R_A(\xi)=0$, the identity and its version with $C$ show that $U_A(\xi)$ kills $N_B+N_C=N$.
Hence $\ker R_A\subseteq\ker U_A$. Since $\dim N=\rk U_A\le\rk R_A\le\dim N$, the kernels agree
and $R_A$ is onto $N$. In particular the $n_{xy}$ at this one label span $N$.

\emph{Step 2. Pairing the kernel.}
Define $\eta_A(R_A(\xi),v)=U_A(\xi)(v)$. Equality of kernels and surjectivity give a
well-defined nonsingular pairing. For arbitrary $v,w\in N$ the last identity gives
$\eta_A(v,w)=\eta_B(w,v)$. Its cyclic versions give $\eta_A=\eta_B^{\mathsf
t}=\eta_C=\eta_A^{\mathsf t}$. Denote the common symmetric form by $\eta$. We require no
assertion that it is alternating.

Make $T,N,A,B,C$ mutually orthogonal for a symmetric form $B_0$, with the respective
restrictions the alternating form pairing $t_A,t_B$ to one, $\eta$, and the three polars. This
form is invariant. Only triples of total weight zero matter. On three distinct nonzero labels
use \eqref{polartrip}. For $v\in N$,
$B_0([x,y],v)=\eta(n_{xy},v)=\beta_A([v,x],y)$,
and for $v\in T$ use $B_0(t_A,v)=a(v)$ where $a$ is the label of $A$. The other two labels give
the cyclic assertions. Within $H$, the torus is central and $[N,N]\subseteq N$. For $v,w\in N$,
invariance of the polar and Jacobi give
\[
 \begin{aligned}
 [v,n_{xy}]&=n_{[v,x],y}+n_{x,[v,y]},\\
 \eta([v,n_{xy}],w)
 &=\beta_A([w,[v,x]],y)+\beta_A([w,x],[v,y])\\
 &=\beta_A([[w,v],x],y)=\eta(n_{xy},[v,w]).
 \end{aligned}
\]
This proves invariance on the remaining triples since the $n_{xy}$ span $N$.

\emph{Step 3. Reading a new toral component with the old form.}
Let $T'$ be any maximum torus. Write $H'=T'\oplus N'$ for the decomposition already obtained
before the present step. Then
\[
 B_0(T',N')=0 .
\]
Indeed, for each of the three labels at $T'$ the corresponding idempotent is $[u',v']$ with $u'$
a common $H'$-eigenvector, by the proof following \eqref{transpose}. Every $n'\in N'$ acts
nilpotently and kills $u'$. Hence $B_0([u',v'],n')=B_0(v',[n',u'])=0$. These idempotents span
$T'$. This observation avoids a second construction of the form and any comparison of choices of
its normalization.

\emph{Step 4. A central element under switching.}
Suppose $N\ne0$. It is a Lie algebra of nilpotent operators, so Engel's theorem gives $0\ne h\in
Z(N)$. Fix $x\in A$, $x\ne0$, and use the torus $T'=\langle t_A,s_\lambda\rangle$ from the
square calculation. Every power $n_x^{2^i}$ is nilpotent and belongs to $H$, hence $R_\lambda\in
N$. In particular $h$ commutes with $R_\lambda$, $x^2$ and $T$. Put $z=[h,x]$. Then
$[x,z]=[h,x^2]=0$ and $[R_\lambda,z]=0$ by Jacobi. It follows that $h_\lambda=h+\lambda z$
centralizes $T'$. In the commutator with $s_\lambda$ the two linear terms are
$\lambda[t_B,z]=\lambda z$ and $\lambda[x,h]=\lambda z$.

The projection of $h_\lambda$ to $T'$ is $\alpha t_A+\gamma s_\lambda$. Since $B_0(t_A,t_A)=0$,
$B_0(t_A,s_\lambda)=1$ and $B_0(t_A,h_\lambda)=0$, Step~3 gives $\gamma=0$. It follows without
any assumption on $B_0(s_\lambda,s_\lambda)$ that
\[
 \alpha=B_0(s_\lambda,h_\lambda)
 =\eta(R_\lambda,h)+\lambda^2\beta_A(x,[h,x])
 =\sum_{i\ge0}\lambda^{2^{i+1}}\eta(n_x^{2^i},h).
\]
The middle polar term vanishes by alternation of the action pairing proved above. On the
\emph{fixed} space $B+C=\im(\ad t_A)$ of dimension $16$, $h_\lambda-\alpha t_A$ acts nilpotently
because it belongs to $N'$. Thus $\alpha$ is the sole eigenvalue there. This conclusion is
independent of the choice of the root $c$ in the formula for $s_\lambda$.

\emph{Step 5. Comparing degrees.}
The matrix $\ad(h+\lambda z)|_{B+C}$ is affine in $\lambda$. Its determinant has degree at most
$16$, and equals $\alpha^{16}$ for each $\lambda\in k$. The field is infinite. Since the
polynomial for $\alpha$ has no terms below degree two, the determinant identity forces
$\alpha=0$ identically. Its quadratic coefficient gives $\eta(n_x,h)=0$ for all $x$, including
$x=0$. Polarization gives $\eta(n_{xy},h)=0$ for all $x,y\in A$. This contradicts Step~1 and
nonsingularity of $\eta$. Thus $N=0$.

\minor{Composition and the converse}
Now $H=T$. With juxtaposition denoting mixed brackets, $a(ab)=q_A(a)b$ and $b(ab)=q_B(b)a$,
cyclically. Thus $q_C(ab)a=(ab)((ab)a)=q_A(a)q_B(b)a$, proving multiplicativity including $a=0$.
Take norm-one elements $a_0,b_0$. The isometries $R(a)=ab_0$, $S(b)=a_0 b$ transport the product
to $R^{-1}(u)S^{-1}(v)$ on $C$ with unit $a_0b_0$. The polar is nonsingular and the norm is
isotropic by algebraic closedness. We now have a Hurwitz algebra in the sense of
\cite[Definition~2.1]{eld}. By \cite[Theorem~2.11]{eld} the possibilities are the split algebras
$k\times k$, $M_2(k)$ and the split Cayley algebra. The isomorphism preserves the norm. Indeed
for left multiplication $L_u$ one has $L_u^*L_u=q(u)I$ by multiplicativity. Polarizing against
$1$ gives $L_u^*+L_u=\beta(u,1)I$. Applying these identities to $1$ yields
$u^2+\beta(u,1)u+q(u)1=0$. For nonscalar $u$ the two coefficients are unique, and scalar values
follow by continuity. Equation \eqref{polartrip} determines the other products uniquely as adjoints.

Conversely take three copies of one such algebra, define the other mixed products by adjunction,
let the torus act by the three labels and set $[x,y]=\beta_A(x,y)t_A$ within $A$, cyclically. A
similarity of multiplier $q_A(a)\ne0$ has adjoint $q_A(a)$ times its inverse, so both
compositions are that scalar. Polynomial continuation includes zero norm and gives the norm rule
for adjoints, hence the same relations in all positions. Polarizing yields Jacobi for a repeated
label. For three distinct labels use \eqref{polartrip} and $t_A+t_B+t_C=0$. Equal triples vanish
and the toral cases follow by degrees. Ideals split under the torus. A nonzero block vector
yields its toral element by nonsingularity, hence the other blocks and the whole algebra. A
neutral ideal would kill all blocks. Squares are inner and a general toral element has
centralizer of dimension two. A larger torus would give a nonempty open with three independent
successive powers by Proposition \ref{moore}, contradicting the nonempty open of centralizer
dimension at most two. Finally the three-dimensional example has basis with cyclic products
$[e_i,e_j]=e_k$ on distinct indices. Its adjoints are the three symmetric off-diagonal edge
matrices. Their squares span the trace-zero diagonal, separating the three lines and proving
simplicity. Together they span the restricted envelope of trace-zero symmetric matrices. Its
diagonal is self-centralizing and the same open-set argument gives rank two. This proves the
four assertions.
\end{proof}

\minor{An independent orthogonal model for multiplicity eight}
\phantomsection\label{matrixeight}
We verify existence, ordinary simplicity and absolute rank directly. In particular this example
tests the numerical claim in \cite[Proposition~2.1]{gp} independently of the exclusion argument.

Take four hyperbolic planes $(V_i,Q_i)$ with $Q_i(x,y)=xy$ and polar $b_i$. On
$V=\bigoplus_{i=1}^4 V_i$ use the orthogonal sum $Q$ with polar $b$. The algebra $\mathfrak
o(Q)=\{D:b(v,Dv)=0\ \forall v\}$ is closed under squares, since polarization gives
self-adjointness for $b$ and $b(Dv,Dv)=0$. Write $H_i$ for the identity on $V_i$ extended by
zero. For distinct $i,j$ put
\[
 X_{ij}(u,v)w=b_i(u,w_i)v+b_j(v,w_j)u,\qquad u\in V_i,\quad v\in V_j.
\]
Write $E_{ij}$ for their span. The map $D\mapsto b(-,D-)$ identifies the algebra as a vector
space with alternating forms. Consequently each $E_{ij}\simeq V_i\otimes V_j$ has dimension four
and $\mathfrak o(Q)$ is the direct sum of all six such spaces and the four $kH_i$.

With $H(c)=\sum c_i H_i$, direct composition gives, for distinct $i,j,\ell$,
\[
 \begin{aligned}
 [H(c),X_{ij}(u,v)]&=(c_i+c_j)X_{ij}(u,v),\\
 [X_{ij}(u,v),X_{j\ell}(v',w)]&=b_j(v,v')X_{i\ell}(u,w),\\
 [X_{ij}(u,v),X_{ij}(u',v')]&=b_i(u,u')b_j(v,v')(H_i+H_j).
 \end{aligned}
\]
The last line uses $b_i(u,s)u'+b_i(u',s)u=b_i(u,u')s$ on a plane. Disjoint pairs commute. Thus
$\mathfrak o(Q)'$ consists of all the $E_{ij}$ together with $H(c)$ for $\sum c_i=0$. Each pure
tensor squares to zero and $H(c)^2=H(c^{(2)})$. Polarizing proves restricted closure of the
derived algebra. Its center is $kI_V$. Indeed a central element has no off-diagonal component by
the first identity, and commuting with every off-diagonal component forces the four diagonal
coefficients to agree.

The quotient $\mathfrak d=\mathfrak o(Q)'/kI_V$ has dimension $24+3-1=26$. The image of the
diagonal space is a torus of dimension two with independent idempotents $\overline{H_1+H_2}$ and
$\overline{H_1+H_3}$. Its three nonzero blocks are
\[
 A=E_{12}\oplus E_{34},\qquad B=E_{13}\oplus E_{24},\qquad C=E_{14}\oplus E_{23}.
\]
Indeed complementary pairs have the same weight and the three weights are distinct and nonzero.
On $A$ the square is the sum of the determinants of the two tensor coordinate matrices times
$\overline{H_1+H_2}$. This follows by expanding the square on the four elementary tensors in
each summand. The polar is nonsingular and the same holds for $B,C$. Every ideal is graded under
the torus. A nonzero root component gives its associated idempotent by the last bracket
identity, the other two blocks by its action and the remaining block by mixed products. These
blocks generate the diagonal space. An ideal contained in the diagonal space must annihilate all
the blocks and is zero. This proves simplicity. The adjoint image is restricted, and a general
diagonal element has centralizer the diagonal torus. Proposition~\ref{moore} and the open
centralizer bound give absolute rank two. Thus the printed list of multiplicities in \cite{gp}
is incomplete even among restricted simple algebras. This does not contradict the classicality
assertion of that announcement.

\minor{Explicit comparison with the split Cayley product}
Choose a hyperbolic basis indexed by $0,1$ on each $V_i$, and abbreviate $X_{ij}(e_s,e_t)$ by
$ij_{st}$. The following table gives an isomorphism by columns of coordinates. Use the split
Cayley basis $p,u_1,u_2,u_3,v_1,v_2,v_3,q$ with $p,q$ the two diagonal idempotents. The norm is
$\alpha\delta+\sum_i x_i y_i$ on $\alpha p+\sum_i(x_i u_i+y_i v_i)+\delta q$.
\[
 \begin{array}{c|cccccccc}
 &p&u_1&u_2&u_3&v_1&v_2&v_3&q\\ \hline
 A&12_{00}&12_{10}&34_{00}&34_{01}&12_{01}&34_{11}&34_{10}&12_{11}\\
 B&13_{10}&13_{11}&24_{10}&24_{11}&13_{00}&24_{01}&24_{00}&13_{01}\\
 C&23_{00}&23_{01}&14_{00}&14_{01}&23_{10}&14_{11}&14_{10}&23_{11}
 \end{array}
\]
For the ordered product $A\times B\to C$ the rule is to contract the common index, giving zero
for equal bits there, and to retain the other two bits for opposite bits. For instance $34_{00}$
paired with $24_{11}$ gives $23_{10}$, so $u_2u_3=v_1$. The rule gives $p^2=p$, $q^2=q$,
$pu_i=u_iq=u_i$, $qv_i=v_ip=v_i$, $u_iv_j=\delta_{ij}p$, $v_iu_j=\delta_{ij}q$. For distinct
$i,j,k$, $u_i u_j=v_k$ and $v_i v_j=u_k$. All unlisted products vanish. These are the split
Cayley rules in characteristic two. Within each row the complementary bits in one pair give the
norm polar. The other two mixed products follow by adjunction or the same common-index
contraction. Thus the table compares all the structure constants over the prime field, and
extension of scalars gives the comparison over $k$.

\section{The support dichotomy and the alternating family}\label{front}

Suppose $r\ge3$. Write $T_2$ for the binary space of the toral idempotents. The actual nonzero
labels span $\Gamma$ by faithfulness. Let $D_a=Q_a\cap T_2\subseteq\ker a$, zero at an absent
label. Call $a$ active if $D_a\ne0$. Throughout this section $x^2$ means $(\ad x)^2$ when $x\in L$.
\minor{Which directions come from a square}
For $x\in L_a$ let $D(x)$ consist of the idempotents in the restricted span of $x^2$. Then
\begin{equation}\label{dspan}
 D_a=\sum_{x\in L_a}D(x),\qquad \sum_a D_a=T_2 .
\end{equation}
To see this, write a test character $\lambda$ as a sum of actual weights. On the tensor product
of the corresponding blocks take the diagonal $Q$-action. It is restricted by cancellation of
mixed squares, and every toral element acts by its $\lambda$-value. If $\lambda$ kills the first
right side, every $x^2$ acts nilpotently there by interpolation. Indeed sufficiently high powers
lie in the span of $D(x)$ by Proposition~\ref{moore}. Conversely, if $x^2$ acts nilpotently on
the test space, each member of $D(x)$ acts by zero, since an idempotent in the span of commuting
nilpotent powers is zero. Thus
\[
 \lambda(D(x))=0\quad\Longleftrightarrow\quad
 x^2\text{ acts nilpotently on the test space}.
\]
For later use the same statement holds on a single weight space in any restricted tensor
representation, provided that weight space is nonzero. We must also control sums.

By Engel choose a complete flag $A_i$ of $L_a$ lowered by $Q_a$. The $J_i=[A_i,L_a]$ are
$Q_a$-ideals. Inductively suppose $J_{i-1}$ acts nilpotently, so kills each simple $Q_a$-factor
of the test representation by Engel and ideal stability. For $x\in A_i,y\in L_a$, $h=[x,y]$, we
have $[h,x]\in A_{i-1}$ since $h\in Q_a$. Thus both $[x^2,h]=[x,[x,h]]$ and
$[x^2,y^2]=[[h,x],y]$ lie in $J_{i-1}$. Thus on each factor $x^2$ commutes with $(x+t y)^2$.
Therefore $t^{-1}(x^2+(x+ty)^2)=h+ty^2$ acts nilpotently for $t\ne0$, and specialization at zero
gives nilpotence of $h$. Modulo $J_{i-1}$ every element of $J_i$ has this form since the flag
increment is one. This proves the induction. Now $I_a$ kills all simple factors and each $x^2$
commutes there with $Q_a$, hence acts as zero by Schur. This property passes to brackets and
squares in this restricted representation. This proves the first equality by testing all
$\lambda$. If $\lambda$ kills every $D_a$, the sum of the $Q_a$ acts nilpotently by the
ideal-sum argument, proving the second. In particular $b(D_a)\ne0$ exactly when some $x\in L_a$
exchanges $L_b,L_{a+b}$ invertibly for an actual $b\ne a$. The eigenvalue $q_{a,b}(x)$ of $x^2$
on $L_b$ is the evaluation of its semisimple part at $b$. This defines it also at absent labels.
It is binary additive in $b$, zero at $0,a$, hence equal at $b,a+b$.

\minor{Planes with few exchanges}
In a binary plane count an exchange from $a$ only if $a$ is present and the other two labels
give nonzero spaces interchanged by an invertible action from $L_a$. In particular there is no
exchange on a plane missing a block. We claim that the count is zero, one or three. Two give all
three mixed surjections, since exchange from a label supplies both products involving that
label. Failure of the third exchange would make the third block and its self-brackets act
strictly triangularly on the other two by graded nilpotence. Indeed its $Q_a$ acts nilpotently
there by \eqref{dspan}. All images would lie in a fixed proper subspace of the sum of the two
other blocks. This contradicts the surjections. With no exchanges the generated section is
nilpotent by the same argument on all blocks and the sum of the self-bracket ideals. This
includes planes missing a block.

With fewer than three exchanges the section is solvable. Otherwise the stable derived term
$K\ne0$ is graded and perfect. Each one-section $H+L_a$ is solvable since $I_a+L_a$ is nilpotent
by graded nilpotence and the quotient is a quotient of $H$, itself nilpotent. Bisect $K$ with
even part in a one-section. Its odd part together with its self-brackets is an ideal with
perfect solvable quotient, thus the odd self-brackets fill the even part. The three bisections
give all mixed surjections on $K$, and no nonzero-label component can be missing unless $K=0$.
The preceding triangularity contradiction forces all three exchanges. To be precise, if the
exchange from $a$ fails, the graded algebra $L_a+I_a$ acts strictly triangularly on
$L_b+L_{a+b}$ and so does its part generated by $K\cap L_a$ on $(K\cap L_b)+(K\cap L_{a+b})$.
Both nonzero summands would be spanned by the images of this action, in contradiction to a
strictly decreasing flag. The argument uses the restricted action only on these two blocks. With
all three, Corollary~\ref{Jnil} applies to that plane, and its simple quotient is described by
Theorem~\ref{ranktwo}. The eigenvalue $q_{a,b}$ is the pullback of the composition norm there,
or the square of a linear functional if the surviving block is a line. Indeed the induced
marking is maximum by the section theorem, and the eigenvalue on a block is unchanged on every
nonzero subquotient on which the operator is defined.

\minor{Irreducibility and the switch curve}
An ordered marking gives a restricted embedding of a fixed split torus with its standard basis
into $P$. For the geometry of these embeddings see \cite{fv,farn} and \cite[\S1]{bfs}. The
component action and invariance of weight multiplicities under a component stabilizer are
instances of \cite[Theorems~1.1(1) and~6.1.1]{bfs}, applied to the restricted $P$-module $L$.
Indeed $P\subseteq\End_k L$ acts by the defining representation. A general marking here means a
point of a suitable dense open in one component. We impose no dense-orbit condition under the
connected restricted automorphism group. We include the elementary argument to track the changes
of basis.

The set of maximum tori is irreducible. The open set of $x\in P$ with power span of dimension
$r$ maps regularly to the Grassmannian by that span. Its image is the entire set by Proposition
\ref{moore}. This base is locally closed. Commutativity and stability under squaring are closed
incidence conditions. Invertibility of the semilinear square matrix is open. On this locus every
member is an arbitrarily high power, hence diagonalizable. Simultaneously diagonalize. The
diagonal coordinate functionals span the dual, so a general element has at least $r$ binary
independent eigenvalues by avoidance of finitely many hyperplanes. Proposition~\ref{moore}
recovers an idempotent basis inside the subspace. On a Grassmann chart write squaring on such a
torus as $v\mapsto Av^{(2)}$, $A$ invertible. The ordered idempotent bases form a finite cover
since the basis matrix satisfies $C^{(2)}=A^{-1}C$. Every coordinate square reduces to linear
terms, and the invertible locus is also closed there by $\det C=(\det A)^{-1}$. Some irreducible
component dominates and surjects onto the base by finiteness (Tag \stag{01WM}). Its binary
changes of basis cover all fibres, so every component is a translate. In each component the
weight projector and its complement have lower semicontinuous ranks with fixed sum, making each
rank constant.

Work at a point on a single component where the finite tables $D_a$ have their generic values.
For each test character fix an expression as a sum of occurring weights, possible on the whole
component by constancy of the projector ranks. On a frame chart of the tensor product above,
nilpotence of $x^2$ for every $x$ in a given block is the vanishing of all coefficients in $x$
of its power of exponent equal to the test dimension. Thus \eqref{dspan} gives constructible
binary tables. Any finite list of additional constructible discrete data can likewise be fixed
on a common dense open. For $x\in L_a$ take an idempotent basis $p,s_i$ with $a(p)=1$,
$a(s_i)=0$. Write $x^2=\sum c_i s_i+n$ with $n$ nilpotent and only the first $l$ coefficients
nonzero and binary independent by a binary change of basis. Then $D(x)=\langle
s_1,\ldots,s_l\rangle_{\mathbb F_2}$. Keep the $s_i$ and replace $p$ by
\begin{equation}\label{switcheq}
 p'=p+t x+\sum_{j\ge0} t^{2^{j+1}} n^{2^j}
      +\sum_{i=1}^l w_i s_i,\qquad w_i^2+w_i=t^2 c_i .
\end{equation}
Here $x$ commutes with $n$ and $p$ commutes with $n$. Squaring gives $p^{\prime 2}=p^{\prime}$
since $[p,x]=x$. The $s_i$ still commute with the new element, which is independent of them by
its weight-$a$ term when $tx\ne0$ and its coefficient of $p$ otherwise. Forgetting the ordered
basis gives the elementary switching of tori. For its development see Winter, Wilson and Premet
\cite{win,wil,prem} and the formula for $\mathfrak t_x$ in \cite[\S2.1]{survey}. Indeed, for the
root vector $tx$, modulo $\ker(a:T\to k)$ the positive iterated squares before the first toral
power contribute the finite nilpotent sum in \eqref{switcheq}. The $w_i$ select idempotent
representatives. Compare the additive equation in \cite[\S6, (6.1)]{am} and the single
Artin--Schreier extension in Tag \stag{09I7}.

The simultaneous equations define an irreducible curve. Over $k(t)$ the Galois group acts by
binary translations. A proper subgroup would fix a nonempty binary sum of the $w_i$, giving a
rational solution of $w^2+w=c t^2$ for $c\ne0$. There are no finite poles, and a polynomial
solution of degree one is excluded by its linear term. Thus the field degree is $2^l$. The
coordinate algebra is free of that rank over $k[t]$ by the monic equations, so embeds into the
generic field. For $l=0$ use the affine line.

At $t=0$ the curve meets the original marking and every change $p\mapsto p+u$ for $u\in D(x)$.
It lies in the original component since the starting point belongs to no other component. The
transformed point also lies on a unique component by the change-of-basis automorphism. Thus the
whole component is stable under the changes, and by \eqref{dspan} under each
\[
 \sigma_{a,u}(b)=b+b(u)a,\qquad u\in D_a .
\]
Generic discrete data equivariant under relabelling therefore have this symmetry. In particular
$D_{\sigma b}=\sigma^*D_b$ with $\sigma^*(v)=v+a(v)u$. The inverse equals the original
transformation. More explicitly, for any one of the finitely many constructible tables used
here, intersect its dense open of constancy with the translates by the component stabilizer. The
intersection is still a dense open since the group of binary basis changes is finite. Thus
equality of generic values is available for that table, including ranks of images of products.
This reasoning does not construct an automorphism of the algebra interchanging the blocks. When
using other binary coordinates in these switches one simply changes back after the calculation.

\minor{The coset argument}
Suppose $b,c$ are distinct actual weights with $c(D_b)=b(D_c)=0$. Then for $w\in[L_b,L_c]$,
\begin{equation}\label{cosetnil}
 D(w)\subseteq D_b+D_c.
\end{equation}
The algebra $F$ generated by $B=L_b,C=L_c$ equals $B+C+I_b+I_c+[B,C]$ by the odd-part ideal
argument. This subalgebra is solvable by the plane result and in fact nilpotent. Indeed
$B,C,I_b+I_c$ act nilpotently in the section. If some $w\in[B,C]$ acted nonnilpotently on $B+C$,
it would exchange these two blocks invertibly and $[F,F]$ would contain the generators. On the
remaining labels $w$ acts nilpotently by the one-section result. Graded nilpotence proves the claim.

Test a character $\delta$ annihilating both $D_b,D_c$. Use a tensor power of $L$ containing
weight $\delta$ and take the sum of its weight spaces over $\delta+\langle b,c\rangle$. Only the
ambient tensor power is used as a $P$-module. The coset sum is stable under $F$, the torus and
the indicated switches. On it $B,C,I_b+I_c$ act nilpotently. If some simple $F$-factor were
nontrivial, the last nonzero lower central term of the image would consist of scalars by Schur.
If this term is the $j$th, it is spanned by images of right-nested homogeneous words of length
at least $j$ in the generators, by Jacobi. Choose one with nonzero scalar image. A word of
degree $0,b$ or $c$ acts nilpotently on the coset and hence on its factor, ruling out those
degrees. Thus the word has label $b+c$, so write it as $[y,z]$ with outer generator $y\in B$ and
$z\in C$, after interchanging labels if necessary. The choice uses homogeneity in $F$, without
any grading on the simple factor. In \eqref{switcheq} use $a=b,x=y,c(p)=0$. The new projection
of $z$ to label $c$ is
\[
 z'=z+t[y,z]+\sum_{j\ge0}t^{2^{j+1}}(\ad y)^{2^{j+1}}z .
\]
Indeed the toral part of $y^2$ and the $s_i$ with $i\le l$ annihilate both $C$ and $L_{b+c}$, so
applying the projector $1+\ad p^{\prime}$ gives this formula. The coset sum is unchanged since
the fixed $s_i$ determine weights modulo $b$. Generically $D_c$ has the same coordinates and
still kills that coset. The preimage of the generic open on the switch curve is dense since it
contains the starting point. Constancy refers to the labelled binary table, even though the
idempotents move. The four-point coset is a union of two cosets modulo $b$, whose spaces are
determined by the unchanged idempotents. Thus $z'$ acts nilpotently on it. On the simple factor
it acts as a nilpotent plus $t$ times a nonzero scalar, higher commutators being zero.
Consequently every simple factor is trivial. In particular each $w\in[B,C]$ acts nilpotently on
this coset. Its restricted powers on the ambient tensor product restrict to powers of that
action. Testing on the nonzero weight space at $\delta$ gives $\delta(D(w))=0$. As $\delta$ was
arbitrary in the annihilator of $D_b+D_c$, binary duality proves \eqref{cosetnil}, including
tests at absent labels.

\begin{result}\label{dich}
At a general maximum marking either all nonzero labels occur with $D_a=\ker a$ in $T_2$, or the
active labels $X=\{a:D_a\ne0\}$ span $\Gamma$ and their $D_a$ are the lines of a nondegenerate
alternating binary form.
\end{result}
\begin{proof}
The binary group generated by the switches acts irreducibly on $\Gamma$. If a proper nonzero
invariant subspace $W$ exists, $D_b$ kills $W$ for every $b\notin W$. Choose a hyperplane $W'$
containing $W$. For a test weight $\delta\in W$ on a tensor power, $H=\sum_{b\notin W'}I_b$ acts
nilpotently there by the ideal-sum argument. For $0\ne a\in W$ we have $L_a=\sum_{b\notin
W'}[L_b,L_{a+b}]$ by bisection. The two contributing roots annihilate each other in the sense of
\eqref{cosetnil}, since both direction spaces kill $W$. Each summand has nilpotent squares on
weight $\delta$. For sums, $[Q_a,Q_a]\subset H$ acts nilpotently there, so the common-kernel
argument triangularizes $Q_a$. Explicitly, for $x=\sum x_i$ with $x_i$ in the indicated summands,
\[
 x^2=\sum x_i^2+\sum_{i<j}[x_i,x_j].
\]
The first terms are triangular with zero diagonal. Each polar term belongs both to $Q_a$ and to
$H$, hence also has zero diagonal. Therefore every square from $L_a$ acts nilpotently there. By
\eqref{dspan} all $D_a$ annihilate $W$, a contradiction.

Thus $X$ spans. Draw an arrow $a\to b$ on $X$ if $b(D_a)\ne0$. The predecessors of any vertex,
including itself and all directed paths to it, have invariant span and hence span everything.
Any active direction therefore points to one such predecessor. This proves strong connectivity.
For a one-way arrow choose $u\in D_a$ with $b(u)=1$. All switches at $b$ fix $a$, so $u+v\in
D_a$ for each $v\in D_b$, giving strict inclusion $D_b\subsetneq D_a$. For a mutual arrow,
switches at $a$ and $b$ send respectively $b$ and $a$ to $a+b$, giving equal dimensions and the
same orbit. Strong connectivity precludes any strict drop. The graph is undirected, $X$ is one
orbit, and all these dimensions equal some $d$. For adjacent vertices, applying the switches at
$a$ fixing $b$ to a vector in $D_b$ nonzero on $a$ gives
\[
 D_a\cap D_b=D_a\cap\ker b=D_b\cap\ker a,\qquad
 \dim(D_a\cap D_b)=d-1 .
\]
A shortest path of length at least three shortens by replacing the two inner vertices of its
first four by their sum, which is adjacent to both outer vertices. Thus nonadjacent $a,c$ have a
common neighbor. Their spaces cannot coincide, since then each common neighbor $b$ sees the same
kernel for $a,c$ on $D_b$ by the intersection identity. Binary functionals with the same kernel
agree, so $a+c$ would kill every $D_b$. For any common neighbor $b$, $D_a\cap D_b$ kills $c$,
hence equals $D_c\cap D_b$ and then $D_a\cap D_c$ by dimension. A nonzero vector in this last
intersection is detected by some $w\in X$, itself a common neighbor. The vector would belong to
$D_w$ while being detected by $w$, impossible. Thus $d=1$ if a nonadjacent pair exists.

For $d\ge2$ closure under addition of adjacent vertices gives full support, and the annihilator
of $D_a$ consists of $0,a$. Thus all exchanges occur, and the switches contain the elementary
generators of $\operatorname{GL}_r(\mathbb F_2)$. This justifies uniformity of the generic
tables on independent tuples in the full branch. For $d=1$ denote the nonzero vector by $u_a$.
The symmetry $b(u_a)=a(u_b)$ lets $a\mapsto u_a$ extend linearly, since every relation is tested
against the spanning set $X$. The resulting form is alternating and nondegenerate by \eqref{dspan}.
\end{proof}

\begin{result}[Alternating family]\label{orthothm}
In the alternating branch every actual nonzero label is active. Their common multiplicity is
$m=1,2,4$. Every algebra of this branch occurs in the following construction. Conversely all
outputs are ordinary simple algebras of absolute rank $r$.

Take a nondegenerate alternating binary space $\Gamma$ of even dimension $r\ge4$. Take a
spanning subset $X\subset\Gamma\setminus\{0\}$ with connected adjacency graph, adjacency meaning
$(a,b)=1$. Require $a+b\in X$ for each adjacent pair. Use the toral idempotents $u_a$ defined by
$b(u_a)=(a,b)$.
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item For $m=1$ take $L_0=0$ and $L_a=k e_a$ on $X$. Use $[e_a,e_b]=(a,b)e_{a+b}$ with missing
outputs zero.
\item For $m=2,4$ use $L_0=T$ acting by the labels. At each $a\in X$ use a copy of the split
norm space of dimension $m$, with norm $q_a$ and polar $\beta_a$, and set
$[x,y]=\beta_a(x,y)u_a$ within this block. Products of distinct orthogonal blocks are zero. On
each plane spanned by an adjacent pair choose three norm isometries with the split composition
algebra. Use its multiplication in one direction and the two adjoints in the other directions,
as in Theorem~\ref{ranktwo}. For independent $a,b,c\in X$ with exactly two adjacent pairs
require equality of the two potentially nonzero iterated products. Thus for $(a,b)=(b,c)=1$ and
$(a,c)=0$ require
\[
 [[x_a,x_b],x_c]=[x_a,[x_b,x_c]].
\]
\end{enumerate}
\end{result}
\begin{proof}
\firstminor{No inactive blocks survive}
Let $(a,b)=b(u_a)$ be the form in Theorem~\ref{dich}, extended to all labels. Then $r$ is even.
Extend $a\mapsto u_a$ linearly to all labels, including inactive ones. Each active $a$ has an
active neighbor $b$. On their plane the third vertex is active and all three exchanges hold. On
its simple quotient the generators of $Q_a$ act by scalars on each block, including the
three-dimensional case. Thus $[Q_a,Q_a]$ acts nilpotently on $L_b$ by the single eigenvalue read
on the quotient. Since its elements have toral parts in $ku_a$, this implies nilpotence
everywhere. For inactive $a$ even $Q_a$ acts nilpotently. For distinct $a,b$, $Q_a\cap Q_b$ acts
nilpotently by the disjointness of their binary directions. Thus $[Q,Q]$ is a sum of ideals of
nilpotent operators. Its common kernel on each block and then on successive quotients
triangularizes $Q$ by the commuting quotient action. Its semisimple-part map $\pi$ is linear and
kills $[Q,Q]$.

Define $\pi(x^2)=q_a(x)u_a$ and $\pi([x,y])=\beta_a(x,y)u_a$ on $L_a$, with both forms zero for
inactive labels. Let $R_a$ be the zero set of $q_a$ in the radical of $\beta_a$. This is a
subspace, equal to the kernel of every adjacent active plane at $a$, and all of $L_a$ for
inactive $a$. Connectivity gives the same surviving dimension $m$ at every active label. For
$m>1$, $R_a=\operatorname{rad}\beta_a$ is $H$-stable by projecting Jacobi with one neutral
entry. Projecting Jacobi on labels $a,b,a+b$ gives the cyclic identity \eqref{polartrip} since
the extended vectors satisfy $u_{a+b}=u_a+u_b$ and $u_a,u_b$ are independent, including at
inactive labels where the scalar coefficient is zero. Thus $[R_a,L_b]\subseteq R_{a+b}$ for
distinct nonzero labels. Missing blocks are taken as zero.

For $m=1$ all polars are zero, each $I_a$ acts nilpotently, hence $H$ acts nilpotently and $R_a$
is the space of elements acting nilpotently on $L$. On an adjacent plane the norm-one coordinate
on each surviving line is unique. If successive cyclic structure constants are $p,q,s$, the
three squares give $pq=qs=sp=1$, hence $p=q=s=1$. This gives the mixed inclusion on adjacent
active pairs. On two inactive labels use \eqref{cosetnil}. For active $a$ and inactive $b$, if
$(a,b)=1$, $a+b$ is inactive by the switch at $a$. If $(a,b)=0$, \eqref{cosetnil} places each
bracket direction in $D_a\cap D_{a+b}=0$. This proves the mixed inclusion in both orders. In the
orthogonal active--inactive case, if $a+b$ is active its direction is a line distinct from
$ku_a$ by nondegeneracy of the alternating form. If inactive, its direction is zero. Thus the
intersection used here is zero in either case. Furthermore $[H,L_a]\subseteq R_a$. For active
$a$, write $H=\sum_{(a,b)=1}I_b$ by bisection. An active $b$ gives the claim by the
three-dimensional quotient. For inactive $b$, $a+b$ is also inactive and Jacobi puts the action
in $[L_b,L_{a+b}]$, already treated.

It remains to treat three pairwise orthogonal active labels $a,b,a+b$ when $m=1$. Their
generated section $K$ is nilpotent by the plane result. Suppose some mixed bracket acts
nonnilpotently on $L$. Choose a longest nonnilpotently acting right-nested word in homogeneous
nonzero-label generators of $K$, of length $l\ge2$. Its next lower central term $\gamma_{l+1}K$
acts nilpotently on $L$, since it is spanned by longer words, nilpotence is linear within each
block here, and graded nilpotence applies. It therefore also acts nilpotently on tensor powers
by taking sufficiently high powers of the diagonal action. Write the word as $[y,z]$ with outer
label $b'$ and inner label $c'$. These labels are nonzero and distinct by the preceding
assertions about $H$ and its action. Both belong to this plane, so their span is the whole
plane. Choose $\delta$ with $(\delta,c')=0$, $(\delta,b')=1$. On a tensor coset as in the proof
of \eqref{cosetnil} containing weight $\delta$, $z$ acts nilpotently and $[y,z]$ invertibly. On
a simple $K$-factor this latter action is central and nonzero, since $\gamma_{l+1}K$ kills the
factor. Switch along $y$ as in the proof of \eqref{cosetnil}. The new projection of $z$ must
still act nilpotently for general parameter, as $D_{c'}$ annihilates the coset. Its action on
the factor differs from that of $z$ by a nonzero scalar, impossible.

Thus in both cases the $R_a$ extend to an ideal by adjoining $\sum[R_a,L_a]$. For the action of
$[R_a,L_a]$ on a different block use Jacobi and the mixed inclusion. For its action on $L_a$ use
the bisection expression of $L_a$ as a sum of mixed products of other blocks, using a hyperplane
containing $a$. The $H$-stability handles the neutral action. This ideal is proper since active
blocks survive. Simplicity forces it to vanish. All actual labels are active and $M=m\le8$. For
$m=1$ the orthogonal products now vanish, $H=0$ by bisection, and the norm-one vectors give the
stated table.

For $m>1$ use the rank-two square formulas on adjacent blocks. On a plane through an adjacent
pair the quotient is now injective on every nonzero block. A relation between degree-zero
actions on those blocks in the quotient therefore holds on the original blocks as well, even
when the neutral kernel is nontrivial. In particular the actions of $x^2$ for $x\in L_a$ and of
$I_a$ are scalar there and zero on $L_a$. For an orthogonal label $c\ne a$ choose a common
neighbor $b$. Both $b,c+b$ are adjacent to $a$, and their mixed products span $L_c$. Thus those
actions vanish there by the derivation rule. It follows on generators that $x^2=q_a(x)u_a$ and
$I_a=ku_a$. Hence $H=T$ and $P=L$. On each adjacent triple Theorem~\ref{ranktwo} gives a
composition table by projection to the plane quotient.

Suppose $a,b$ are orthogonal with $c=a+b$ present, $x\in L_a,y\in L_b$, $z=[x,y]$. The square
rules give $[x,z]=[y,z]=0$. Switch along $x$, choosing the changed basis element to vanish on
$b$. The projected $b$-vector is $y+t z$. Its square belongs to $ku_b$ for general parameter
since $u_b$ is unchanged and the marking remains in the chosen open. But this square is
$q_b(y)u_b+t^2q_c(z)u_c$. Thus $q_c(z)=0$. This alone only proves singularity.

\minor{Excluding multiplicity eight}
There are two orthogonal labels $a,b$, since a complete graph gives full support and direction
dimension $r-1>1$. Choose a common neighbor $w$. On the four blocks of $w+\langle a,b\rangle$
both $u_a,u_b$ act as identity. All four occur by adjacent closure. Write their sum as $V$. On
$L_a+L_b$ use $\beta_a\perp\beta_b$. The space $L_{a+b}$, possibly zero, acts on $L_a+L_b$ by
commuting square-zero operators preserving this form infinitesimally. This follows from the
square rule, the toral self-bracket and the cyclic pairing. As in the proof of
Theorem~\ref{ranktwo} choose a Lagrangian flag $F_i$ lowered by these operators. For $s\in
F_i,t\in F_{i-1}^\perp$ the $L_{a+b}$ component of $[s,t]$ vanishes since it pairs to zero with
every $z$ in that space by $\beta([z,s],t)=0$. Hence on $V$ this bracket acts by the scalar
$\beta(s,t)$. Indeed for $s=s_a+s_b,t=t_a+t_b$ the two neutral summands act by
$\beta_a(s_a,t_a)$ and $\beta_b(s_b,t_b)$. Take the operators on $V$ of the $m$ adapted flag
vectors and their $m$ symplectic partners. The preceding calculation gives the directed
commutator relations of Section~\ref{sec} because the $j$th partner lies in $F_{i-1}^{\perp}$
for $i\le j$. The Jordan divisibility proof there now gives $2^m\mid4m$, excluding eight.

\minor{The rank of a putative orthogonal product}
Suppose some orthogonal product is nonzero and put $W=\langle a,b\rangle$, $c=a+b$. All three
nonzero vectors in $W$ are roots. Choose neighbors $w$ of $a,b$ and $w'$ of $a,c$. They induce
independent functionals on $W$, so $U=W+\langle w,w'\rangle$ is a nondegenerate four-space. Both
cosets $w+W,w'+W$ are full since the two directions of $W$ taking value one under each
functional span $W$. Some pair from the two cosets is adjacent, by varying one entry in $W$.
Their sum gives the remaining coset by the same argument. Thus every nonzero vector of $U$ is a root.

The binary symplectic transvections of $U$ are all available. They act transitively on ordered
independent orthogonal pairs. Indeed vectors with pairing one are exchanged by the transvection
along their sum, and those with pairing zero can be linked via a common neighbor. After aligning
the first vector of a symplectic basis, if two candidate partners are different and orthogonal,
first add the fixed vector to one partner. Now the partners have pairing one and the
transvection along their sum fixes the first vector. Continue on the perpendicular complement.
An ordered independent orthogonal pair extends to a symplectic basis, proving transitivity. The
symmetry from \eqref{switcheq} applies also to generic ranks of products of subspaces, which are
constructible by minors. In particular the dimensions of all $P_{c|a}=[L_a,L_b]$ inside $U$ for
such pairs agree. The three ranks of the tensor $\beta_c([x,y],z)$ are these three cyclic
dimensions. Indeed each flattening into the dual of one of the three spaces is the mixed product
of the other two followed by the nondegenerate polar identification, by \eqref{polartrip}. Here
and below $P_{c|a}$ denotes a linear span.

For $m=2$ the output is contained in the zero set of the split norm, the union of two lines. The
closure of a bilinear image is irreducible, hence the span is a line. For $m=4$ identify the
output norm with determinant on two-by-two matrices. Its product matrix has bihomogeneous
entries of bidegree $(1,1)$ and determinant identically zero. Over the polynomial ring factor it
into a column and a row by dividing a nonzero column by the gcd of its entries. Primitivity and
the vanishing determinant make the other column a polynomial multiple of the same primitive
column. The factors can be chosen bihomogeneous, since every divisor of a homogeneous polynomial
for either nonnegative grading is homogeneous by comparing highest and lowest degrees. If one is
constant the span lies in a totally singular plane. Otherwise the two factors depend linearly on
the first and second inputs respectively, up to interchange, so each input rank is at most two.
Equality of the three ranks bounds the output rank by two. If its rank is two, the product of
the factor image dimensions is two, so the span is again a totally singular plane.

For a neighbor $d$ of $c$ in $U$, the switch at $c$ fixes $a,b,c$ and exchanges $d,d+c$. Thus
\[
 \dim[P_{c|a},L_d]=\dim[P_{c|a},L_{d+c}].
\]
If the rank is two, choose the plane composition model with $L_c$ the left argument. The two
actions there are left multiplication by $A$ and by $\operatorname{adj}(A)$, adjoints for the
determinant polar. A totally singular plane has fixed image line or fixed kernel line, as the
sum of two independent rank-one matrices there is still singular. In the first case the spans of
the two left-multiplication images have dimensions two and four, and in the second case four and
two. To see the first case write the plane as $u\otimes (k^2)^*$ with $u$ fixed. Left
multiplication yields matrices with both columns in $ku$, while the adjugates have fixed kernel
and their images sweep all lines. Transposing interchanges the two cases. This contradicts
equality. Consequently all three ranks must be one for both $m$. The tensor is decomposable
since its flattenings have rank one. The functional on $L_a$ pairs against a generator of
$P_{a|c}$, and likewise for the other two.

\minor{The last switch}
Switch along $v\in L_w$ with $q_w(v)\ne0$ using the idempotent $p$ dual to $w$ and zero on
$a,b$. Then $p'=p+t v+s u_w$, $s^2+s=t^2q_w(v)$. The new projections of $x,y$ are
$(1+s)x+t[v,x]$ and $(1+s)y+t[v,y]$. Project their product back to the old label $c$ to get
\[
 (1+s)^2[x,y]+t^2[[v,x],[v,y]].
\]
Its two input ranks are at most one at a general point of the switch curve, since they cannot
exceed the two input ranks of the new orthogonal product. Each displayed summand is nonzero
there, since multiplication by $v$ on the two neighboring blocks is invertible. If both input
functionals of one summand were independent of their respective partners in the other summand,
the first flattening would have rank two. Thus at least one proportionality holds. These
conditions express vanishing of minors in $v$, and their union covers a dense open. One holds
identically, say the first. With $a_0,a_1$ generators of $P_{a|c},P_{a+w|c}$, cyclic pairing
converts this to $[v,a_1]\in k a_0$ for all $v\in L_w$.

In dimension four multiplication by a nonzero singular matrix has rank two, impossible. In
dimension two the relation gives $[a_0,a_1]=0$ by pairing with $L_w$. The three adjacent labels
$a,w,a+w$ are orthogonal to $c$. Their switches permute the three while fixing $c$. The
subspaces denoted by $P_{a|c}$ and $P_{a+w|c}$ are the images of the products on the other two
points of the respective orthogonal lines through $c$. They are therefore carried as labelled
data by these permutations. Vanishing of the product of two such subspaces is a rank-zero test,
obtained also by bracketing the corresponding products of the original blocks. Generic rank
symmetry makes the three corresponding singular lines multiply pairwise to zero. In $k\times k$
the trilinear pairing of the two inputs and output has exactly two complementary nonzero
coefficients in singular coordinate bases. Each chosen axis selects one of these coefficients.
At least two select the same coefficient, giving nonzero product. This final contradiction
proves vanishing.

\minor{Sufficiency of the plane data}
For $m=1$ the multiplication is exactly scalar extension of the alternating $J$-system product
of Kaplansky \cite{kap}. In the notation of \cite[\S5, (64)--(66)]{blls}, full nonzero support
gives $\mathrm{Kap}_2(r)$. For $r\ge6$ the level set $X=\{Q=1\}$ of a binary quadratic
refinement gives $\mathrm{Kap}_{4,\operatorname{Arf}(Q)}(r)$ when the stated support conditions
hold. Indeed for adjacent $a,b$ in this set, $Q(a+b)=1+1+1=1$. The same comparison makes no
assertion about the products for $m=2,4$.

For multiplicity one the identity $\sum_{\rm cyc}(a,b)(a+b,c)=0$ holds on all of $\Gamma$ by
cancellation. The support rule permits restriction. For larger multiplicities a single adjacent
plane satisfies all Lie identities by the rank-two construction, and two orthogonal blocks
commute with one another and with the other's self-brackets. Neutral identities hold by degrees.
On independent triples the only potentially nonzero double products occur with exactly two
edges, and then the displayed condition is Jacobi. No other data are required.

On each generator $x\in L_a$ of nonzero degree the adjoint square is the diagonal derivation
$q_a(x)u_a$, using $q_a(t e_a)=t^2$ for $m=1$. This follows on all generators by the plane laws
and orthogonality, and directly on $T$ when present. Hence $P=\ad L+T$ since $X$ spans and one
can take a vector of norm one at each label. The sum is closed under squares by polarization and
$[D,\ad x]=\ad(Dx)$ for derivations $D$. The center is graded, since it is stable under the
diagonal derivations. It is zero since the labels separate $T$ and a nonzero block vector has a
nonzero product on a neighboring plane. Thus we may identify $L$ with $\ad L$, and $P=L$ for
$m>1$. An ideal splits by the labels since it is stable under adjoint powers. A neutral ideal
must kill all generators. A nonzero block vector gives the whole neighboring blocks by
bracketing for $m=1$, and by first producing $u_a$ for $m>1$. Connectivity propagates this to
the entire algebra including its neutral part. The torus is self-centralizing in $P$, and a
general element of $T$ has this centralizer. Thus an open subset of $P$ has centralizer
dimension at most $r$. Since the high-power span is in the centralizer, Proposition~\ref{moore}
gives rank exactly $r$.

\end{proof}

\section{General position on simple quotients}\label{pre}

The semicontinuity assertion in the section argument above is one-sided. To transfer a generic
condition from a quotient's own marking variety to the marking induced from $L$ we also need a
dominance argument. We give it directly using formal power series. The smooth embedding space
discussed in \cite[\S1]{bfs} describes the target of this calculation. The weight comparison of
\cite[\S2.1, Proposition~2]{survey} provides a relabelling for a restricted module. Here we must
realize the prescribed variations on a particular simple quotient.

\begin{prop}\label{placementthm}
In the full branch, fix a finite list of uniformly constructible tests on marked simple section
quotients. Here each test, for fixed dimensions, is a constructible condition on the bracket and
ordered marking matrices in frames, invariant under change of frame. At a general marking of
$L$, for each specified section the induced marking has a Zariski open neighborhood on its own
marking component where these tests are constant. In particular all of them have their generic
values there, and stay constant along every formal switch starting at the induced marking.
\end{prop}
\begin{proof}
For any simple algebra $S$ with adjoint envelope $P_S$ and a maximum ordered marking
$p_1,\ldots,p_s$, linearize the idempotent and commutation equations. At a tangent vector
$(v_i)$ they read
\[
 [p_i,v_i]=v_i,\qquad [p_i,v_j]=[p_j,v_i].
\]
Consequently the neutral parts vanish and the parts of weight $a\ne0$ have the form $(v_i)_a=a_i
x_a$ for a single $x_a\in S_a$. Indeed an index with $a_i=1$ determines the entire tuple. The
tangent dimension is therefore at most $\sum_{a\ne0}\dim S_a$. The ambient unknowns $v_i$ lie in
$P_S$. Their nonzero weight components belong to $S$ because $[P_S,P_S]\subseteq S$ and a
nonzero weight is detected by some $p_j$. This explains the use of $S_a$ in the bound, including
for a nonrestrictable $S$.

These directions are simultaneously attained by a formal marking. For a current homogeneous $x$
with coefficients in the maximal ideal of a formal power series ring, set
\[
 F(x)=\sum_{j\ge0}x^{2^j},\qquad p_i'=p_i+a_i F(x).
\]
Here $x$ denotes the adjoint matrix. The sum converges in the parameter ideal and lies in the
scalar extension of $P_S$, which is closed under squares by polarization in a fixed basis. The
identities $F(x)^2=F(x)+x$, $[p_i,F(x)]=a_i x$ prove idempotence and commutation. Linear
independence persists by a unit minor. Process all nonzero labels in any fixed order, projecting
an initial basis at each step by the current weight projector and using fresh independent
parameters for its linear combination $x$. At the origin the moving projectors create no
additional first-order term because their outputs are multiplied by fresh parameters. Thus the
whole differential attains the preceding bound.

For precision, the homomorphism from the completed marking local ring to the formal power series
ring in these parameters is surjective since the linear terms span the cotangent space of the
latter. Conversely the completed local ring is a quotient of a power series ring in at most that
many variables, by lifting cotangent generators and successive approximation. The composite is
an isomorphism by the formal inverse function theorem, or recursive lifting by degree using the
invertible linear part. Hence the marking is smooth there and the formal family is dense in its
component. A regular function near the point vanishing on the family vanishes in the completed
local ring and thus in the local ring by Krull intersection (Tag \stag{00IP}).

In passing to an algebraically closed extension of $k$, simplicity of any fixed simple algebra
is preserved. A proper nonzero ideal after extension would produce a point on the closed ideal
incidence in a Grassmannian and hence a $k$-point by the Nullstellensatz on an affine chart (Tag
\stag{00FV}). The adjoint envelope also commutes with extension, since adjoining brackets and
squares of a basis suffices at each step. Its toral rank is unchanged by the polynomial minor
criterion of Proposition~\ref{moore}.

Now arrange that $U$ is the first $s$ directions in the original marking. Freeze the remaining
idempotents. Their common kernel $A$ in $L$ is fixed. The generated $K_U$ is a perfect ideal
therein with nilpotent quotient, since $H$ is nilpotent on itself. Thus $K_U$ is the stable
derived term of $A$, and $J_U$ is intrinsic to that fixed ideal. The required data are
constructible in the original marking. On constant-rank charts products span $K_U$. On each
Grassmannian of prospective ideals impose the closed bracket inclusions, including at degree
zero. The condition that a given dimension occurs and no larger proper dimension occurs is
constructible by Chevalley's theorem (Tag \stag{054K}), since these projections are of finite
type between varieties over $k$. Taking the difference of the images excludes all larger proper
dimensions. Moreover, the ideal of that largest dimension is unique by Theorem~\ref{sectionthm}.
Frame the quotient on the corresponding incidence variety and pull back the tests there.
Chevalley's constructibility theorem applied to projection, together with frame invariance and
uniqueness, gives constructible loci on the original marking space. This argument allows
inseparable changes of coordinates. No regular choice of the largest ideal as a function of the
marking is needed. All these incidences can be taken over the locally closed strata of constant
dimensions. Their set-theoretic images have the asserted meaning also at geometric points above
nonclosed points of the base. Indeed membership in a finite-type image is nonemptiness of a
fibre, and a nonempty finite-type fibre over an algebraically closed extension has a rational
point there. Complements and finite intersections therefore agree with the corresponding tests
after such an extension. Choose a general starting point where all these tests, as well as the
exchange and dimension conditions, are constant on an open neighborhood in the original component.

Set $S=K_U/J_U$. Lift a basis of every nonzero quotient block to the corresponding original
block and carry out just the formal switches inside $U$ using these lifts. The fixed projections
do not move. All old projections preserve $K_U,J_U$ since the latter is graded. The first $s$
idempotents induce a marking of $S$ in $P_S$, since Theorem~\ref{sectionthm} realizes all their
restrictions by powers of inner derivations. The other idempotents act by zero on $K_U$. The
corrections are powers of inner actions of $K_U$ and preserve both. Each step descends to the
very same formal switch in $S$. One may verify this first modulo each power of the parameter
ideal. The term $x^{2^j}$ becomes the $2^j$th power of the inner action of the current image of
$x$ on $S$. Only finitely many terms survive at each order, so the identities are compatible on
passage to the inverse limit. Indeed any current projector is a product of idempotents and their
complements and therefore commutes with descent.

Let $B$ be the formal power series ring of the switch parameters, one for each vector of the
chosen quotient bases. Every geometric point of $\operatorname{Spec}B$ maps into the original
open neighborhood, since any regular nonvanishing test at the origin is a unit in $B$. At each
such point $K_U$ is still the same stable derived term of the fixed $A$, since that term
commutes with field extension and mixed surjectivity persists. The fixed $J_U$ acts nilpotently
by Corollary~\ref{Jnil}. Since $S$ remains simple after extension, the fixed $J_U$ is still
maximal and is the unique largest proper ideal by Theorem~\ref{sectionthm}. This proves that the
tests on the induced marking of the fixed $S$ have their initial values at \emph{every}
geometric point of this family.

In particular, for any single switch at the induced marking in a nonzero quotient direction
$\bar x\in S_a$, take a lift $x\in L_a$ and use the same series $F(tx)$ upstairs. Its
restriction descends to $F(t\bar x)$ and the preceding argument over $k[[t]]$ gives constancy on
the geometric generic fibre of this switch.

Write $z$ for the initial marking of $S$ and $\mathcal O_z$ for its local ring on the marking
variety of $S$. The completed-coordinate calculation above identifies $\widehat{\mathcal O}_z$
with $B$, since the lifted parameters project to exactly the chosen quotient bases. By faithful
flatness of completion of a Noetherian local ring,
$\operatorname{Spec}B\to\operatorname{Spec}\mathcal O_z$ is surjective (Tags \stag{00MC} and
\stag{00HQ}). Thus no generalization of $z$ is in the constructible locus where a test changes
value. If the closure of this locus contained $z$, on some irreducible component of its closure
through $z$ that locus would contain a dense open set and hence the generic point (Tag
\stag{005K}). This would give such a generalization. Its closure therefore misses $z$, proving
the neighborhood assertion. Merely knowing that the generic value agrees with the value at $z$
would not suffice. Equivalently, surjectivity on spectra detects every irreducible subvariety
whose closure passes through $z$, including those supported on the boundary of the generic
locus. Finite intersection handles the specified list.

For nested sections $W\subseteq U$ of dimensions at least two, the proper ideal $K_W\cap J_U$
lies in $J_W$ since every nonzero block survives. The image generated in $S$ is $K_W/(K_W\cap
J_U)$, whose largest proper ideal is $J_W/(K_W\cap J_U)$. It therefore has the same final simple
quotient with the same labels.

At an induced full marking, exchanges on the original space descend to the quotient. In
particular the locus of full exchanges on that quotient is open and contains this marking. A
general point in its marking component then has all exchanges. Together with \eqref{dspan} this
gives all elementary changes of basis of the quotient at the level of the component stabilizer.
Thus the generic comparisons used on a simple section are available at the induced point for the
specified finite list. In using a list also include every binary relabelling of its tests. If an
auxiliary ring, frame or lift occurs in a test, the corresponding existence conditions are
imposed on the appropriate incidence variety before projection. Only intrinsic or explicitly
quantified conditions are transferred.
\end{proof}

\minor{Standing assumptions for the full branch}
From here on the source is simple, $r\ge3$, and the chosen marking is a general one in the full
alternative of Theorem~\ref{dich}. For $a,b$ distinct and nonzero, $q_{a,b}(x)$ denotes the
unique eigenvalue of $(\ad x)^2$ on $L_b$, $x\in L_a$. It is a quadratic form by the plane
quotient, with polar rank $0,2,4$ or $8$ according as the quotient multiplicity is $1,2,4$ or
$8$. It is zero at $b=0,a$ and additive as a function of $b$. For vectors in regular local
frames, a fixed high two-power of the eigenvalue is a regular function, since that power of the
operator is a scalar matrix. For instance a polar entry is computed by adding the quadratic
values at two basis vectors and their sum. Raising all entries of the resulting matrix to the
same two-power raises every minor to that power and leaves the rank unchanged. Thus these rank
and zero tests are constructible. An ideal or a subspace obtained by a unique incidence also
gives constructible tests by projection. The finitely many generic tests involving products,
subspaces, powers or ranks below can therefore be made simultaneously. If a choice of auxiliary
bases is used, we apply symmetry only to conditions invariant under that choice. The full group
in Theorem~\ref{dich} makes each such table uniform on tuples in a single binary orbit.

Consequently $M_s$ is independent of the $s$-space at this marking and
\[
 m\in\{1,2,4,8\},\qquad m=M_2\le M_3\le\cdots\le M_r=M.
\]
For monotonicity use nesting in Proposition~\ref{placementthm}. At $s=r$ all nonzero blocks
generate $L$ by the neutral spanning assertion of Section~\ref{sec}. For distinct nonzero labels
the product of the nonzero blocks is always onto by exchange.

\minor{A specialization rule for the two switches}
\phantomsection\label{border}
We record a useful consequence for Sections~\ref{inc} and~\ref{local}. Suppose a matrix of
scalars over $\overline{k((t))}$ has rank at most $s$. Border an $s$-rowed square minor by a row
and a column. Scale the last row, including its corner, by $t^{-2}$. Suppose each entry of this
scaled array is the sole eigenvalue of a matrix over $k[[t]]$. Specialize the array by reading
the sole eigenvalues of the reduced matrices. If the initial minor becomes invertible and the
last column above the corner becomes zero, the specialized corner is zero.

Indeed choose a common power $q$ of two at least the largest matrix size. For each entry
$\lambda$ the corresponding integral matrix has $q$-th power $\lambda^q I$. Hence $\lambda^q$
belongs to $k[[t]]$ and reduces to the $q$-th power of the specialized entry. The determinant of
the scaled array is zero. Raise it to the $q$-th power and reduce coefficientwise. The result is
the $q$-th power of the product of the specialized minor and the specialized corner. This proves
the rule, even if some eigenvalues do not belong to $k((t))$.

Equivalently one may use the residue notation below. Extend the valuation to the algebraic
closure by Tag \stag{00IA} applied to $k[[t]]$. Its restriction is the original valuation ring
since $t$ remains a nonunit. Each eigenvalue just considered is integral, and its residue is
uniquely determined by its $q$-th power in $k$. Neither argument assumes the existence of a
power series for that eigenvalue.

\section{Composition products on planes through a basis}\label{rowthree}

Suppose $M=m$. In this case a construction by endomorphisms needs no Jacobi or simplicity test
on a proposed multiplication table. Take $r\ge3$. Choose $m\in\{1,2,4,8\}$, spaces $V_a$ of
dimension $m$ at all nonzero labels and a binary basis $\mathcal E$ of $\Gamma$. On each plane
containing a basis label transport the three mixed products and the three norms of the rank-two
model to the three spaces, once per plane. For $m=1$ these are the cyclic products of three
basis vectors with norm the square of the coordinate. For $m>1$ use multiplication of the split
composition algebra in one direction and its polar adjoints in the other two. The
identifications may vary with the plane.

For $i\in\mathcal E$ write $q_{i,b}$ for the norm at $i$ in the plane of $i,b$. Require
additivity in $b$ after putting $q_{i,0}=q_{i,i}=0$. Write $q_i:V_i\to T$ for the resulting
quadratic map and $\beta_i$ for its polar. On $W=T\oplus\bigoplus_{a\ne0} V_a$ define
\[
 U_i(x)t=t_i x,\qquad U_i(x)y=\beta_i(x,y)\quad(y\in V_i),
 \qquad U_i(x)w=x*w\quad(w\in V_b,\ b\ne0,i).
\]
Here $*$ is the chosen mixed product. Let $S$ be the ordinary matrix Lie algebra generated by
the $U_i(x)$, graded by shifts of labels. Use these two finite conditions.
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt,topsep=3pt]
\item At one fixed basis label $j$, $\dim S_j=m$.
\item For a basis of each $S_a$, $a\ne0$, the square of the adjoint of each basis vector acts by
a scalar on each $S_i$, $i\in\mathcal E$.
\end{enumerate}
Repeatedly adjoining commutators with the generators computes $S$, since stabilization gives the
Lie algebra by Jacobi. There are at most $(\dim W)^2$ strict increases.

\begin{prop}\label{planesrowthree}
Every algebra in row 3 is obtained this way. Conversely the two tests give a simple algebra of
absolute rank $r$ with $M=m$ at a general marking in the full branch. The second condition is
automatic for $m=1,2$.
\end{prop}
\begin{proof}
Write $\widehat t$ for the operator zero on $T$ and scalar $t_b$ on $V_b$. The plane identities
and the zero diagonal give
\[
 U_i(x)^2=\widehat{q_i(x)},\qquad
 [U_i(x),U_i(y)]=\widehat{\beta_i(x,y)}.
\]
Indeed on $T$ and $V_i$ the square vanishes by $\beta_i(x,x)=0$ and $i(\beta_i(x,y))=0$. On the
other blocks it is the product of the two adjoint plane maps. For a shift-$b$ operator $Z$ on $W$,
\[
 (\ad U_i(x))^2 Z=[\widehat{q_i(x)},Z]=q_{i,b}(x)Z
\]
since $q_{i,d+b}(x)+q_{i,d}(x)=q_{i,b}(x)$ even when $d$ or $d+b$ is zero. Choose $x$ for each
$i$ with all $q_{i,b}(x)\ne0$ for $b\ne0,i$ by intersecting the corresponding open sets. Its
adjoint exchanges $S_b,S_{b+i}$ invertibly. The graph of these exchanges is connected on nonzero
labels. Remove a basis bit until one remains and connect two singletons through their sum. Thus
all these blocks have dimension $m$ and $S_i=U_i(V_i)$ by injectivity on evaluation at $T$.

The neutral block is spanned by the equal-label brackets. Indeed their span is stable under the
neutral block by Jacobi, and its action on each nonzero block preserves that block by degree.
Thus the sum of the span and all nonzero blocks is a subalgebra containing the generators. For
$a$ of support size at least two choose a basis bit $i$ of $a$. Then $S_a=[S_i,S_{a+i}]$, and
Jacobi gives
\[
 [S_a,S_a]\subset [S_i,S_i]+[S_{a+i},S_{a+i}].
\]
Induction gives $S_0\subset\widehat T$. All ideals split by labels since the adjoint squares
above separate two different labels $b,d$ by choosing $i\ne b+d$. A neutral ideal kills all the
basis blocks, hence is zero. Otherwise exchanges propagate a nonzero intersection to every
block. For $m=1$ this suffices. For $m>1$ take a nonzero $U_i(x)$ in the ideal and choose $y$
with $\beta_i(x,y)_j=1$ for some $j\ne i$ in $\mathcal E$. Bracketing gives a neutral element
acting as the identity on $S_j$, so the entire $S_j$ lies in the ideal. Exchanges and generation
give simplicity.

Let $T$ act on $S$ through commutators with $\widehat T$. This action is faithful since all
basis blocks occur. For each $i$ the single square chosen above has scalar function with binary
kernel $\{0,i\}$. Its iterated squares span the diagonal actions of $T_i$ by
Proposition~\ref{moore}, since the binary span of its eigenvalues has dimension $r-1$. For two
distinct $i$ these hyperplanes span $T$. Thus this whole torus lies in the adjoint envelope. A
derivation scalar on each generating block belongs to this torus, since its values on the basis
labels determine the additive scalar function and then its action on all Lie words. Thus the
second condition puts each tested square in $T$. This holds for every homogeneous vector by
polarization and $S_0\subset\widehat T$. For $m=1$ a degree-zero action on each generating block
is already scalar. For $m=2$ let $A=(\ad z)^2$ for homogeneous $z$. It preserves degrees and
kills $S_0$ since $[z,[z,t]]=0$ there. For $u\in S_i$, the commutator of $A$ with $(\ad u)^2$ is
zero because the latter is scalar on each degree. As $A$ is a derivation this gives
\[
 0=[A,(\ad u)^2]=[\ad(Au),\ad u]=\ad[Au,u].
\]
Hence $[Au,u]=0$ by faithfulness. A nonsingular two-dimensional plane polar now forces $Au\in
ku$ for all $u$, so $A$ acts by a scalar on $S_i$.

Consequently the envelope is $\ad S+T$. A general toral element has centralizer exactly $T$, so
the open centralizer bound and the Moore calculation give absolute rank $r$. The basis exchanges
persist on an open neighborhood of the indicated marking by nonzero determinants in local
frames. At a general point of its component every nonzero label is still present. For each basis
label $i$, the annihilator of $D_i$ is exactly $\{0,i\}$ by these exchanges and \eqref{dspan}.
Since $r\ge3$ this excludes the alternating case of Theorem~\ref{dich}. Fix two distinct basis
labels $i,j$. For $m>1$ the equal-label brackets of $S_i$ acting on $S_j$ have a matrix of
eigenvalues of rank $m$ at the given marking. Indeed it is the matrix of the nonsingular plane
polar. In local frames each such bracket acts with a single eigenvalue, whose fixed high
two-power can be read off a diagonal entry of the corresponding matrix power. The determinant of
this powered array remains nonzero near the given marking. Intersect that neighborhood with the
dense open full locus. There the single eigenvalues survive on the nonzero quotient block, so
the array is the entrywise Frobenius power of the pulled-back quotient polar matrix. Since a
plane quotient cannot have larger blocks than $S_i$, its multiplicity at a general marking is
exactly $m$. For $m=1$ it follows from the dimension alone.

Conversely the plane quotient at a general marking of an algebra in row 3 is injective on each
of its nonzero blocks. The mixed products thus agree with the transported plane products. The
square of any homogeneous adjoint of nonzero label is exactly scalar on each nonzero block by
the same injection. On its own block use a plane through that label and any other one. There the
square is zero on that block in the quotient and hence upstairs. The derivation rule now shows
the square kills all equal-label brackets, since the two equal scalar terms cancel. Its scalars
are additive by surjectivity of the mixed products. Polarization identifies the neutral space
faithfully with a subspace of $T$. On $L+T\subset\operatorname{Der}L$, identifying $L$ with its
adjoint image, the resulting action of $L_i$ is exactly $U_i$. These blocks generate $L$ by
mixed surjectivity and the equal-label brackets. This realizes $L$ faithfully as $S$ and
verifies both conditions.
\end{proof}

\section{One-dimensional plane quotients}\label{rowfour}

\minor{Coordinates in a one-dimensional plane quotient}
For this section and Section~\ref{scalar} assume $M>m=1$. Denote the kernel of the plane
projection at $a$ by $R_{a|b}$. On $L_a$ put
\[
 u_{a,b}(x)=\sqrt{q_{a,b}(x)}=\nu_a(x)_b,\qquad
 N_a=\ker\nu_a.
\]
Here $u_{a,0}=u_{a,a}=0$. These are linear functions of $x$ by the three-dimensional plane
model, and binary additive in $b$ by the unique square root. For $a,b$ distinct and nonzero,
$R_{a|b}=\ker u_{a,b}$ and, with $c=a+b$,
\begin{equation}\label{planeone}
 u_{c,a}([x,y])=u_{a,b}(x)u_{b,a}(y).
\end{equation}
Indeed the plane table in cyclic bases has all three products equal to the third basis vector.
Squared actions have the squares of the corresponding coordinates as eigenvalues. These values
survive under passage to the simple plane quotient. If $a,b,d$ are independent then
$u_{a,b},u_{a,d}$ are linearly independent. Otherwise by generic symmetry all the kernels at
each fixed label would coincide. For distinct $a,b$ this gives
$[N_a,L_b]=[R_{a|b},L_b]\subset R_{a+b|a}=N_{a+b}$.
These are nonzero proper block parts since $M>1$, contradicting the ideal argument of
Theorem~\ref{sectionthm}.

\begin{lem}\label{neutralone}
The semisimple part defines a linear map $\pi:Q\to T$, with restricted nilpotent kernel $Q_{\rm
n}$ containing $H$. In fact $[H,L_a]\subset N_a$ for every $a\ne0$.
\end{lem}
\begin{proof}
Every $I_b$ vanishes on all plane quotients through $b$, hence acts nilpotently on each other
block by the single eigenvalue property. On $L_b,H$ nilpotence holds by Section~\ref{sec}.
Summing ideals shows that $H$ acts nilpotently on $L$. As $[Q,Q]\subset H$, one may form a
common flag on each block by taking the common kernel of $H$ and then an eigenvector of the
commuting quotient, and repeating on successive quotients. By the single-eigenvalue property all
diagonal entries for a given $q$ agree on each block. These entries are precisely the values on
the labels of the semisimple part in $T$. Since the labels span, the resulting map $\pi$ is
linear and commutes with squaring. It is the identity on $T$, and its kernel is represented by
strictly triangular matrices on every block.

Fix $x\in L_a,h\in H$, and put $X=\ad x$. Vary the marking by the formal switch of
Proposition~\ref{placementthm} in direction $x$. Projecting $h$ onto the new neutral space gives
\[
 h(u)=h+uXh+\sum_{j\ge1}u^{2^j}X^{2^j}h .
\]
Use a basis dual to labels beginning with $a$. Only the first idempotent changes. The new
neutral projector on $H+L_a$ is one plus the moving idempotent. On $h$ every fixed toral term is
zero, so the positive powers of the nilpotent part of $X^2$ act as the corresponding powers of
$X^2$. The sum is finite since $X^2$ acts nilpotently on $H$. Start on the dense open subset of
the marking component where the full table and $m=1$ hold. The formal marking still belongs to
that open set at its generic point, since every local nonvanishing test has nonzero constant
term. Over an algebraic closure of the Laurent series field the first paragraph applies again,
so $h(u)$ acts nilpotently. The entries of $(\ad h(u))^{\dim L}$ are polynomials vanishing in
that field, hence vanish for all scalar $u$.

On $L_b+L_{a+b}$, $b\ne0,a$, consider the algebra $kh+I_a+L_a$. The subspace $I_a+[I_a,L_a]$ is
an ideal there. Indeed $h$ normalizes each summand, $[L_a,[I_a,L_a]]\subseteq I_a$, and
$I_a=[L_a,L_a]$. This ideal lies in the plane ideal because the entire neutral block of the
generated plane section dies in the cyclic quotient. By Corollary~\ref{Jnil} it acts strictly
triangularly on this pair of blocks. 

On any simple composition factor of $L_b+L_{a+b}$ for $kh+I_a+L_a$ this ideal therefore acts by
zero, as its common kernel is nonzero and stable. The image $A$ of $L_a$ commutes, and the image
$Y$ of $h$ normalizes $A$. All terms of $h(u)$ beyond the linear term are in $I_a$ because
$X^2H\subseteq I_a$ and $X^2 I_a\subseteq I_a$, hence $Y+u[Z,Y]$ is nilpotent for every $Z\in
A$. If $[Y,A]\ne0$, the last nonzero $(\ad Y)^j A$, $j\ge1$, commutes with $Y,A$ and contains a
nonzero scalar by Schur. For $[Z,Y]=c1$ with $c\ne0$, the nilpotent matrix $Y$ would give the
nonzero eigenvalue $uc$ for $Y+u[Z,Y]$ whenever $u\ne0$. Thus $[h,x]$ acts by zero on every
factor, hence nilpotently on this pair of blocks. Varying $b$ proves the assertion.
\end{proof}

Put $\nu(H)=0$. A line below consists of the three nonzero points of a binary plane. On
$a,b,c=a+b$ write $u_i$ for the coordinate at $i$ in \eqref{planeone}. Write $X=\nu(x)$ for a
homogeneous element $x$.
\begin{result}[Structure at plane multiplicity one]\label{fourchoices}
The neutral space vanishes. The algebra occurs among the following constructions.
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item Two-dimensional blocks obtained by identifying the local tables \eqref{fourtwo} on binary
three-spaces, with agreement on common lines.
\item Divergence-free fields $\bigoplus_{a\ne0}z_aD_a$ for $D\subset T$ of dimension at least
four such that independent binary quadruples remain independent on $D$. Here $D_a=D\cap T_a$.
\item The vector fields and closed two-forms of \eqref{fourfive} on a five-dimensional quotient,
or its closed graphs described there.
\item The scalar exterior construction of Theorem~\ref{scalarlift}, with the data in
\eqref{fourlow} and the rank and independence conditions below.
\end{enumerate}
In particular $M\le 2^{r-1}$. The constructions allow repetitions. The first three give ordinary
simple algebras directly. For the last construction the converse is given with the lifting argument.
\end{result}

\minor{A rank bound on an outside coordinate}
We will repeatedly use a consequence of the ideal argument in Section~\ref{sec}. A system
$Z_a\subseteq L_a$ stable under all mixed products gives an ideal upon adjoining
$\sum_a[Z_a,L_a]$. No hypothesis on the neutral action is necessary. Indeed Jacobi handles the
action of this sum on $L_b$ for a term with $a\ne b$, and for $a=b$ one first writes
$L_b=[L_i,L_{i+b}]$ with $i\ne0,b$. Thus stability holds under the nonzero generators. A simple
source rules out any such system with a nonzero part and a proper part.

For independent $a,b,d$, let $G(x,y)=u_{c,d}([x,y])$ on $L_a\times L_b$, $c=a+b$. Put $J_i=\ker
u_i$ on the line and let $J$ be the nilpotent plane ideal with these nonzero blocks. We show
\[
 \rk G\le4,\qquad \rk G|_{J_a\times J_b}\le2.
\]
Removing one row and one column can lower the rank by at most two, so only the latter inequality
needs proof. If its rank is positive then all three cyclic ranks are equal and positive by
general symmetry. On $V=\bigoplus_{j\in d+\langle a,b\rangle} L_j$ each $w\in J_i$ has unique
eigenvalue $\chi_i(w)=u_{i,d}(w)$ by its square on each block. Let $p_i\in V^*$ restrict to
$u_{j,i}$ on each summand. By \eqref{planeone},
\[
 p_c=p_a+p_b,\qquad w p_i=\chi_i(w)p_i\quad(w\in J_i).
\]
Here the action in the dual is by precomposition since the characteristic is two. Pass to a
simple quotient of the $J$-module generated by these three forms, keeping the same notation for
their images. If one image vanished, the two remaining ones would have a common nonzero value,
an eigenvector for both corresponding blocks. Their commutators would kill it. But a pair with
nonzero restricted pairing has commutator in the third block with nonzero unique eigenvalue. In
particular this argument works on the quotient because an operator with a single eigenvalue on
$V^*$ has that same eigenvalue on every nonzero invariant subquotient.

The last nonzero image in the lower central series of $J$ consists of scalars by Schur's lemma.
It occurs at depth at least two. Choose a nonzero commutator there using a homogeneous element
$z$ of the preceding term and a homogeneous element of $J$. The two labels are nonzero and
different, since $H$ acts nilpotently and $\nu([H,L])=0$. After relabelling take $z$ at $c$.
Subtract the unique eigenvalues from the actions of $x\in J_a,y\in J_b,z$, writing $X',Y',Z'$. Then
\[
 [X',Z']=\beta(x)1,\quad [Y',Z']=\alpha(y)1,\quad
 P=Z'p_a=Z'p_b,\; X'P=\beta(x)p_a,\; Y'P=\alpha(y)p_b .
\]
One functional is nonzero, so $P\ne0$. For $x\in\ker\beta,y\in\ker\alpha$ the commutator kills
$P$, hence $G(x,y)=0$ by its unique eigenvalue. The two kernels each have codimension at most
one, giving rank at most two. Relabelling does not affect the conclusion since the three cyclic
ranks coincide.

\minor{Derivatives of the three quotient coordinates}
For a line $\ell$ let $K_\ell=\{q\in Q_{\rm n}:u_i q=0\}$, $i\in\ell$, using right composition.
It is independent of $i$. Indeed
\begin{equation}\label{fourder}
 (u_c q)([x,y])=(u_a q)(x)u_b(y)+u_a(x)(u_b q)(y).
\end{equation}
If the left side vanishes, testing against vectors with $u_a=1$ or $u_b=1$ shows that the two
forms on the right are scalar multiples of the old forms, hence zero by nilpotence. The same
argument applies to the cyclic presentations of the line. In particular $q\mapsto u_i q\bmod
ku_i$ has kernel $K_\ell$. Write $h=\operatorname{codim}_{Q_{\rm n}}K_\ell$, uniform by general
symmetry. In fact $\pi$ and the line forms are constructible by taking unique roots of
high-power scalar entries in local frames. Thus $K_\ell$ and the relative ranks of its
intersections below are constructible. We need only discuss $h>0$ for the moment. Successive
actions on these forms commute, since the annihilator of $[H,L]$ in the dual is $Q$-stable and
$[Q,Q]\subset H$.

If $u_c pq=0$ for $p,q\in Q_{\rm n}$, differentiating \eqref{fourder} again and reducing modulo
the original forms yields
\[
 \overline{u_a p}\otimes\overline{u_b q}
 +\overline{u_a q}\otimes\overline{u_b p}=0.
\]
Thus their classes modulo $K_\ell$ are dependent, and when both are nonzero $p^2,q^2\in K_\ell$
by commutation. Put $V_d=(1-\pi)Q_d$. These spaces span $Q_{\rm n}$ by the linearity of $\pi$
and the spanning assertion for $Q_d$. For $d\in\ell$ and $x\in L_d$, the square $x^2$ acts in
the cyclic quotient by its scalar eigenvalue on each of the three blocks, including zero on its
own block. The induced actions of $Q_d$ are consequently diagonal there and agree with the
actions of their semisimple parts. Thus $V_d\subseteq K_\ell$. Since $h>0$, some outside $V_d$
has nonzero image modulo $K_\ell$, and general symmetry gives this for every outside $d$. Write
$K_{ac}$ for the line through $a,c$. For independent $a,c,d$ take $p\in K_{cd}$ and $q\in
K_{c,a+d}$. Then $u_{c,a}pq=0$ by additivity and commutation. Indeed
$u_{c,a}=u_{c,d}+u_{c,a+d}$, the first summand kills $p$, and the second kills $q$ which
commutes with $p$ on the forms in question. Both subspaces have nonzero image modulo $K_{ca}$,
since they contain $V_d,V_{a+d}$ respectively. The tensor equation above forces each pair of
nonzero images, one from each subspace, to be proportional. Fixing one input and then the other
proves that the two images are the same line. In particular every $V_d$ squares into $K_{ca}$,
hence all of $Q_{\rm n}$ does since the cross terms are in $H$. Interchanging $a,d$ and noting
$u_{c,a}v=u_{c,d}v$ on $V_{a+d}$ gives
\[
 u_{c,a}V_d=u_{c,d}V_a,\qquad \dim u_{c,a}V_d=1.
\]

\minor{Why there is only one derivative}
With $b=a+c$ choose $p\in V_d,q\in V_a$ so that $D_c=u_c p=u_{c,d}q\ne0$. Put $D_i=u_i p$ on the
line for this calculation. Each $u_i,D_i$ is an independent pair, $D_i p=0$ and $u_i q=D_i q=0$.
Define a linear form $\lambda$ on $L_a$ by
\[
 u_{c,d}(x^2-\pi(x^2))=\lambda(x)^2D_c ,
\]
where squares denote adjoint squares. Polarization lies in $H$, so this definition is linear
after taking roots. The form is nonzero since otherwise $u_{c,d}$ is an eigenvector for the
generators of $Q_a$, hence for $Q_a$, contrary to $u_{c,d}V_a\ne0$. Indeed an eigenvalue on this
dual line must be the sole eigenvalue on the block, so its removal would give zero.
Interchanging $c,d$ preserves its kernel by the definition of $K_{cd}$. For $z\in L_c$ we have
\begin{align}
 G(x,[x,z])&=u_a(x)^2 u_{c,d}(z)+\lambda(x)^2D_c(z),\label{foursq}\\
 G(px,y)+G(x,py)&=0,\notag\\
 G(qx,y)+G(x,qy)&=D_a(x)u_b(y)+u_a(x)D_b(y).\notag
\end{align}
Here the first line expands the action of $x^2$ on $z$. The second and third lines use the
derivation rule, $u_{c,d}p=0$ and $u_{c,d}q=D_c$. For $x$ in the left radical the first identity
is zero for all $z$. The forms $u_{c,d},D_c$ are independent since $D_c=u_{c,d}q\ne0$ and $q$ is
nilpotent. Thus $u_a$ kills the radical. Interchange $a,b$ to obtain the assertion for $u_b$ on
the right, using $V_b$ in place of $V_a$. Both radicals are stable under $p$ by the second
identity, hence killed by $D_a,D_b$ respectively and stable under $q$ by the third.

Pass to the paired quotients and denote the representatives of $u_a,D_a$ on the right by
$y_u,y_D$ and of $u_b,D_b$ on the left by $x_u,x_D$. The two representative planes pair to zero.
Indeed $py_u=y_D,px_u=x_D$ and $p$ kills both $D$ representatives. Thus $G(x_D,y_D)=0$ and the
two off-diagonal entries agree, say $s$. Substitution of $x_D,y_u$ in the $q$ identity gives
\[
 0=u_a(qx_D)+D_b(qy_u)=
 D_a(x_D)u_b(y_u)+u_a(x_D)D_b(y_u)=s^2.
\] Finally choose $u_c(z)=0,D_c(z)=1$. The identity
\[
 G([z,y],y')=G([z,y'],y)
\]
follows from $\nu([H,L])=0$. Use lifts of $y_u,y_D$ in that order. The left side is $u_b(y_u)$
by \eqref{fourder}, the right zero by \eqref{planeone}. This proves the assertion. The paired
quotients consequently have dimension at least four, hence exactly four. The two planes are
exact annihilators of each other. For $u_a(x)=D_a(x)=0$ also $u_b([x,z])=D_b([x,z])=0$, by the
line identity and its derivative. Modulo the radicals, $x$ and $[x,z]$ therefore lie in the
respective representative planes. Their pairing vanishes. Varying $z$ in \eqref{foursq} shows
that $\lambda$ vanishes on $\ker u_a\cap\ker D_a$, or equivalently
\[
 \lambda\in ku_{a,c}+u_{a,c}V_d.
\]

If $h\ge2$, hold $a,c$ fixed and vary $d$ outside. The maps $V_a\to L_c^*$, $v\mapsto u_{c,d}v$,
have rank one, binary sums of rank at most one, and images spanning $u_{c,a}Q_{\rm n}$ of
dimension $h$. Two having different images must have equal kernels by the rank of their sum.
Comparing every other map with one of these gives a common kernel. For this fixed $a,c$ all the
forms $\lambda$ defined using different outside $d$ therefore have the same kernel. Indeed they
detect whether $x^2-\pi(x^2)$ belongs to this common kernel in $V_a$. As nonzero linear forms
they span the same line. Intersecting the last inclusions over $d$ gives this line equal to
$ku_{a,c}$, since $u_{a,c}Q_{\rm n}$ misses $ku_{a,c}$ by nilpotence and the lines $u_{a,c}V_d$
span it. Interchanging $c,d$ gives $ku_{a,d}$, impossible since $V_d$ kills this form but acts
nontrivially on $u_{a,c}$. Thus $h=1$.

\minor{The scalar coordinate when $h=1$}
For fixed $a$ the maps $q\mapsto u_{a,b}q$ have rank one and distinct kernels for different
lines. Their sums have rank at most one, so their images are one common $kf_a$. Commutation and
the square assertion show $f_a Q_{\rm n}=0$ by writing any $q$ as a multiple of one fixed
derivative plus an element of its kernel. The forms $X_b,X_d$ for independent $a,b,d$ are
independent modulo $kf_a$, since their derivative kernels differ. On each line \eqref{fourder}
gives, for some nonzero $t_{a,b}$,
\[
 f_c([x,y])=t_{a,b}X_b f_b(y)+t_{b,a}Y_a f_a(x),
 \qquad t_{a,b}t_{a,c}=1 .
\]
Indeed the $t$'s are ratios of the three proportional derivative functionals on $Q_{\rm n}$. For
$f_a(x)=f_b(y)=0$ apply Jacobi with $f_d(z)=1$ to get
\[
 \nu_c([x,y])_d=
 \frac{t_{b,d}t_{a,b+d}}{t_{c,d}}Y_dX_{b+d}
 +\frac{t_{a,d}t_{b,a+d}}{t_{c,d}}X_dY_{a+d}.
\]
Replacing $d$ by $a+d$ adds $X_bY_a$ on the left. On the right the first product then reads
$(Y_a+Y_d)(X_b+X_d)$, the second $X_dY_d$. In the original right side neither contributed
$X_bY_a$. Comparing this coefficient, legitimate by the two independent pairs of evaluations on
the function kernels, makes the first fraction at $a+d$ equal to one. Thus
$t_{b,d}t_{a,b+d}=t_{a+b,d}$. The edge weights $t_{i+j,i}$ from $i$ to $j$ compose on
independent triangles, hence on dependent triangles by inserting an outside vertex. They are
ratios $s_i/s_j$, and replacing $f_i$ by $s_i f_i$ normalizes all coefficients to one.

With $f|_H=0$ we have proved for all homogeneous inputs
\begin{equation}\label{fourlow}
 f([x,y])=X_b f(y)+Y_a f(x),\qquad
 \nu([x,y])_a=\nu([x,y])_b=X_bY_a .
\end{equation}
Indeed the equal-label case is immediate, and $f_aH=0$ handles neutral inputs. On each nonzero
block $f$ is onto and on its kernel $X_b,X_d$ can be freely prescribed for independent $a,b,d$.
Also $\rk G=4$. These are precisely the inputs to the scalar lifting argument.

\minor{The two external ranks when $h=0$}
Now $u_{a,b}Q_{\rm n}=0$ on all lines. Thus $G(x,[x,z])=u_a(x)^2u_{c,d}(z)$. Pass to the paired
quotients of $G$. The actions of $z\in L_c$ in both directions descend by the symmetry
$G([z,y],y')=G([z,y'],y)$ and its transpose. Again let $x_u,y_u$ represent $u_b,u_a$, which
descend by the square formula. By symmetry and \eqref{planeone}, $[z,x_u]=u_c(z)y_u$ and
$[z,y_u]=u_c(z)x_u$. Substituting $x_u$ in the square formula gives
\[
 u_c(z)G(x_u,y_u)=G(x_u,y_u)^2 u_{c,d}(z).
\]
Independence gives $G(x_u,y_u)=0$. Write $s=\rk G$. In the paired quotients of dimension $s$,
the annihilator of the $u_b$-hyperplane is $kx_u$, now contained in the $u_a$-hyperplane.
Similarly the other annihilator is $ky_u$. The restricted pairing has rank $s-2$ and is perfect
after division by these two lines. On them each direction of $z$ corresponds to an alternating
form by symmetry and the square formula. When $u_c(z)\ne0$ it is nonsingular since the original
exchange is invertible and interchanges all the subspaces used in passing to these quotients.
Thus $s-2$ is even and nonnegative. With the earlier bound $s\le4$ we obtain
\[
 \rk G\in\{2,4\},\qquad \rk G|_{J_a\times J_b}=\rk G-2.
\]

\minor{Rank two detects all vectors}
If $\rk G=2$, then for $X_b=0$ we can write
\[
 \nu([x,y])=Y_a T_{a,b}(x),\qquad T_{a,b}(x)_a=T_{a,b}(x)_b=0.
\]
Indeed the left side vanishes for $Y_a=0$ at every coordinate by the restricted rank and
\eqref{planeone}. Set $N_a=\ker\nu_a$. For $x\in N_a,y\in N_b$ apply Jacobi with a third label
$d$ outside the line. Writing $Z=\nu_d(z)$ gives
\begin{align*}
 (Z_a+Z_b)T_{c,d}([x,y])={}&Z_b T_{b,d}(y)_a T_{a,b+d}(x)\\
 &+ Z_a T_{a,d}(x)_b T_{b,a+d}(y).
\end{align*}
The coefficients of $Z_a$ and $Z_b$ on the right must agree since the two evaluations are free.
Evaluate their equality at $b$. The factor $T_{b,a+d}(y)_b$ vanishes, so $T_{b,d}(y)_a
T_{a,b+d}(x)_b=0$. If the outside evaluation of $T$ on $N$ were nonzero anywhere, general
symmetry would allow both factors to be nonzero independently. Thus $[N_a,L_b]\subset N_c$ and
simplicity gives $N=0$. Consequently $Q_{\rm n}=0$ by $h=0$ and faithfulness on the generators.
In particular $H=0$ and all squares on each block are scalar. The same calculation applies to
$X_b=X_d=Y_a=Y_d=0$, since $\nu([x,y])=0$ and $X_{b+d}=Y_{a+d}=0$. It yields
\[
 T_{a,b}(x)_d=0\quad\text{if }X_b=X_d=0 .
\]

\minor{Divergence-free fields for $M\ge3$}
Identify each block with its vector image $D_a$. Any at most $M$ independent labels modulo $a$
restrict independently to $D_a$ by general symmetry, as some $M$ coordinate evaluations form a
basis. For $X_b=0$ each outside evaluation of $T_{a,b}$ is proportional to $X_d$. Compare
$d,e,d+e$ for $d,e$ independent modulo the line. These two coordinates are free, so the
constants agree, and translations within the line preserve them. Thus $T_{a,b}(x)=t_{a,b}X$ and
$t_{a,b}t_{a+b,b}=1$ by a square. This gives
$D_a\cap\ker b=D_a\cap D_b$
by transporting to $a+b$ and using the other point of the line. For independent $a,b,d$ the two
distinct hyperplanes $D_d\cap D_a,D_d\cap D_b$ span $D_d$. Handling $a+b$ through an outside
point gives $D=\sum D_i=D_a+D_b$, of dimension $M+1$, and $D_a=D\cap T_a$. Independent
quadruples remain independent on $D$.

Choose $0\ne Z\in D_d$ with $Z_a=Z_b=0$. For $(X_b,X_d)=(1,0),(Y_a,Y_d)=(0,1)$, and then for
both pairs $(0,1)$, Jacobi gives respectively
\[
 t_{b,a}t_{d,a+b}=t_{d,b}t_{b+d,a},\qquad
 t_{d,b}t_{b+d,a}=t_{d,a}t_{a+d,b}.
\]
The first equality exchanged in $a,b$ and the second together give $t_{a,b}=t_{b,a}$. The square
relation makes the two edge values at any point of a line reciprocal. Around the three points
the values alternate between $t_{a,b}$ and $t_{a,b}^{-1}$, so $t_{a,b}^2=1$ and $t_{a,b}=1$ in
characteristic two. The general product now has the form
\[
 X_bY+Y_aX+X_bY_a W_{ab},\qquad W_{ab}\in D_a\cap D_b .
\]
Take $X_b=Y_a=1,X_d=Y_d=0,Z_a=1,Z_b=0$. Jacobi gives
$W_{a+d,b}+W_{ab}=W_{ab}(d)(Z+W_{a+b,d})$.
Varying $Z$ in a nonzero direction proves $W_{ab}(d)=0$, so $W_{ab}=0$. Conversely the resulting
product is the commutator on derivations $z_a X:z_b\mapsto X_bz_{a+b}$ of the binary group
algebra, and has scalar square $X_b^2$ on block $b$.

\minor{The volume in the full direction case}
Choose a binary basis $e_i$ and put $x_i=1+z_{e_i}$, $s_i=1+x_i$, $g=\prod_i s_i$. Then
$k[\Gamma]=k[x_1,\ldots,x_r]/(x_i^2)$, since the generators have square zero and both algebras
have dimension $2^r$. The dual diagonal fields are $\delta_i=s_i\partial_{x_i}$, with dual forms
$\theta_i=s_i\,\mathrm dx_i$, since $s_i^2=1$. Relative to
$\omega=\theta_1\wedge\cdots\wedge\theta_r=g\,\mathrm dx_1\wedge\cdots\wedge\mathrm dx_r$, every
$\delta_i$ has divergence zero. Thus $z_a X$ has divergence $z_a X_a$. When $D=T$, the nonzero
blocks in this construction give the derived algebra of all fields preserving $\omega$. Indeed
equal labels give zero, the neutral fields commute, and bracketing with a diagonal field
recovers every nonzero block.

Compare \cite[\S\S1.7--1.8 and (3.7)]{bglss}. In these coordinates the density can be reduced to
$1+x_1\cdots x_r$. To remove a nonconstant monomial $u$ of degree less than $r$, choose $x_i$
missing from $u$ and substitute $x_i\mapsto x_i(1+u)$. The Jacobian is $1+u$. Terms containing
$x_i$ stay unchanged because $(1+u)^2=1$. The constant term cancels the coefficient of $u$
through the Jacobian, and the other changes occur in higher degrees. All coefficients stay
binary and the top coefficient stays one. Work in ascending degree. This calculation uses only
the given volume.

\minor{A two-dimensional table on each three-space}
For $M=2$ use $X|_U$ on a binary three-space $U$ through $a$. This identifies the block with
$U_a^*=\{X\in\operatorname{Hom}_{\mathbb F_2}(U,k):X_a=0\}$. We prove that for some scalar $p$
and additive $w:U\to k$, writing $D_i=p+w_i\ne0$ for $i\ne0$ and $\sigma=pw+w^2$ pointwise, the
product for distinct nonzero $a,b$ is
\begin{equation}\label{fourtwo}
 \frac{D_{a+b}}{D_a}Y_a X+\frac{D_{a+b}}{D_b}X_b Y+
             \frac{X_bY_a}{D_aD_b}\sigma .
\end{equation}
To verify this let $a,b,d$ be independent in $U$. On the line the output evaluates to $X_bY_a$,
and at $d$ it evaluates to
\[
 A_{ab}^d X_bY_a+B_{ab}X_dY_a+B_{ba}X_bY_d
\]
by the restricted rank. Adding $a$ to $d$ preserves $B$ and adds $1+B_{ba}$ to $A$ by the line
evaluation, and likewise on adding $b$. Acting twice by the same $x$ gives
\[
 B_{a+b,a}B_{ba}=1,\quad B_{a,a+b}=B_{ab}/B_{ba},\quad
 A_{a,a+b}^d=A_{ab}^d/B_{ba}.
\]
Here and below $A_{ab}^d=A_{ba}^d$. For clarity abbreviate
\[
 A=A_{ab}^d,\quad A'=A_{a+b,d}^a,\quad I'=A_{a+d,b}^a .
\]
Let $R=\nu([x,y])$, $S=\nu([y,z])$, $T'=\nu([z,x])$ on $U$ in this calculation. Evaluated at
$a$, the three cyclic summands of Jacobi are
\begin{align*}
 &A'R_d(Z_a+Z_b)+B_{a+b,d}X_bY_a(Z_a+Z_b)+B_{d,a+b}R_dZ_a,\\
 &S_a(X_b+X_d),\\
 &I'T'_b(Y_a+Y_d)+B_{a+d,b}X_d Z_a(Y_a+Y_d)+B_{b,a+d}T'_bY_a .
\end{align*}
In their sum the coefficients of $X_bY_dZ_b,X_bY_aZ_b,X_bY_aZ_a,X_bY_dZ_a$ respectively give
\begin{align*}
 B_{ba}A'&=A_{bd}^a,\qquad AA'+B_{a+b,d}=B_{bd},\\
 A(A'+B_{d,a+b})+B_{a+b,d}+B_{ad}(I'+B_{b,a+d})&=0,\\
 B_{ba}(A'+B_{d,a+b})+B_{db}+B_{ad}I'&=0 .
\end{align*}
Interchanging $b,d$ and the corresponding inputs gives the other four coefficients, namely those
with $X_d$ in place of $X_b$ and all four choices of $Y_a,Y_d$ and $Z_a,Z_b$. These tests
exhaust the trilinear polynomial at $a$ since each input has two free evaluations. Evaluations
at $b,d$ follow by permutation.

If one $A$ vanishes all vanish by general symmetry, and the translation identity gives $B=1$,
hence $p=1,w=0$. Otherwise replacing $x$ by $x+a$ or $x+y$ in $A_{xy}^a$ divides it by $B_{xa}$
or $B_{xy}$ respectively, by the first Jacobi equation and the square equation. Compare
$x\mapsto x+a\mapsto x+a+y$ with $y\mapsto y+a$, then $x\mapsto x+y+a$, then $y+a\mapsto y$. The
first path divides by $B_{xa}B_{x+a,y}$, the second by $B_{ya}B_{x,a+y}B_{y+a,a}$. The two
factors changing $y$ cancel, giving $B_{xa}B_{x+a,y}=B_{x,a+y}$. This is the triangle rule on
independent vertices. The inverse rule follows from the square equation, and dependent triangles
follow through an outside vertex. Therefore $B_{ij}=D_{i+j}/D_i$ for some nonzero $D_i$. The
same replacements and interchange generate all changes of a complementary basis to $a$, so
$A_{xy}^aD_xD_y=t_a$ is independent of $x,y$.

The translation identity gives $t_d+t_{d+a}=D_a(D_b+D_{a+b})$. For two different nonzero classes
of $b$ modulo $a$ take $d$ in the third class. Thus $D_b+D_{a+b}$ depends only on $a$, and by
symmetry $D_a+D_b+D_{a+b}$ is constant, say $p$. Now $w_a=D_a+p$ extends additively, so
$\sigma_a=D_aw_a$ does also, and $t_a=\sigma_a+q$ for one constant $q$ on nonzero points.
Multiplying the second Jacobi equation by $D_aD_bD_{a+b}D_d$ gives $t_a
t_d=D_aD_d(D_{a+b}D_{b+d}+D_bD_{a+b+d})=\sigma_a\sigma_d$. If $q\ne0$, all pair sums
$\sigma_a+\sigma_d$ would equal $q$, impossible on three points. This proves \eqref{fourtwo}.

Conversely the displayed table satisfies the line evaluations, square equations and first two
Jacobi equations by substitution, using
$D_{a+b}D_{b+d}+D_bD_{a+b+d}=w_aw_d$.
Adding the second equation to the third and multiplying by $D_aD_b$, and multiplying the fourth
by $D_bD_d$, leaves respectively
\begin{align*}
 w_dD_{a+b+d}+D_aD_{b+d}+w_aD_a+D_{a+d}D_{a+b+d}&=0,\\
 w_aD_a+D_{a+b}D_{a+b+d}+D_bD_{b+d}+w_aD_d&=0,
\end{align*}
both immediate from $D_i=p+w_i$. This proves Jacobi on independent triples by permutation and
evaluation. A dependent triple of distinct labels gives only equal-label brackets, defined to be
zero. Two equal labels use polarization of the scalar square. Take abstract two-dimensional
blocks, isomorphisms with the $U_a^*$ for each $U$ and require agreement of these products on
intersections. Every triple is covered, giving a Lie algebra. The squared coordinate $X_b^2$
agrees on intersections by the actual square of the action. Uniqueness of square roots gives the
same $X_b$ in every three-space containing $a,b$. The resulting function of $b$ is additive
since $a$ and any two arguments fit in one three-space.

In both rank-two constructions the diagonal squares separate labels. For different labels choose
an acting label other than their sum and take a vector nonzero at the sum. These diagonal
operators give weight projections by interpolation, so ideals are graded. Any nonzero
homogeneous vector is nonzero at some other label, and its square puts that entire block in the
ideal. Choosing vectors there nonzero on any prescribed other label gives every block. This
proves ordinary simplicity. In these two models the diagonal squares lie in the torus and their
high powers separate all labels. By Proposition~\ref{moore} they generate the entire label torus
restrictively. The envelope is $L+T$ with zero weight part $T$, so the open centralizer bound
gives absolute rank $r$.

\minor{Rank four with no derivatives. The section kernel}
Fix a three-space $U$ and a line $\ell=\{a,b,c\}$ in it. Continue to write $J_i=\ker u_i$,
$\chi_i=u_{i,d}$ for $d$ outside the line in $U$, and put $\beta_{ij}(x,y)=\chi_k([x,y])$ on
$J_i\times J_j$ for $\{i,j,k\}=\ell$. Here $\chi_i$ is used on $J_i$, where its value is
independent of the choice of $d$. The forms $\beta_{ij}$ have rank two by the restricted rank
calculation, since $[J_i,J_j]\subseteq J_k$. On their paired two-dimensional quotients, the two
actions of $z\in L_k$ are alternating forms as proved above. Each is a scalar linear function of
$z$ times the fixed alternating matrix in dual bases. Their composition is scalar and has only
eigenvalue $u_k(z)^2$. Thus both linear functions are nonzero multiples of $u_k$ by
factorization. In particular $J_k$ acts trivially there.

Let $B_i$ be the intersection in $J_i$ of its two radicals against the other points. The trivial
action just proved gives $[J_j,J_k]\subset B_i$. Put $H'=\sum_{i\in\ell}[J_i,J_i]$. Then
$[H',J_i]\subset B_i$. For $j\ne i$, Jacobi puts $[[J_j,J_j],J_i]$ in $[J_j,J_{i+j}]\subset
B_i$. For $h\in[J_i,J_i]$ use $\beta_{ij}([h,x],y)=\beta_{ij}(x,[h,y])$ for $x\in J_i,y\in J_j$,
which follows from $\nu([H,L])=0$. The right side vanishes by the result just proved at $j$, for
both choices of $j\ne i$. The space $\mathfrak j=H'+\sum_{i\in\ell}J_i$ is a subalgebra of the
nilpotent plane ideal. Indeed $H$ preserves each $J_i$ since $\nu([H,L])=0$, hence also $H'$ by
Jacobi. In $\mathfrak j$ every nonzero-label part of the derived algebra is therefore in $B_i$.
A nonzero-label bracket in the third lower central term either has a neutral input or brackets
$B_j$ with $J_k$ for distinct $j,k$. Its $\chi_{j+k}$-value in the latter case is
$\beta_{jk}(B_j,J_k)=0$, and the former case uses $\nu([H,L])=0$.

Return to the external dual $V^*$ used in the rank bound. For $j\in d+\langle a,b\rangle$, let
$\ell_{j,i}=u_{j,i}$ supported on its own summand. Take a simple quotient $W$ of their generated
$\mathfrak j$-module, with representation $\rho$ and images $p_{j,i}$. Each homogeneous element
of the third lower central term acts nilpotently on $V^*$ by its unique eigenvalue. Graded Engel
first gives a strictly triangular action of this term on $V^*$. It therefore acts nilpotently on
$W$, which need not be graded. The common kernel in $W$ is nonzero and $\mathfrak j$-stable,
hence all of $W$. Thus the derived algebra acts by scalars. In particular for $x\in J_i$,
\[
 \rho(x)p_{j+i,i}=\chi_i(x)p_{j,i}.
\]
One can take $x$ in the derived algebra with $\chi_i(x)=1$ since the opposite $\beta$ has rank
two. Thus $p_{j+i,i}=p_{j,i}$. The $a$-family is constant along $a$, the $b$-family along $b$
and their sum along $c$. Consequently the differences of the two possible values in each of the
first two families coincide. This difference is killed by both shifted families
$X_i(x)=\rho(x)+\chi_i(x)1$, $i=a,b$. But
\[
 [X_i(x),X_j(y)]=\beta_{ij}(x,y)1\quad(i\ne j)
\]
precludes any common nonzero kernel. Write $p_i$ for the resulting constant images. The
generators cannot all vanish in the nonzero quotient $W$. The vectors $p_a,p_b$ are independent
since otherwise at least two of $p_a,p_b,p_a+p_b$ are proportional nonzero vectors killed by the
corresponding shifted families.

For $x\in J_a$ put $R_a(x)=X_a(x)p_b=X_a(x)p_c$. Then
\[
 X_b(y)R_a(x)=\beta_{ab}(x,y)p_b,\qquad
 X_c(z)R_a(x)=\beta_{ac}(x,z)p_c .
\]
If the first functional vanishes and the second does not, $R_a(x)\ne0$ is killed by all $X_b$
and a hyperplane of $X_c$ inputs. Their commutators would give rank at most one for
$\beta_{bc}$. This proves the two radicals coincide. For $x\in B_a$, $X_a(x)$ commutes with
every action including its own label by nilpotence of neutral commutators acting as scalars. Its
sole eigenvalue is zero, hence it is zero by Schur. Thus $\ker R_a=B_a$, of codimension two in
$J_a$. Also $X_a(x)^2=0$ for all $x\in J_a$, by the same reasoning using scalar commutators. If
$R_a(x)=s p_a+t p_b\ne0$, applying $X_a(x)$ gives $t=0$. Applying $X_b(y)$ would then put the
entire rank-two image $R_b(J_b)$ in $kp_b$. We have proved
\[
 \dim(kp_a+kp_b+R_a(J_a))=4 .
\]

For an outside point $j$ inspect the rows in $L_j^*$ of
$u_{a+j,b}([x,y])$ on $L_a\times L_j$. Their space has dimension four and contains $\ell_{j,a}$
by the square identity with $h=0$. Rows with $x\in J_a$ are $x\ell_{a+j,b}$ and map into $W$ as
$R_a(x)+\chi_a(x)p_b$. Since $\chi_a$ is nonzero on $[J_b,J_c]\subset B_a$, these rows and
$\ell_{j,a}$ already have four-dimensional image. They therefore span all rows, and projection
to $W$ is injective on this span. For $x\in B_a\cap\ker\chi_a$ the row $x\ell_{a+j,b}$ lies in
the generated module and maps to zero, hence is zero by this injectivity. The left radical is exactly
\[
 Z_a(U)= B_a\cap\ker\chi_a ,
\]
by inclusion and codimension four. This calculation for each initial line through $a$ gives the
radical for both other lines through $a$. Changing the external index on a fixed pair adds at
most the product of its line coordinates and preserves the radical since both radicals kill the
appropriate line coordinate. Thus all these radicals at $a$ are identical. More explicitly, the
three binary planes through $a$ in $U$ give three potential radicals, one per plane. Taking each
of them in turn as the initial line equates the other two.

Choose $d\in U\setminus\langle a,b\rangle$ and pair $L_a,L_{a+b}$ by $(x,w)\mapsto
u_{b,d}([x,w])$. Its two radicals are $Z_a(U),Z_{a+b}(U)$. For $y\in L_b$ the form
$u_{b,d}([[x,y],x'])$ is symmetric in $x,x'\in L_a$ by Jacobi and $\nu([H,L])=0$. This gives
$[Z_a(U),L_b]\subset Z_{a+b}(U)$. The spaces are $H$-stable by invariance of the pairings. As in
the plane argument, adjoining their equal-label brackets makes a proper ideal of the section.
Conversely the largest proper ideal of the section lies in every plane kernel at the relevant
labels, since its intersection with the plane section is proper. Indeed if $x\in J_U\cap L_a$
and $y\in L_b$, then $[x,y]\in J_U\cap L_{a+b}$. Its projection on the plane of $a+b,d$ is zero
for every outside $d$ by the same intersection observation. This puts $x$ in every outside
radical. This proves equality on nonzero blocks, hence $M_3=4$.

\minor{The local product in dimension four}
Pass to the simple three-quotient. Write $X=\nu_a(x)|_U$ and $N_i$ for the local kernel of the
vector coordinates, of dimension two. The image of $B_i$ for the line through $i,j$ is a line
mapping isomorphically to $k\delta_{ij}$, where $\delta_{ij}$ is zero on that line and one
outside in $U$. Let $e_i^j$ be the unique element in the image of $B_i$ with that vector. By the
preceding radical calculation
\[
 [e_a^b,N_b]=0,\qquad [v_a,v_b]=\beta_{ab}(v_a,v_b)e_c^a
 \quad(v_i\in N_i)
\]
with perfect pairings, since $N_i$ complements the image of $B_i$ in the line kernel. To see
both products at once, the bracket of two line kernels lands in the image of $B_c$. Its only
coordinate there is the value of $\beta_{ab}$, whose two radicals are exactly the images of
$B_a$ and $B_b$. For independent $a,b,d$, Jacobi on the three $v$'s reads
\[
 \sum_{\rm cyc}\beta_{ab}(v_a,v_b)[e_{a+b}^a,v_d]=0 .
\]
The three maps in brackets are injective by exchange, and have the same image. For $v_d\ne0$
choose nonzero $v_b$ pairing to zero with it and $v_a$ pairing nontrivially with $v_b$. The
first image lies in the third and dimensions agree. The first image vanishes at $a+b$ by the
line law, the second at $b+d$. Together these coordinates detect the entire vector part at
$a+b+d$. Hence the image is $N_{a+b+d}$. It follows that $[e_i^j,N_l]=N_{i+l}$ for $l$ off its line.

The three $e_i^j$ for the different lines through $i$ sum to a member of $N_i$ whose products
with all other $N_l$ land in $N_{i+l}$. Perfectness makes the sum zero. Thus they span a
two-dimensional vector complement to $N_i$, and
$[X,v_b]=X_b M_{a,b}v_b$
for isomorphisms $M_{a,b}:N_b\to N_{a+b}$. For independent $a,b,d$ write $e_{b+d}^b=[v_b,v_d]$.
Taking $X_b=1,X_d=0$ at $a$, Jacobi gives
$[X,e_{b+d}^b]\in ke_{a+b+d}^d$
with coefficient one by evaluation at $a$. Its vector is $\delta_{b,d}+X$. Swapping $b,d$ gives
the other basis vector at $a$. Two choices of the line through $b+d$ avoiding $a$ now give
$[X,Y]=X_bY+Y_aX$ on the vector complements, with $b$ denoting the second label.

The paired two-dimensional actions above are represented on $N_b$ and $N_{a+b}$ because these
complement the lines of the respective radicals inside the line kernels and the vector lifts
preserve the $N$-spaces in mixed products. Applying the scalar return for a vector lift with
$X_b=1$ gives $M_{a,a+b}M_{a,b}=1$. Using $X_b=Y_d=1,X_d=Y_a=0$ in Jacobi with $v_d$ gives
$M_{a,b+d}M_{b,d}=M_{a+b,d}$. Transport from $i$ to $j$ by $M_{i+j,i}$ thus identifies all $N_i$
with a single $W_U$, again using an outside point on dependent triangles. Jacobi with the same
$X$ and $v_b,v_d$ identifies $\beta_{bd}=\beta_{a+b,d}$, so the pairings coincide by
connectivity. Their common form $\beta$ is alternating by $G(v_a,[v_a,z])=0$ with $Z_a=1$. The
resulting table is
\begin{equation}\label{fourlocal}
 [(X,p),(Y,q)]=(X_bY+Y_aX+\beta(p,q)\delta_{ab},\,X_bq+Y_ap).
\end{equation}
It has zero equal-label completion. Indeed write the output as $(R,s)$. Then $R_a=X_bY_a$,
$\beta(p,s)=X_b\beta(p,q)$ and $\delta_{a,a+b}=\delta_{ab}$. Returning with $(X,p)$ gives
\[
 \big(X_bR+R_aX+\beta(p,s)\delta_{ab},\,X_bs+R_ap\big)=X_b^2(Y,q).
\]
Polarization and Jacobi therefore make each equal-label bracket act trivially on every other
block. Those other blocks generate and the simple quotient has zero center. The vector
complements and the common identifications were constructed intrinsically up to a common change
of symplectic basis.

\minor{Comparing the recovered planes}
On the original blocks write $p_a^U:L_a\to W_U$ and $P_a(U)=(p_a^U)^* W_U^*$. For a line $\ell$
through $a,b$ put
\[
 \mathcal B_{ab}(x,y)=\nu_{a+b}([x,y])+X_bY+Y_aX .
\]
At $d$ off the line this evaluates to $\beta(p_a^U x,p_b^U y)$ for $U=\langle a,b,d\rangle$. On
$L_a\oplus L_b\oplus L_c$ pull $\beta$ back by the sum of the three $p_i^U$. Denote the form by
$\Pi_\ell(d)$ and set it zero on the line. Its support in the dual is the plane
\[
 A_\ell(U)=\{(\xi p_a^U,\xi p_b^U,\xi p_c^U):\xi\in W_U^*\}.
\]
The form depends additively on $d$. This holds on different blocks by $\mathcal B$. Within the
first block use $z\in L_c$, $Z_a=1$, and \eqref{fourlocal} to write its value at $x,x'$ as
$\mathcal B_{ab}(x,[x',z])_d+X'_b\mathcal B_{ac}(x,z)_d$.
The other blocks follow by permutation. These planes and the projected supports are
constructible without choosing a basis of $W_U$. In particular $P_a(U)$ is the left support of
$\mathcal B_{ab}(-,-)_d$ since $p_b^U$ is onto. This also gives constructibility of the
intersections and spans below. Two planes $A_\ell$ therefore intersect nontrivially since
disjoint supports would give a rank-four sum. Every tuple in their span satisfies
\[
 \xi_c([x,y])=X_b\xi_b(y)+Y_a\xi_a(x)
\]
and its permutations. If $\xi_a=0$, the cyclic equation for output $a$ gives
$Y_c\xi_c(z)=Z_b\xi_b(y)$ for all $y,z$, so the other two entries are a common multiple of their
line coordinates. If $P_a(U)=P_a(U')$ on adjacent spaces, this equality holds everywhere of that
incidence type by general symmetry. In particular the two projected planes also agree at $b,c$
on their common line $\ell$. If $A_\ell(U)\ne A_\ell(U')$, their three-dimensional span would
then have a nonzero kernel under projection to $a$. The preceding calculation would put the line
coordinate in $P_b(U)+P_b(U')=P_b(U)$, contrary to the independent local coordinates of
\eqref{fourlocal}. Thus $A_\ell(U)=A_\ell(U')$. Connectivity gives a common plane at each point.
In all other cases each adjacent pair spans three dimensions and projection to each block is
injective on that sum.

We use the elementary fact that equal-dimensional subspaces meeting pairwise in hyperplanes
either contain one fixed hyperplane or lie in a space of one higher dimension. Indeed one
failing to contain the intersection of the first two lies in their sum, being spanned by its two
intersections. A member outside that sum must meet it in the fixed intersection and could not
meet the exceptional member in a hyperplane.

Fix a binary four-space $E$. At a point $a$ in it the projected planes for $U\subset E$ meet
pairwise. We exclude their spanning a space of dimension three, even if they also contain a
common line. If this happens at one point, general symmetry gives such a space $P_i^E$ at each
point. On each line there are three lifted planes since $E/\ell$ has three nonzero elements. The
third form is the sum of the first two, so its support lies in the span of their supports. Hence
these planes together span three dimensions and their span maps isomorphically to each $P_i^E$
on that line. Put $V_i=(P_i^E)^*$ and write $p_i$ for evaluation. The tuple identity gives
invertible maps $M_{a,b}:V_b\to V_c$ with
\[
 p_c([x,y])=X_b M_{a,b}p_b(y)+Y_a M_{b,a}p_a(x).
\]
No individual line coordinate lies in $P_a^E$, since by symmetry all would, and two independent
coordinates together with their disjoint local plane already have dimension four. Thus $p_a$
remains onto on any line kernel. Moreover $\nu_a|_E$ on $\ker p_a$ fills the space killing $a$.
Products of the two line kernels at $b,c$ have $p_a=0$ and vector parts spanning the two
directions killing $a,b$ in $E^*$. Indeed each of the two independent outside labels modulo the
line gives a bilinear form on $V_b\times V_c$ by projection to its own $W_U$. Their left
supports in $V_b^*=P_b^E$ are distinct, so the two forms are independent. Since $p_b,p_c$ remain
onto on their line kernels, the joint image on the tensor product of these kernels is all of
$k^2$. Varying $b$ gives the entire annihilator of $a$ in the dual of $E$. Consequently the two
maps $p_a,\nu_a|_E$ are jointly onto their stated targets.

Choose independent $a,b,d$ in $E$, $U=\langle a,b,d\rangle$. Take all three vectors zero on $E$,
the local $p_a^U,p_b^U$ paired to one and $p_d^U z=0$ but $p_d z\ne0$. The preceding
surjectivities allow these choices. By \eqref{fourlocal} the three inner vector evaluations on
the remaining labels are $1,0,0$. The displayed transport rule reduces Jacobi to $M_{a+b,d}p_d
z=0$, absurd. Thus, for distinct adjacent planes, the planes at each point in $E$ have a common line.

Suppose first that the lifted planes on a fixed line share a direction and their projected
planes are distinct. The same holds on every line by symmetry. For two lines through $a$,
complete their sum to a four-space. The projected planes through $a$ in this four-space share a
line by the preceding argument and the elementary intersection fact. On each of the two chosen
lines the intersection is already determined by two distinct planes here, so the projected
common directions coincide. Their identifications compose on independent triangles by
restriction to a common $W_U^*$ and on dependent ones directly. Choose compatible generators
$f_a$. The same construction works when all projected planes at a point coincide, by
transporting the entire planes and choosing a common nonzero form, including in rank three. The
tuple identity gives \eqref{fourlow}. It includes $H$ since for every $i,a$ a three-space
containing both shows $f_a([ [L_i,L_i],L_a])=0$ by the zero neutral quotient. The free vector
coordinates in \eqref{fourlocal} give the same independent evaluations on $\ker f_a$ as before,
and $\rk G=4$ by assumption. This settles all remaining scalar exterior cases.

In the remaining case the lifted planes on every line have no common direction. The intersection
fact makes their span three-dimensional. Any two distinct planes generate this span, so
projection to $a$ is an isomorphism onto a three-space $P_{a;\ell}$. Here $r\ge5$ by the
four-space exclusion. For different lines through $a$ these spaces differ, since equality once
would by symmetry put the planes in each four-space in the excluded position. Their intersection
is exactly the plane $P_a(\ell+\ell')$ by dimension, taking sums of the underlying binary
planes. There is no fixed common plane since these intersections vary. Thus their span $P_a$ has
dimension four. Their total intersection is zero. Indeed a nonzero common vector belongs to
$P_a(U)$ for every $U$ through $a$, by taking two lines generating $U$. Fixing any line through
$a$, the isomorphic projection of the lifted three-dimensional span would carry this vector back
to one common direction in all lifted planes on that line.

\minor{A common five-dimensional quotient}
Write $V_a=P_a^*$ with evaluation $p_a:L_a\to V_a$, and let $k_{a;b}$ be the annihilator line of
$P_{a;\ell}$, $\ell=\langle a,b\rangle$. The quotients $V_i/k_{i;j}$ on a line are identified
with one three-space $V_\ell$ by duality. The kernel from $V_a$ to $W_{\langle a,b,d\rangle}$ is
$k_{a;b}+k_{a;d}$, containing $k_{a;b+d}$. The lines for distinct nonzero classes modulo $a$ are
distinct and span $V_a$ by the zero total intersection. A minimal binary dependence between
labels places any constituent line in the span of the others by repeated use of
$k_{a;b+d}\subset k_{a;b}+k_{a;d}$. Thus four independent lines from the spanning set come from
independent classes. General symmetry gives the assertion for every independent quadruple.

These lines have additive representatives $f_a(b)$, zero at $0,a$, unique up to simultaneous
scaling. In the binary quotient fix one $i$ and a representative $v_i$. For each pair $j,i+j$
take the unique representatives with $v_{i+j}=v_i+v_j$. For independent $i,j,l$ the line of
$i+j+l$ lies in both $\langle v_i+v_j,v_l\rangle$ and $\langle v_i+v_l,v_j\rangle$, so is
spanned by $v_i+v_j+v_l$. Now $v_{i+j+l}=v_i+v_{j+l}$ and $v_{j+l}\in\langle v_j,v_l\rangle$
force $v_{j+l}=v_j+v_l$. All other instances follow directly from the chosen pairs.

On projecting to $V_\ell$, the three maps agree up to scalars, since at $d$ off the line they
represent the same kernel line to $W_{\langle a,b,d\rangle}$ and comparing sums fixes the ratio.
Indeed $V_i\to W_U$ factors through the same map $V_\ell\to W_U$ for all $i\in\ell$, by
dualizing the inclusion of the common tuple plane in the three-dimensional span on $\ell$. The
ratios compose on independent triangles by projecting to the same local $W_U$, where all three
maps remain onto after scalar extension. They compose on dependent triangles within the line.
Rescale so the projections agree. Here the rescaling at $a$ is common to the whole map $f_a$,
since the triangle identities give ratios by comparison with any fixed base point. For the
kernels $K_a$ of the linear extensions on $\Gamma_k=k\otimes_{\mathbb F_2}\Gamma$,
\[
 K_a+K_b=K_a+kb=K_b+ka,\quad
 \dim K_a=r-4,\quad \dim(K_a\cap K_b)=r-5 .
\]
Indeed the common map to $V_\ell$ has kernel both $K_a+kb$ and $K_b+ka$, after taking the
quotients by $k_{a;b}$ and $k_{b;a}$ respectively. It contains $K_a+K_b$, which contains
$K_a+kb$ since $b\in K_b$. Since $a\in K_a$ their sum over all points is $\Gamma_k$. The
elementary intersection fact gives a common $(r-5)$-space $K$, since containment in a single
$(r-3)$-space would contradict spanning. No nonzero binary label $a$ belongs to $K$ since
$f_b(a)\ne0$ for $b\ne0,a$. Hence $K_a/K=ka$. With $A=\Gamma_k/K$ and $D=A^*$ we have $V_a=A/ka$
and $V_\ell=A/\langle a,b\rangle$, using the same letters for the images of labels. Any five
independent labels stay independent by the four-line assertion in $V_a$.

Fix $0\ne\epsilon\in\Lambda^5D$. On $V_\ell$ the form $\Pi_\ell(d)$ has kernel the line of $d$,
so is proportional to $\epsilon(a,b,-,-,d)$. By additivity and comparing independent classes
modulo $\ell$, the factor $\lambda_{ab}\ne0$ depends only on $\ell$. With $p=p_a x,q=p_b y$ this
yields
\begin{equation}\label{fourpartial}
\begin{aligned}
 \nu_c([x,y])&=X_bY+Y_aX+B_{ab}(p,q),\quad
 B_{ab}(p,q)=\lambda_{ab}\epsilon(a,b,p,q,-),\\
 p_c([x,y])&=X_bq+Y_ap\pmod{\langle a,b\rangle}.
\end{aligned}
\end{equation}
For $x$ with $X=p=0$, each mixed bracket has vector zero and form coordinate a multiple of $a$
modulo $c$. Jacobi with independent $a,b,d$ gives
\[
 B_{c,d}(p_c([x,y]),p_d z)=B_{a+d,b}(p_{a+d}([x,z]),q).
\]
For fixed $x,y$ the right side has rank at most one as a linear map of $z$ since
$p_{a+d}([x,z])$ is a multiple of $a$ modulo $a+d$. If $p_c([x,y])\ne0$, the left side has rank
two. Indeed it is a nonzero multiple of $\epsilon(c,d,a,p_dz,-)$ with $c,d,a$ independent, and
$p_d$ is onto $A/kd$. Thus the joint kernels are mixed stable and vanish by simplicity. We
determine the neutral action after recovering all mixed products.

\minor{The two possible images}
If any $u_{a,b}$ belongs to $P_a$, all do by symmetry. Then $p_a$ is an isomorphism. Put
$F_a(b,d)=\nu_a(p_a^{-1}(b))_d$ on $\Gamma_k$. Products of the line kernels at $b,c$ span $kb$
modulo $a$ by \eqref{fourpartial} and the nonzero restricted pairing. Thus $F_a(b,b)=0$ and
$F_a(b,d)\ne0$ for independent $a,b,d$. The diagonal identity holds at each binary basis vector
and at every pairwise sum, so the bilinear form is alternating on the scalar extension. Its
first slot kills $K$ by construction and the second does so by symmetry, hence it factors
through $A$ in both slots. Taking $p=b$ and $Y_a\ne0$ in \eqref{fourpartial} gives vector $Y_a
F_a(b,-)$ and form a multiple of $a$ modulo $c$. This gives proportionality of
$F_a(b,-),F_c(a,-)$, and likewise $F_b(a,-)$. Write $F_a(b,-)=r_{ab}F_b(a,-)$. Evaluating the
three ratios on the opposite points of an independent triangle $a,b,d$ gives
$r_{ab}r_{bd}r_{da}=1$, since the values are nonzero and each $F_i$ is symmetric. The identity
for a dependent triangle follows by inserting an outside point. Thus $s_aF_a(b,-)=s_bF_b(a,-)$
for some $s_a\ne0$. On binary triples the tensor $\Omega(a,b,d)=s_aF_a(b,d)$, defined to be zero
at a zero argument, is symmetric and alternating. It is additive in the last two arguments,
hence in all three. Its extension to $\Gamma_k$ kills $K$ in the last two arguments, and then
also in the first by symmetry. Thus it descends to $\Lambda^3D$. This descent requires no
factorization of the scalars $s_a$ through $A$. Evaluation of the second equation in
\eqref{fourpartial} by the functional $\Omega(c,-,a)$ gives $s_c X_bY_a=(s_a+s_b)X_bY_a$ by the
first equation. Hence $s$ is additive. We have the graphs
\[
 X=s_a^{-1}\Omega(a,p,-).
\]
The $F_a$ have rank four. Otherwise by symmetry all have rank two. Their supports meet pairwise
in precisely the line of $F_a(b,-)$, since the support at $a$ kills $a$ but does not kill $b$.
The total intersection is zero. They would span at most three dimensions by the intersection
fact. Yet the first equation forces their span to contain all $E_{ab}=D\cap T_a\cap T_b$ by the
volume term. These span $D$ by a basis of labels.

Otherwise $p_a$ remains onto on every line kernel. Put $D_a^0=\nu_a(\ker p_a)$. Products of the
line kernels at $b,c$ have vectors spanning $E_{ab}$ and form coordinates in $kb$ modulo $a$, so
$\dim(D_a^0\cap E_{ab})\ge2$. Since $u_{a,b}\notin P_a$, it is nonzero on $\ker p_a$, giving
$\dim D_a^0\ge3$. Two pure vectors have a pure vector product. Indeed in the vector component of
Jacobi with an arbitrary third input of independent label $d$, the ordinary vector field terms
cancel and only $B_{c,d}(p_c([x,y]),p_d z)$ remains. Surjectivity gives the assertion as in the
joint kernel argument. Thus a pure vector at $a$ killing $b$ transports unchanged to $a+b$ by a
pure vector with $Y_a=1$, and similarly to $b$. This proves $D_a^0\cap T_b=D_a^0\cap D_b^0$. The
$D_a^0$ have a common dimension by symmetry, meet pairwise in hyperplanes, and have total
intersection zero since the labels span. The intersection fact and $\dim D_a^0\ge3$ therefore
give $\dim\sum_i D_i^0=1+\dim D_a^0$. With $D^0=\sum_i D_i^0$ it follows that $D_a^0=D^0\cap
T_a$ and $n=\dim D^0\ge4$. Independent triples stay independent there by symmetry and spanning.

Put $N_i=\ker\nu_i$. If $p_cN_c$ is proper, it contains none of the lines of $a$ modulo $c$, by
symmetry and spanning. For a pure $X$ killing $a,b,d$ and arbitrary $y,z$ with $p_d z=t$, the
vector part of Jacobi gives
\[
 B_{b,d}(q,t)_a X=B_{c,d}(p_c([x,y]),t)+B_{a+d,b}(p_{a+d}([x,z]),q).
\]
Here $[x,y]$ has vector $Y_aX\in D_c^0$ and form a multiple of $a$ modulo $c$. Subtracting a
pure vector places the form in $p_cN_c$. Under properness both terms on the right are therefore
zero. But $n\ge4$ allows a nonzero $X$ killing $a,b,d$. Complete $a,b,d$ to a basis of $A$ by
$q,t$ and lift the latter independently by surjectivity at $b,d$. The left side is nonzero, a
contradiction. Thus all $p_cN_c=V_c$, and the image splits as $D_a^0\oplus V_a$. Now brackets of
pure forms have vector parts spanning $E_{ab}$ and their form parts can be removed by
subtracting pure forms. Using the input labels $b,c$ yields $E_{ab}\subset D_a^0$, so $D\subset
D^0$. Fix $y,z$ making the coefficient on the left nonzero. Each term on the right has rank at
most one in $X$ because its varying form is on a fixed line. Thus $n-3\le2$, proving $D^0=D$.

\minor{The closed two-form construction}
The bracket below has a precedent in the vector fields and forms realization of $E(5,10)$ over
$\mathbb C$ \cite[\S2]{cck}. For the characteristic-two setting compare the description of
$\mathfrak{kle}(5\mid10)$ in \cite[\S\S9 and~14]{bglss}, especially the discussion before
(14.4). The product of two forms is read against a volume and the mixed action is a Lie
derivative. Here the coefficient algebra is finite, labels map to a five-dimensional space, and
the bracket is ordinary alternating. Exactness on the nonzero blocks has a direct explanation.
On a block with nonzero image $a$, the differential is $a\wedge-$ and contraction by any $X$
with $X_a=1$ is a contracting homotopy. This argument does not apply at label zero.

For a five-dimensional quotient $A$ as above and a nonzero volume functional $\epsilon$ define
the block at $a\ne0$ to be $D_a\oplus A/ka$, $D=A^*$, $D_a=D\cap T_a$. Take equal-label products
zero and for $c=a+b\ne0$ set
\begin{equation}\label{fourfive}
 [(X,p),(Y,q)]=
 \left(X_bY+Y_aX+\epsilon(a,b,p,q,-),\
 X_bq+Y_ap+X(q)b+Y(p)a\bmod kc\right).
\end{equation}
This is independent of representatives. Also allow the graphs $X=s_a^{-1}\Omega(a,p,-)$ with $s$
additive and nowhere zero off $0$, $\Omega\in\Lambda^3D$, every $\Omega(a,-,-)$ of rank four for
every nonzero binary label $a$, and impose closure by substitution into \eqref{fourfive}, a
bilinear test at every pair. The closure test matters. In a related setting
\cite[Remark~14.1]{bglss} shows that the image of their map (14.8) fails to be a subalgebra. The
criterion below is computed for the graphs of \eqref{fourfive}.

To verify Jacobi work in $k[\Gamma]\otimes\Lambda A$ with $\mathrm d(z_a\omega)=z_a
a\wedge\omega$. A field $v=z_a X$ acts by
\[
 \mathcal L_v=\mathrm d\iota_v+\iota_v\mathrm d,\qquad
 \mathcal L_v(z_b\omega)=z_{a+b}(X_b\omega+a\wedge\iota_X\omega),
\]
where $\iota_v$ shifts by $a$. The identity $[\mathcal L_v,\iota_w]=\iota_{[v,w]}$ follows on
the group basis and constant one-forms, hence by derivations everywhere. Since $\mathrm d^2=0$,
$\mathcal L_v$ commutes with $\mathrm d$, giving $[\mathcal L_v,\mathcal L_w]=\mathcal
L_{[v,w]}$. It kills the constant top form $\theta$ dual to $\epsilon$ when $X_a=0$. Realize $p$
by $z_a a\wedge p$, giving all closed two-forms at that label. Their product is the field
defined by $\iota_{[\alpha,\beta]}\theta=\alpha\wedge\beta$, which is divergence-free by
closedness. These operations give \eqref{fourfive}, including zero products at equal labels.
Equivariance proves Jacobi with any vector entry. For three forms $\sum_{\rm
cyc}\iota_{[\alpha,\beta]}\gamma=0$, since evaluation against a vector times $\theta$ expands
the contraction of the vanishing six-form $\alpha\wedge\beta\wedge\gamma$. Applying $\mathrm d$
gives the last Jacobi identity.

The square of the adjoint of $(X,p)$ on another block $b$ is $X_b^2$. Indeed the field square
acts by this scalar on fields and forms by substitution. The pure form square is zero by
repeated arguments in the volume term and by the volume functional killing $a,p$. The cross term
vanishes by equal-label commutation. The vector projection is onto $D_a$ also in the graph case
by the rank assumption. The diagonal squares again separate labels. In the full model an ideal
containing only a nonzero pure form at $a$ acquires a vector component by choosing $b,q$ with
$a,b,p,q$ independent. In either case a nonzero vector component puts an entire block into the
ideal by the square, and all blocks follow. This proves ordinary simplicity. The scalar squares
have additive diagonal entries in the label torus $T$ since $X\in D$ is a linear functional on
the image of $\Gamma$. They separate the labels, so their restricted span contains $T$ by
Proposition~\ref{moore}. Thus the envelope is $\ad L+T$. Its zero block is $T$, and a general
element of $T$ has centralizer of dimension $r$. The same open centralizer bound as above gives
absolute rank exactly $r$.

\minor{A scalar test for the closed graphs}
For a graph in \eqref{fourfive} one may replace the bilinear closure equations by one scalar
condition per nonzero label. We derive this criterion independently of the recovery below.

For an alternating two-form $B$, let $\operatorname{Pf}(B)$ denote the four-form with value
\[
 B(u,v)B(w,t)+B(u,w)B(v,t)+B(u,t)B(v,w)
\]
on $u,v,w,t$. This definition is valid in characteristic two. For the three-form $\Omega$ put
$B_v=\iota_v\Omega$. There is a unique linear form $h$ on $A$ with
\[
 \operatorname{Pf}(B_v)=h(v)\iota_v\epsilon.
\]
Indeed the left side is killed by $v$. In the identification of four-forms with $A$ using
$\epsilon$, it gives a vector of quadratic polynomials $Q(v)$ proportional to $v$ at each
nonzero point. The polynomial identities $v_iQ_j=v_jQ_i$ over the infinite field give $Q_i=v_i
h$ by coprimality. In particular the contraction has rank four at a nonzero label precisely when
$h(a)\ne0$, by a symplectic basis of its quotient.

Use $X=B_a(p,-)/s_a$, $Y=B_b(q,-)/s_b$, $c=a+b$, and put $v=X_bq+Y_ap+(X(q)+Y(p))b$, a
representative for the form output. Expansion using $s_c=s_a+s_b$ gives
\[
\begin{aligned}
 \Omega(c,v,t)+s_c(X_bY(t)+Y_aX(t))
 &=s_a^{-1}\operatorname{Pf}(B_a)(b,p,q,t)
   +s_b^{-1}\operatorname{Pf}(B_b)(a,p,q,t)\\
 &=\bigl(h(a)/s_a+h(b)/s_b\bigr)\epsilon(a,b,p,q,t).
\end{aligned}
\]
Here the two terms with denominator $s_a$ outside the coefficient of $b$ contribute the pairings
$B_a(b,p)B_a(q,t)$ and $B_a(b,q)B_a(p,t)$, and the coefficient of $b$ contributes
$B_a(p,q)B_a(b,t)$. Interchange $a,b$ to obtain the other three terms. Since $p,q,t$ can
complete $a,b$ to a basis, the graph is closed precisely when $h(a)/s_a+s_a$ is a constant
$\rho$ on the nonzero labels, or equivalently
\[
 h(a)=s_a^2+\rho s_a .
\]
The rank condition then requires $\rho$ to miss the nonzero values of $s$. This test concerns
admissibility only. It says nothing about ordinary isomorphism of different graphs.

\minor{Recovering the missing form coordinate}
In the split case the product of a field at $a$ and form at $b$ is a form
$R_{ab}(X,q)=X_bq+\alpha_{ab}(X,q)b\bmod kc$
by \eqref{fourpartial}. For a third form $t$ at independent $d$ the vector component of Jacobi is
\begin{align*}
 B_{c,d}(R_{ab}(X,q),t)+B_{b,a+d}(q,R_{ad}(X,t))
 = X_{b+d} B_{bd}(q,t)+B_{bd}(q,t)_a X .
\end{align*}
Evaluation at $b$ kills the second term on the left and the first on the right, giving
\[
  (\lambda_{c,d}+\lambda_{b,d})X_b\epsilon(a,b,d,q,t)=0 .
\]
The last two factors can be chosen nonzero, so $\lambda_{c,d}=\lambda_{b,d}$. The factors are
constant by connectivity and can be absorbed into $\epsilon$. Formula \eqref{fourfive} now gives
one solution, $\alpha_{ab}=X(q)$. Subtract it. Although the two coefficients use representatives
of $q$, their difference is intrinsic since it multiplies the nonzero class of $b$ modulo $c$.
The two remaining terms multiply $\epsilon(a,b,d,t,-)$ and $\epsilon(a,b,d,q,-)$, independent
when $q,t$ are independent modulo $a,b,d$. Both coefficients vanish and density gives equality
everywhere. Write the form part of two pure forms as $\sigma_{ab}(p,q)b\bmod kc$. Jacobi on
three pure forms gives
\[
 \sigma_{ab}(p,q)\epsilon(a,b,d,t,-)+
 \sigma_{bd}(q,t)\epsilon(a,b,d,p,-)+
 \sigma_{da}(t,p)\epsilon(a,b,d,q,-)=0 .
\]
For $p\in\langle a,b,d\rangle$ and $q,t$ independent modulo this span, $\sigma_{ab}(p,q)=0$.
Extend to all $q$ by linearity and vary $d$ to span $A$. This recovers the full mixed product.

For graph inputs the form output must read $v=X_bq+Y_ap+\sigma b$ modulo $c$. Evaluate
$s_c^{-1}\Omega(c,v,-)=X_bY+Y_aX+B_{ab}(p,q)$ at $p$. Alternation and $s_c=s_a+s_b$ give
\[
 s_aX_b\sigma=X_b\big(\Omega(a,q,p)+(s_a/s_b)\Omega(b,q,p)\big).
\]
Cancel on the open set $X_b\ne0$ and extend to get $\sigma=X(q)+Y(p)$. Compare the form
component of Jacobi with \eqref{fourfive} for the same three inputs in the ambient algebra. The
inner form outputs coincide, so only the differences $(\lambda_{ab}+1)\epsilon(a,b,p,q,-)$
acting on the remaining form, and cyclic terms, survive. Take $p=q$ with $a,b,d,p,t$ a basis.
The first difference vanishes. The other two fields kill $p$, so in their actions on the form
represented by $p$ only the scalar evaluations at its label remain. The sum becomes
$(\lambda_{bd}+\lambda_{da})\epsilon(a,b,d,p,t)p$ modulo $k(a+b+d)$. Thus the factors are again
constant. Absorb the common factor into the volume functional. The actual product now gives
precisely the graph closure condition.

In both cases the recovered mixed products are realized with zero equal-label brackets.
Polarization of the scalar square makes the actual equal-label brackets kill every other block
by Jacobi. These blocks generate, so $H=0$. This completes the five-dimensional case. Combining
the three constructions with scalar lifting gives Theorem~\ref{fourchoices}. The multiplicity
bound uses $2$, $\dim D-1\le r-1$, $4$ or $8$ with $r\ge5$, and $\dim\Lambda T_a=2^{r-1}$
respectively.

\section{Lifting products to an exterior algebra}\label{lift}

In this section, $k$ is algebraically closed of characteristic two. Put $\Gamma=\mathbb F_2^r$,
$T=\operatorname{Hom}_{\mathbb F_2}(\Gamma,k)$, $T_a=\ker(a:T\to k)$. We use $i_a$ for
contraction. In characteristic two the exterior product is commutative, $i_a^2=0$, and the
contractions commute. Tensors of positive degree are detected by contraction against a binary
basis. In the exterior models $r\ge3$ unless specified.

\begin{result}[Tensor equation and ambiguity]\label{tensorthm}
Let $R$ be a commutative unital $k$-algebra. On a $\Gamma$-graded $R$-module let $f$ be
$R$-linear, zero on the neutral block and onto $R$ on each other block. Let $B$ be alternating
and $R$-bilinear. For homogeneous $x,y,z$ of labels $a,b,d$ suppose, with $j\ge1$,
\begin{equation}\label{cycA}
 B(x,y)\in R\otimes\Lambda^j T_{a+b},\qquad
 \sum_{\rm cyc} f(z)i_d B(x,y)=0 .
\end{equation}
For $j=1$ require also $i_a B(x,y)=i_b B(x,y)=0$. Here $B$ has values in $R\otimes_k\Lambda^j T$
and $T_0=T$. There are $R$-linear maps $U_a$ on the individual blocks to
$R\otimes\Lambda^{j+1}T_a$ and a single $\Phi\in R\otimes\Lambda^{j+1}T$, zero for $j=1$, with
\begin{equation}\label{solA}
 B(x,y)=i_{a+b}\big(f(y)U_a(x)+f(x)U_b(y)+f(x)f(y)\Phi\big).
\end{equation}
With this convention $\Phi$ is unique. All changes of solution are
$U_a(x)\mapsto U_a(x)+f(x)i_a D$ for a unique $D\in R\otimes\Lambda^{j+2}T$.
\end{result}
\begin{proof}
Choose $f(e_b)=1$ for $b\ne0$, and set $e_0=0$. All kernel decompositions below are made
separately in each block. Testing with $z=e_d$ kills $B$ on pairs of kernel elements. With just
$f(x)=0$ we obtain
\[
 i_d B(x,e_b)=i_b B(x,e_d).
\]
For example, for any $b,b'$ the sum of $B(x,e_s)$ over $s=b,b',b+b'$ is killed by each $i_d$
since $i_b+i_{b'}=i_{b+b'}$. Thus the table is additive in the label and extends from a binary
basis by $R$-linearity. Detection by contractions uses the free exterior basis and requires no
division in $R$. In the resulting $(j+1)$-tensor the first two slots are interchangeable and the
last $j$ alternate. This generates all permutations. For $j\ge2$ any repetition can be moved to
the last two slots. For $j=1$ the required diagonal vanishing is precisely the extra hypothesis
on basis elements. By symmetry diagonal vanishing extends to arbitrary arguments. We have
obtained $B(x,e_b)=i_b U_a(x)$. Contracting by $a+b$ shows $i_b i_a U_a(x)=0$ for every $b$,
hence $i_a U_a(x)=0$. These choices are linear by uniqueness.

Write $C(a,b)=B(e_a,e_b)$. Its unweighted cyclic identity holds even at a zero index since each
term then vanishes. If $j\ge2$, put $K(a,b)=i_a C(a,b)=i_b C(a,b)$. It is symmetric. Contracting
the cyclic identity by $a$ gives
\[
 i_d K(a,b)=i_b K(a,d).
\]
The degree $j-1$ is positive. Thus $K$ is additive in the second and by symmetry the first
entry. Indeed after contraction by any $d$ a binary sum in the second entry becomes the
corresponding sum of contractions by the indices of that sum. In the resulting multilinear
tensor the first two slots are interchangeable, the displayed relation interchanges slots two
and three, and the last $j-1$ slots alternate. These symmetries and $K(a,a)=0$ on basis vectors
imply alternation in every pair of slots, even for $j=2$. Hence $K(a,b)=i_a i_b\Phi$. This
determines $\Phi$ uniquely. For this auxiliary table only, remove $i_{a+b}\Phi$ from $C$ on all
label pairs, including zero. Each double contraction occurs twice in the cyclic sum. The
residual $C'$ is separately killed by $a,b$, since $i_a i_{a+b}\Phi=i_b i_{a+b}\Phi=K(a,b)$.
This is true from the start for $j=1$.

Solve $C'(a,b)=i_b U_a+i_a U_b$ first on basis labels. On a set $S$ of $j+2$ distinct indices put
\[
 c_{il}=C'(i,l)(S\setminus\{i,l\}).
\]
Evaluating the cyclic identity on the complement of any triangle says its three edge values sum
to zero. With a fixed vertex $t$ take $p_t=0$, $p_i=c_{it}$, so $c_{il}=p_i+p_l$. Assign
$U_i(S\setminus\{i\})=p_i$ and set coefficients containing $i$ to zero. Every relevant
coefficient belongs to exactly one such set. All others vanish by the two contractions,
including when there is no such set.

Subtract this solution, provisionally putting the other $U_a$ equal to zero. For any such
choices the table $i_b U_a+i_a U_b$ satisfies the cyclic equation, as each double contraction
occurs twice. Its contractions by $a,b$ vanish separately by $i_aU_a=i_bU_b=0$. For each
remaining label $a$ the residual $C''$ satisfies $i_l C''(a,i)=i_i C''(a,l)$ on basis labels.
The same symmetry and the vanishing $i_i C''(a,i)=0$ give $C''(a,i)=i_i U_a$. As before $i_a
U_a=0$. Subtracting these solutions leaves a table zero against any basis label. Its
contractions all vanish by the cyclic identity. The auxiliary value at zero is $\Phi$ because
$C'(0,b)=i_b\Phi$. This is a value for the label interpolation only. Assign the result to
$U_a(e_a)$ only at $a\ne0$, and extend by the direct sum $R e_a\oplus\ker(f|_{L_a})$ there,
writing $L_a$ for the given block. The actual neutral block was handled in the kernel step,
since its whole space belongs to $\ker f$. In particular the interpolation value at the zero
index creates no constant translation on that block.

For a homogeneous solution the kernel step gives zero, and the double contractions determine
$\Phi=0$ for $j\ge2$. With $V_a=U_a(e_a)$, $V_0=0$, we have $i_bV_a=i_aV_b$ since
$i_aV_a=i_bV_b=0$. Apply the first symmetry argument in degree $j+1\ge2$ to get $V_a=i_aD$.
Conversely these changes cancel, and all contractions together determine $D$.
\end{proof}

Here $R=k[t_1,\ldots,t_e]/(t_i^2)$ for $e=0,1,2$. Put $\tau=0$ if $e=0$ and otherwise take the
coefficient of $t_1\cdots t_e$, regarded as a scalar in $R$. We treat the retained differential
$\Delta_a=i_a+\tau$. Write $A=k[\Gamma]\otimes R\otimes\Lambda T$, with group basis $z_a$.
Suppress $z_a$ on homogeneous entries. Degree below always means exterior degree, label means
$\Gamma$-degree.

\minor{Comparison with the Buttin operator}
The second-order identity used below is related to the seven-term identity for
Batalin--Vilkovisky algebras \cite[\S1, before Proposition~1.2]{get}. A closer coordinate model
is the Buttin bracket and its Laplacian \cite[(2.5) and \S2.9.1]{bglss}. Use
$x_i,s_i,g,\delta_i$ from Section~\ref{rowfour}. Write $\xi_i$ for the exterior generator
associated to $\delta_i$ and put $\eta_i=s_i\xi_i$. The operator acting by $\Delta_a$ on the
$a$-block is $\sum_i s_i(\partial_{x_i})_{\xi}\partial_{\xi_i}+\tau$. In the $\eta$ coordinates
it equals $g\bigl(\sum_i(\partial_{x_i})_{\eta}\partial_{\eta_i}+\tau\bigr)g$, where $g$ acts by
multiplication. Indeed $\partial_{\xi_i}=s_i\partial_{\eta_i}$ and
$(\partial_{x_i})_{\xi}=(\partial_{x_i})_{\eta}+s_i\eta_i\partial_{\eta_i}$. The term containing
$\partial_{\eta_i}^2$ vanishes and the extra first-order term is $s_i\partial_{\eta_i}$, also
obtained from $g(\partial_{x_i}g)=s_i$. Moreover $g^2=1$ and $\tau$ commutes with $g$. Thus for
$e=0$ we recover the usual Laplacian up to conjugation. The multiplier, the restriction to
cycles and the neutral correction below still have to be checked.

For $F=1+\sum_{i\ge3}F_i$ of label zero and $\Delta_0 F=0$, take all $\ker\Delta_a$ for $a\ne0$
and those elements of $\ker\Delta_0$ with zero function part for $a=0$. For function parts $f,g$
define
\begin{equation}\label{target}
 [P,Q]_F=\Delta_{a+b}(FPQ)+{\bf1}_{a=b}\tau(fg)F.
\end{equation}
\begin{prop}\label{liekernel}
This is a Lie algebra. More precisely one first restricts the uncorrected bracket to cycles
whose neutral function part lies in $k$, and then factors out $kF$.
\end{prop}
\begin{proof}
The deviation $D(P,Q)=\Delta(PQ)+(\Delta P)Q+P\Delta Q$ is a biderivation. The contraction part
is a sum of products of label derivations and exterior partials, and $\tau$ is zero, one partial
or the product of two partials. Also $\Delta^2=0$. For arbitrary inputs and even before imposing
closure of $F$ we have
\begin{align}
 \sum_{\rm cyc} FW\Delta(FPQ)
 &= F^2\left(\Delta(PQW)+\sum_{\rm cyc}(\Delta P)QW\right)\notag\\
 &\quad+F(\Delta F)PQW .\label{triple}
\end{align}
Indeed terms $D(F,P)QW$ occur twice, the three copies involving $\Delta F$ give one, and the
remaining deviations give the parenthesis. Applying $\Delta$ to \eqref{triple} proves Jacobi on
cycles because $F^2=1$. Every square in $A$ is scalar. Indeed $z_a^2=1$ and the square of any
monomial containing a coefficient variable or an exterior generator is zero. Thus the raw square
$\Delta(FP^2)=P^2\Delta F$ vanishes, proving alternation. The output is a cycle. On a
homogeneous pair with neutral output, its function part is $\tau(fg)\in k$ since $\Delta_0=\tau$
and $F$ has constant term one. On cycles $[F,P]_{\rm raw}=\Delta P=0$. Projecting to the
indicated representatives gives \eqref{target}. For $e=2$ the neutral cycle $t_1$ cannot be
moved to zero function part by adding a scalar multiple of $F$. This proves why the restriction
before taking the quotient matters.
\end{proof}

\begin{result}[Filtered recognition]\label{filterthm}
Let $L$ be a $\Gamma$-graded Lie algebra over $k$ with $k$-linear coordinates $f,X$ of degrees
zero and one in $R\otimes\Lambda T$, with $f$ onto on each nonzero block, $f(L_0)=0$,
$X(L_0)\subseteq T$, $i_a X(x)=\tau f(x)$. Extend $f+X$ linearly to cycles in each block as
below, calling the result $P$. Assume for every homogeneous pair that
\[
 E=P([x,y])+[P(x),P(y)]_1,\qquad E_0=0,\quad i_a E_1=i_b E_1=0.
\]
Then some closed $F$ as above and a graded homomorphism to \eqref{target} realize $f,X$. For
simple $L$ the homomorphism is injective. When $e=0$ a perfect source has zero image in the
neutral block.
\end{result}

\minor{Independence and a low-degree test}
For $a\ne0$ choose $v_a$ with $i_av_a=1$. If $i_a U=0$, then $\Delta_a(v_aU)=U+v_a\tau U$ is a
cycle. Start with $U=f$ and correct its vector part with $U=X+v_a\tau f$. On label zero take
$P=X$. Changing the lift in degree two by $Z$ with $i_a Z=0$ changes the output vector by $g i_b
Z$, killed by both labels. More explicitly write $X=X(x),Y=X(y)$ and $P_2(x)=Z,P_2(y)=W$. The
model function and vector are
\begin{align*}
 &i_{a+b}(Xg+fY)+\tau(fg)+{\bf1}_{a=b}\tau(fg),\\
 &i_{a+b}(Zg+XY+fW)+\tau(Xg+fY).
\end{align*}
For $e=0$ the tests reduce exactly to $f([x,y])=X_b g+Y_a f$ and $X([x,y])_a=X([x,y])_b=X_bY_a$.
In the coefficient case the two contractions must be verified after the same global choice of
coordinates. Pairwise existence of choices does not supply this hypothesis.

\begin{proof}[Proof of Theorem \ref{filterthm}]
Begin with $F=1$ and the cycle lifts just constructed. Use exterior order, so that
multiplication adds lower bounds for the order and $\Delta$ lowers such a bound by at most one,
with only the contraction capable of lowering it. At stage $j$ take $F$ through degree $j$, with
$F_1=F_2=0$, and maintain closure of $P$ in nonzero blocks. Set
\[
 B(x,y)=P([x,y])+[P(x),P(y)]_F,\quad A'=\Delta F,\quad K(x)=\Delta P(x).
\]
All three vanish below $j$ at the start of the $j$th step, initially $j=1$. We allow the neutral
lift to cease being closed in the current degree. Since $\Delta^2=0$, $i_{a+b} B_j(x,y)=0$ for
$a+b\ne0$, and the same formula is automatic otherwise. Put $l=f(z)$ and $s=a+b+d$. The degree
$j-1$ identity is
\begin{equation}\label{defect}
 \sum_{\rm cyc} l\,i_d B_j(x,y)
 =i_s\left(A'_j fgl+\sum_{\rm cyc}K_j(x)gl\right).
\end{equation}
To check it, sum $B([x,y],z)+[B(x,y),P(z)]_F$ cyclically. The terms linear in $P([x,y])$ cancel
and the source Jacobi sum vanishes. The first summand has no degree $j-1$. The second
contributes $l i_s B_j=l i_d B_j$. On the target side apply $\Delta$ to \eqref{triple}. The
double differential vanishes, and only the displayed contractions of the first outstanding terms
survive. More explicitly, temporarily use \eqref{target} on all entries, without a cycle
hypothesis. Before the outer correction the full cyclic sum of double target brackets is
\[
 \Delta_s\left(
 F A' P(x)P(y)P(z)+
 \sum_{\rm cyc} K(x)P(y)P(z)\right)
 +\sum_{\rm cyc}{\bf1}_{a=b}\tau(fg)K(z).
\]
Indeed $F^2=1$, and $\tau(fg)$ is a scalar, so every inner correction gives the displayed term
of order at least $j$. For $s=0$ no term can lower degree. The sum has zero function part since
$j\ge1$. The outer correction in that case is precisely its function part times $F$, since
$\Delta_0=\tau$ and $F$ has constant coefficient one. Thus it too vanishes in the sum. This
proves \eqref{defect} even for $j=1$.

With three nonzero labels and $f=g=l=1$, contract by $a,b$. Two summands have a repeated
contraction, and the last vanishes since $i_a B_j(x,y)=i_b B_j(x,y)$ implies $i_ai_b
B_j(x,y)=0$. In the right side the three $K_j$ terms vanish because the nonzero-label lifts are
cycles. Hence $i_ai_bi_d A'_j=0$. All triples detect $A'_j$ for $j\ge3$, and the lower degrees
were already zero. With $x\in L_0$ and $g=l=1$, contract by $b$. Here $f=0$, $i_bB_j(x,y)=0$ and
the remaining left-hand term has a repeated contraction. This yields $i_b i_d K_j(x)=0$. This
suffices for $j\ge2$, while $K_1(x)=0$ by the scalar vector coordinate. Thus $F$ is now closed
through its entire current degree. The obstruction $B_j$ is alternating because
$\Delta_0(FP(x)^2)=P(x)^2 A'$ and $\tau(f(x)^2)=0$, using scalar squares.

Now \eqref{defect} has zero right side, so extend $f$ and the computed $B_j$ to $R\otimes_k L$
by $R$-multilinearity and apply Theorem \ref{tensorthm}. We extend the obstruction itself. The
operator $\tau$ in its computation need not be $R$-linear. In particular the scalar extension
uses $\widetilde B_j(c\otimes x,d\otimes y)=cd B_j(x,y)$ for $c,d\in R$. It never applies $\tau$
again to the new coefficients. The extended function is onto since every nonzero block already
contains a lift of $1$. The cyclic equation extends by trilinearity, and the diagonal condition
extends because cross terms cancel. Restrict the solution to $1\otimes L$. For $a\ne0$ add
$\Delta_a(v_aU_a(x))$ to $P(x)$, and on $L_0$ add $U_0(x)$. Add $\Phi$ to $F$. The change of
$P([x,y])$ begins in degree $j+1$. Inside the raw bracket, the change of the product $FP(x)P(y)$
in degree $j+1$ is $gU_a(x)+fU_b(y)+fg\Phi$, since each lift correction starts with $U$. Only
$i_{a+b}$ lowers it to degree $j$. Thus the degree-$j$ change is exactly \eqref{solA},
cancelling the defect, including when $a+b=0$ where \eqref{solA} itself forces $B_j=0$. The
change of the central adjustment has order at least $j+1$. Closure through degree $j$ is
preserved, and $\Phi=0$ at the initial step. At $j=r$ all degree $r+1$ corrections vanish, and
the tensor equation then gives $B_r=0$. The preceding contractions have killed $A'_r$ and $K_r$
as well. Since $\Lambda^{r+1}T=0$, finite induction proves all three identities without a
completion. A nonzero map from a simple source is injective. When $\tau=0$ every bracket with
output label zero vanishes, giving the last claim.
\end{proof}

\section{A scalar exterior algebra with two possible filtrations}\label{scalar}

We finish the scalar case in the original space $T$. Subscripts in parentheses indicate exterior
degrees.

\begin{result}[Scalar exterior construction]\label{scalarlift}
Under the standing assumptions of Section~\ref{rowfour}, assume \eqref{fourlow} for a linear
function $f$ and vector map $\nu$ with $\nu(L_a)\subseteq T_a$, both zero on $H$, with $f$ onto
at each nonzero label. Assume the two free evaluations on $\nu_a(\ker f)$ and the rank-four
property of Section~\ref{rowfour}. Then $H=0$ and the algebra occurs as follows.

Choose $D\subseteq T$ of dimension $n\ge3$ on which every binary independent triple remains
linearly independent. Put $D_a=D\cap T_a$. Choose
\[
 F\in 1+\bigoplus_{j\ge3}\Lambda^jT,\qquad V_a\subseteq\Lambda T_a\quad (a\ne0).
\]
For the filtration by lowest exterior degree require one of the following spaces of initial
terms, with the same choice everywhere.
\[
 \operatorname{gr} V_a=\Lambda D_a
 \qquad\text{or}\qquad
 \operatorname{gr} V_a=k\oplus D_a,\quad n=4.
\]
Use the product
\begin{equation}\label{scprod}
 [z_a P,z_b Q]=z_{a+b}i_{a+b}(FPQ).
\end{equation}
Require mixed closure and, for independent $a,b,d$, rank four of the pairing
\[
 (P,Q)\longmapsto i_d\big(i_{a+b}(FPQ)\big)_{(1)}.
\]
The rank condition is automatic for the full initial exterior algebra. The direct sum of the
nonzero blocks with \eqref{scprod} is ordinary simple for every such input.
\end{result}
\begin{proof}
Take $R=k,\tau=0$ in Theorem~\ref{filterthm}. The function identity is the degree-zero test. At
label $a$ the model vector evaluates to $X_bY_a$, where $X=\nu(x),Y=\nu(y)$, because $X_a=Y_b=0$
and the chosen degree-two components lie in the corresponding contraction kernels. At $b$ the
value is identical. The same tests at equal or zero labels follow from the hypotheses. The
embedding follows, and perfection gives $H=0$. Its image has functions $f$ and vectors $\nu$ as
the first two coordinates. On the kernel of the function the vector images $D_a$ obey
\[
 X\in D_a,\ Y\in D_b\quad\Longrightarrow\quad X_bY+Y_aX\in D_{a+b}\quad(a\ne b).
\]

\minor{Recovering the directions}
If $X_b=0$, choose $Y_a=1$ to obtain $X\in D_{a+b}$ and repeat using a vector of $D_a$ taking
value one at $b$ to obtain $X\in D_b$. This proves $D_a\cap T_b=D_a\cap D_b$ for $a\ne b$. For
independent $a,b,d$, the two free values on $D_a$ give
\[
 D_a=(D_a\cap D_b)+(D_a\cap D_d).
\]
Thus $D_d\subset D_a+D_b$ for every outside $d$, and then $D_{a+b}\subset D_a+D_d\subset
D_a+D_b$. Put $D=\sum D_a$. We have $D=D_a+D_b$ for any pair, and testing the second summand at
$a$ gives $D_a=D\cap T_a$. The two free values and an additional vector nonzero at $a$ give the
triple condition.

\minor{Only two kinds of initial spaces}
Write $B_{a,p}$ for the space of degree $p$ coefficients of elements in $V_a$ of order at least
$p$. Bracketing with a function-one lift at $b\ne0,a$ contracts such a coefficient by $b$ when
$p>0$. A contraction by the current label is already zero. After $p-1$ contractions the result
therefore belongs to $D$, including the zero results. Thus every iterated contraction of length
$p-1$ takes values in $D$ for $p\ge1$. Since binary labels span $T^*$, the same holds for
contractions by arbitrary covectors. Extend a basis of $D$ to one of $T$. Any monomial using a
complementary direction can be tested by contracting out its other $p-1$ factors and reading the
resulting complementary coefficient. This proves $B_{a,p}\subseteq\Lambda^p D$, hence
$B_{a,p}\subseteq\Lambda^pD_a$ by contraction with $a$.

Bracket with a vector lift at $b$ of $X\in D_b$, $X_a=1$. On initial terms at $a$ its action is
$P\mapsto P+Xi_bP$. Returning with a lift of $X+Y$ for $Y\in D_a\cap D_b$ gives $P+Yi_bP$. Hence
each $B_{a,p}$ is stable under $Yi_b$. Choose binary labels $b_i$ inducing a dual basis to $e_i$
on $D_a$. All $e_i i_{b_j}$ with $i\ne j$ preserve this space. Composing the two opposite
replacements projects onto monomials containing $i$ but missing $j$. For $0<p<n-1$ the product
over $i$ in a prescribed $p$-subset and $j$ outside it isolates exactly its monomial. Further
replacements give the entire exterior power once a coefficient is nonzero. In degrees zero and
$n-1$ this conclusion is immediate. The return with $Y=0$ also proves that the same degrees
occur everywhere.

Any degree above one forces degree two by contraction. Conversely given full degree two and
degree $p$ with $2\le p<n-1$, choose $v_a,v_b$ dual to $a,b$ in $D$ and distinct basis vectors
$u_1,\ldots,u_p$ in $D_a\cap D_b$. Bracket the initial terms $v_bu_1\cdots u_{p-1}$ and
$v_au_p$. The result is $(v_a+v_b)u_1\cdots u_p\ne0$, giving full degree $p+1$. Thus either all
degrees occur, or just zero and one.

\minor{The short case without eliminating exterior directions}
Write $P=f+X+P_{(2)}+\cdots$ and $Q=g+Y+Q_{(2)}+\cdots$ at $a,b$ respectively. The pairing in
the theorem is
\begin{equation}\label{scalarranktest}
 X_bY_d+X_dY_a+g\,i_di_bP_{(2)}+f\,i_di_aQ_{(2)} .
\end{equation}
Its matrix factors through the two evaluation maps to $k^4$ given by the four coordinates on
either side, with a nonsingular permutation matrix between them. Thus it has rank four precisely
when both maps are onto. On the left $f,X_b,X_d$ are free, and a full exterior initial space
contains a degree-two initial coefficient in $\Lambda^2D_a$ with $i_di_bP_{(2)}=1$ by
independence. This gives surjectivity, and likewise on the right. Only the short case needs the
additional test.

In the short case $M=n$, so the rank-four test gives $n\ge4$. Each $X\in D_a$ has a unique lift
of function zero, with quadratic coefficient $A_a(X)\in\Lambda^2T_a$. Put $W=D_a\cap D_b$. For
$X,Y\in W$ the lifts at $a,b$ have bracket with zero function and vector, hence zero. Its
degree-two term is
\[
 Y\,i_b A_a(X)+X\,i_a A_b(Y)=0 .
\]
If $n\ge5$, then $\dim W\ge3$. For $X\ne0$ wedge with $X$ and vary $Y$ independently of $X$.
Then $i_b A_a(X)$ belongs to each plane $\langle X,Y\rangle$, whose intersection is $kX$ because
$\dim W\ge3$. The assertion also holds at $X=0$ by linearity. This argument is in $T$, so it
imposes no assumption that $A_a(X)$ is supported on $D$. For an outside $d$ the kernel in $V_a$
of the three coordinates $f,X_b,X_d$ has codimension three. Each member has vector $X\in W$ with
$X_d=0$. Against an arbitrary input of function $g$ and vector $Y$ at $b$, the vector of its
product evaluates at $d$ to
\[
 X_bY_d+Y_aX_d+g\,i_di_b A_a(X)=0.
\]
This contradicts rank four. Hence $n=4$.

\minor{Simplicity, including the short case}
The ambient product is Lie by Proposition~\ref{liekernel} and is zero at equal labels. In fact
the square of every zero-function lift $P$ at $a$ with vector $X$ is exactly scalar on each
block. Write $G=FP$ and omit the group monomials. For $Q\in V_b$, $b\ne a$, the return is
$i_b\bigl(G\,i_{a+b}(GQ)\bigr)$. Since $i_bQ=0$, $G^2=0$, and $G\,i_a G=F(i_aF)P^2=0$ by
$i_aP=0$, it reduces to $i_b(G\,i_b G)Q=(i_bG)^2Q=X_b^2Q$. On $b=a$ the result is also zero. For
two distinct labels $b,d$ choose $a\ne0,b+d$ and $X\in D_a$ with $X_{b+d}\ne0$, possible by pair
independence. A zero-function lift of $X$ then separates those labels by this square. Thus every
ideal splits by labels. Such an element with $X_b\ne0$ exchanges both blocks invertibly.

From a nonzero homogeneous ideal element one obtains an element of nonzero function by repeated
contraction of the leading term. A detecting label is always distinct from the current one.
Normalize this function to one. Bracketing with a zero-function lift at the sum of the current
and desired labels, with vector taking value one on the current label, transports function one
to any different nonzero block. Fix independent $a,b,d$. Surjectivity in \eqref{scalarranktest}
gives an ambient block element $P\in V_a$ with $f=X_b=X_d=0$ and $i_di_bP_{(2)}=1$. The pairing
therefore equals $g$ for every second input of function $g$. Taking an ideal element with $g=1$
therefore produces a member of the ideal with zero function and nonzero vector. Its action gives
an entire block by invertible exchange. All other blocks follow by further exchanges. This
proves the converse.
\end{proof}

\section{The polar pencil and its radicals}\label{pencil}

\minor{The pencil and its radicals}
We now assume $m\in\{2,4,8\}$ and $M>m$. Use $Q=C_P(T)$ and $Q_b,I_b$ of Section~\ref{sec}. Let
$B_{a,b}$ be the polar of $q_{a,b}$, with radical $R_{a|b}$ and image $E_{a|b}\subset L_a^*$.
Then $R_{a|b}=J_{\langle a,b\rangle}\cap L_a$ for distinct nonzero labels. In particular
$q_{a,b}$ vanishes on $R_{a|b}$, since the square acts as zero in the simple quotient. This is
stronger than saying that the polar kills $R_{a|b}$, and will be used for the quadratic
calculation of Section~\ref{overlap}. Put $R_{a|0}=R_{a|a}=L_a$. Write $N_a=\bigcap_bR_{a|b}$.
For independent $a,b,d$ let
\[
 e=\dim(E_{a|b}+E_{a|d})-m .
\]
We use the convention $B_{a,b}x=B_{a,b}(x,-)$. The map $x\mapsto (B_{a,b}x,B_{a,d}x)$ has rank
$m+e$ since its kernel is the annihilator of $E_{a|b}+E_{a|d}$. Addition loses at most $m-e$,
the dimension of $E_{a|b}\cap E_{a|d}$. Its result is $B_{a,b+d}$ of rank $m$, so $2e\le m$. We
will also use that the projection of $R_{a|d}$ to $L_a/R_{a|b}$ has dimension $e$, since
$R_{a|d}\cap R_{a|b}$ has codimension $m+e$ in $L_a$. The integer $e$ is the same for every
independent triple by Section~\ref{pre}. If $e=0$, all radicals at $a$ agree and are stable
under arbitrary mixed products by the plane ideal. The ideal argument in the proof of
Theorem~\ref{sectionthm} gives $N_a=0$, contrary to $M>m$.

For distinct nonzero $a,b$, the action of every square of a $b$-vector on $L_a/R_{a|b}$ is
scalar by the plane quotient. Closure under sums, commutators and squares gives the same
assertion for $Q_b$, and dually for $E_{a|b}$. Therefore $[Q_b,Q_d]$ kills $E_{a|b}\cap E_{a|d}$
when $a\ne b,d$. This intersection is nonzero, including coincident planes. Each commutator
combination has one eigenvalue, hence acts nilpotently. When $a\in\{b,d\}$ use the ideal $Q_a$
on its own block. On $H$ nilpotence follows from maximality. Each $[Q_b,Q_d]$ is an ideal of
$Q$. Summing them gives nilpotent action of $[Q,Q]$ by the ideal lemma in Section~\ref{sec}. On
each block the common kernel of the derived algebra is $Q$-stable and carries commuting
operators. A common eigenline there and induction on the quotient give triangularization. The
diagonal map $\pi:Q\to T$ is linear, with kernel $Q_{\rm n}$, and kills commutators. Thus
\[
 B_{a,b}(x,y)=b(\pi[x,y]),\qquad B_{a,b}(qx,x)=b(\pi[q,x^2])=0 .
\]
The first equality follows by polarizing the square on $L_b$. In fact $q_{a,b}(x)=b(\pi(x^2))$
for $x\in L_a$, and $\pi$ is now linear. The second uses $[q,x^2]=[[q,x],x]$. Polarizing in $x$
makes $q$ self-adjoint for every $B_{a,b}$. In particular $Q$ preserves all the radicals. Define
$\Omega_d$ on $L$ as $d\pi$ applied to the neutral component of a bracket. For all $x,y,z\in L$
Jacobi gives
\[
 \Omega_d([x,y],z)+\Omega_d([y,z],x)+\Omega_d([z,x],y)=0 .
\]
The pairing on $H$ is zero because $\pi$ kills commutators. On each nonzero block it is
$B_{a,d}$, and distinct blocks are orthogonal. Its radical is $K(d)=H+\sum_{a\ne0}R_{a|d}$. The
cyclic identity with two radical entries proves closure under brackets. With one such entry it
proves that the induced action on the vector-space quotient $L/K(d)$ preserves the symplectic
form. This is a module for $K(d)$, with no quotient Lie algebra structure required.

\minor{Cyclic radicals}
For every nonzero $a$ and all $b,d$ one has $B_{a,d}(R_{a|b},R_{a|b})=0$ when $b\ne0,a$. Only
independent triples need proof. If the restricted quadratics all vanish we are done. Otherwise
all are nonzero by symmetry. Take independent $a,b,c$, $s=a+b+c$, and
$x\in R_{a|c}, y\in R_{b|a}, z\in R_{c|b}$.
Then $[x,y]\in R_{a+b|b}$ by the plane ideal, and $[[x,y],z]\in R_{s|b}$ by $K(b)$. The cyclic
terms belong to the other two radicals at $s$. These radicals are pairwise orthogonal for every
polar with second argument in $\langle a,b,c\rangle$, since each cross pairing vanishes on a
binary basis consisting of $s$ and the two radical indices. By Jacobi the first term is
orthogonal to all of $R_{s|b}$. Choose $x,z$ with nonzero $q_{a,b}(x),q_{c,a+b}(z)$. For these
fixed $x,z$, the map
\[
 R_{b|a}\longrightarrow R_{a+b|b}\longrightarrow R_{s|b},
 \qquad y\longmapsto[x,y]\longmapsto [[x,y],z]
\]
is the composite of restrictions of invertible exchanges. All three spaces have dimension $M-m$,
so the first cyclic term fills $R_{s|b}$. This proves the assertion after relabelling.

In a three-space $U$ let $C_a(U)$ be the sum of these radicals for $b\in U\setminus\{0,a\}$. It
is totally isotropic for each polar indexed by $U$, by the preceding argument. Also
$[C_a,C_b]\subset C_{a+b}$ for distinct nonzero labels there. If either radical belongs to the
plane of $a,b$, use its ideal. Otherwise the two possible indices of the first radical differ by
$a$, those of the second by $b$. They form intersecting affine lines in the four points outside
the plane. Use $K(d)$ for the common index $d$.

\section{Half-dimensional intersections}\label{inc}

\begin{result}\label{half}
For a general full marking with $m=4,8$ and $M>m$ one has $e=h=m/2$. For independent $a,b,d$ the
restriction of $q_{a,b}$ to $R_{a|d}$ is nonzero.
\end{result}

\minor{A switch when the rank loss is one}
Suppose $e=1$ and $m\in\{2,4\}$. On each $L_a/R_{a|b}$ the difference between any $q\in Q_p$ and
its eigenvalue has rank at most one if $p\ne a$, since its image comes from $R_{a|p}$. For $p=a$
it is zero by the plane square. The rank is even because pairing this difference with the
symplectic form gives an alternating form. Consequently each $Q_p$ acts by scalars on every such
quotient. Summing over $p$ gives $Q_{\rm n}L_a\subset N_a$. Indeed the scalar action of $Q_i$ on
any plane quotient in which $i$ occurs follows by restricting the squares to the rank-two model.
On its own block those squares induce zero. The even-rank assertion uses $B_{a,b}(qx,x)=0$ from
Section~\ref{pencil}, which also holds for $q$ minus a scalar.

Fix $U=\langle a,b,p\rangle$ of dimension three. Set $S_a=\bigcap_{u\in U} R_{a|u}$ and
$H'=\{h\in H:U(\pi h)=0\}$. Let $Z_a\subseteq S_a$ be any fixed subspace. We prove the implication
\[
 [Z_a,L_b]\not\subset R_{a+b|p}
 \quad\Longrightarrow\quad
 B_{a+b,p}([L_b,R_{a|p}],R_{a+b|b})=0 .
\]
It is useful that the conclusion has the full $R_{a|p}$, independent of the chosen $Z_a$.

To prove the implication, use the formal switch of Section~\ref{pre}. For $\xi\in L_b$ write
$X=\ad\xi$. Change the idempotent dual to $b$ in a basis beginning with $a,b,p$ by
$\sum_{i\ge0}(tX)^{2^i}$. On $L_a,L_p,H$ the new projection gives $v_t=v+tXv+t^2X^2v+O(t^4)$.
For $x\in Z_a,w\in L_a$ put $h=[x,w]\in H'$. Then $h_t\in H'[[t]]+tS_b$ since $[h,\xi]=(h-\pi
h)\xi\in N_b$ and each term $X^{2^j}h$ for $j\ge1$ is a neutral commutator in $[Q,Q]$. This
element acts nilpotently on $H+\sum_{0\ne u\in U}L_u$. Indeed $H'+\sum S_u$ is a graded
subalgebra by the radical subalgebras and the equal-label polars. Its homogeneous elements act
nilpotently on this space by their eigenvalues, hence the graded Engel argument in
Section~\ref{sec} applies.

As $X,X^2$ are derivations,
$[x_t,w_t]-h_t=t^2[Xx,Xw]+O(t^3)$.
Work over $\overline{k((t))}$ with the specialization convention of Section~\ref{pre},
p.~\pageref{border}. The constant term of each open condition at the chosen general point is a
unit. Thus the polar rank, and the linearity of the single eigenvalue on the moving centralizer,
persist on the generic fibre. The new $p$-block stays inside $H+\sum_{0\ne u\in U}L_u$, since
the outside idempotents were fixed. Thus $h_t$, which is neutral in the new marking, has
eigenvalue zero there.

Write $\widetilde B_t(v,w)$ for the moving polar at $(a,p)$ pulled back by the projection
$v\mapsto v_t$. Projection gives integral bases reducing to the old ones by a unit minor. On the
moving $p$-block the matrix of
$t^{-2}([x_t,w_t]-h_t)$ is integral and reduces to the action of $[Xx,Xw]$. A fixed sufficiently
high two-power of a matrix with a single eigenvalue is scalar. Reading a diagonal entry shows
that the eigenvalue is integral and specializes to the unique eigenvalue of the reduction.
Consequently
\[
 \widetilde B_t(v,w)\bmod\mathfrak m=B_{a,p}(v,w),\qquad
 t^{-2}\widetilde B_t(x,w)\bmod\mathfrak m=B_{a+b,p}(Xx,Xw),
\]
where $\mathfrak m$ is the maximal ideal of the valuation ring. This uses no formal extraction
of a square root in $k[[t]]$. Border a nonsingular minor of order $m$ of the original polar by
the row of $x$ and a column $y\in R_{a|p}$. The corresponding moving determinant with the last
row divided by $t^2$ vanishes by the rank bound. On reduction the last column above the corner
is zero, and the original minor survives. Consequently
\[
 B_{a+b,p}(Xx,Xy)=0.
\]
Assume the noncontainment. Then $XZ_a\subset R_{a+b|b}$ by the plane ideal, and for general
$\xi$ its projection modulo $R_{a+b|p}$ is nonzero by noncontainment. It therefore fills the
one-dimensional image of $R_{a+b|b}$. For each such $\xi$ the displayed vanishing holds with
$Xx$ replaced by any vector of $R_{a+b|b}$. Holding that vector and $y$ fixed now leaves an
identity \emph{linear} in $\xi$, so it holds everywhere. It follows that
\[
 B_{a+b,p}([L_b,R_{a|p}],R_{a+b|b})=0. \tag{A}
\]

\minor{Excluding $m=4,e=1$}
Assume $m=4,e=1$. Then $\dim L_a/S_a=5$ by additivity and $e=1$. Mixed stability of all the $S$
is impossible. Otherwise $L_a$ acts between the two five-dimensional quotients at $b,a+b$. On
their direct sum, a commutator from $x,y\in L_a$ acts by $B_{a,b}(x,y)I$. Indeed the nilpotent
part takes its values in the respective $N$ spaces, and $B_{a,b}=B_{a,a+b}$. The same reasoning
gives scalar squares. Two symplectic pairs force divisibility by four, contradicting dimension
ten. Indeed subtract scalar square roots from the first operator of each pair. For a shifted
pair $U,V$ with $U^2=0$ and $UV+VU=I$, one has $\im U\subseteq\ker U$ and $z=UVz$ for $z\in\ker
U$. Thus $\ker U=\im U$ has half the dimension, and the other pairs act on it. Induction gives
divisibility by $2^j$ for $j$ pairs. We will also use this divisibility test with four pairs
below. The plane ideal already gives $[S_a,L_b]\subset R_{a+b|b}$. If containment also held in
$R_{a+b|p}$, general symmetry would give mixed stability for every pair, since those two
radicals intersect in $S_{a+b}$. Thus
\[
 [S_a,L_b]\not\subset R_{a+b|p}.
\]

Apply the preceding implication with $Z_a=S_a$. In particular (A) holds for every independent triple.

In the simple quotient for $\langle a,b\rangle$ write the blocks as $A,B,C$. In $A$ put
$U_A=\{\bar x:B_{a,p}(x,R_{a|b})=0\}$,
$D_A=U_A^\perp$ for the plane polar, and let $W_A$ be the image of $R_{a|p}$. The first is a
hyperplane by isotropy and $e=1$. The last two are lines. Use the same definitions at the other
points. To see mixed closure of the $U$ spaces, take lifts of $\bar x\in U_A,\bar y\in U_B$ and
$z\in R_{a+b|b}$. In the cyclic identity for $\Omega_p$ the terms paired with $x,y$ vanish since
$[y,z]$ and $[z,x]$ lie in the plane ideal. Thus $[\bar x,\bar y]\in U_C$. For $0\ne u\in D_C$,
multiplication $M_u:A\to B$ maps $U_A$ into $D_B$ by adjunction. It is singular, hence of rank
two by the split matrix product. Its image on $U_A$ equals $D_B$, which its adjoint kills since
$M_u^*M_u=0$. Thus all mixed products of the $D$ lines are zero. By (A), $W_A B\subset U_C$, so
$W_A D_C=W_A D_B=0$ by adjunction and relabelling. In the model $AB\to C$ given by matrix
product, $xv=0,\ \operatorname{adj}(x)w=0$ for fixed nonzero $v\in D_B,w\in D_C$ force $x$ to
kill $\im v$ and have image in $\im w$. This space has dimension one, proving $W_A=D_A$.

Now $J_a'=R_{a|b}+R_{a|p}$ and $K_a'$ the inverse image of $U_A$ are independent of the
complementary pair. Replacing $p$ by $p+b$ leaves the defining functional on $R_{a|b}$ unchanged
and hence leaves $D_A=W_A$ unchanged. Swapping $b,p$ gives the same $J_a'$ by definition and
gives the same $K_a'$ because $U_A=W_A^\perp$ identifies its inverse image with
$\{x:B_{a,b}(x,R_{a|p})=0\}$. These changes generate all choices of complementary basis modulo
$a$. We have $J_a'\subset K_a'$, with successive dimensions $\dim K_a'/J_a'=2$ and $\dim
L_a/K_a'=1$. Choose $v_a$ outside $K_a'$. The mixed inclusions above imply
\[
 [K_a',K_b']\subset K_{a+b}',\quad [J_a',L_b]\subset K_{a+b}',\quad
 [w,v_b]\equiv\lambda_{a,b}(\bar w)v_{a+b}\pmod{K_{a+b}'}
\]
for $w\in K_a'$. Indeed $J_a'$ has plane image $W_A$, whose products with $B$ land in $U_C$ by
(A), so the displayed functional factors through $K_a'/J_a'$. On $L_b/K_b'$ the square of $\ad
w$ acts by its eigenvalue, since $Q_{\rm n}L_b\subset N_b\subset K_b'$. Both intervening maps
preserve the respective hyperplanes by the first inclusion. Thus
$\lambda_{a,b}\lambda_{a,a+b}=q_{a,b}$ on $K_a'/J_a'$. Its polar is nondegenerate on $U_A/D_A$,
so these functionals are independent.

For $Y\in J_a'$ put $y_b=B_{a,b}(Y,v_a)$ and $w_b=[Y,v_b]\bmod J_{a+b}'$. The kernel of $y_b$ on
$J_a'$ is $R_{a|b}$ by $D_A=W_A$, so $y_b,y_p$ are independent. Jacobi on $Y,v_b,v_a$ and the
square of $v_b$ on $Y$ give
$\lambda_{a+b,a}(w_b)=y_b$ and $\lambda_{a+b,b}(w_b)=0$.
In the first equation $[Y,[v_b,v_a]]$ is in $K_b'$, and $[[Y,v_a],v_b]$ has class $y_bv_b$ there
modulo $K_b'$. For the second, $(\ad v_b)^2Y$ lies in $J_a'$ by $Q$-stability of the radicals.
The two functionals form a basis of the dual of $K_{a+b}'/J_{a+b}'$. Thus $w_b=y_b u_b$ with
$u_b\ne0$ fixed. Jacobi on $Y,v_b,v_p$ modulo $K_{a+b+p}'$ gives
$y_b\lambda_{a+b,p}(u_b)=y_p\lambda_{a+p,b}(u_p)$.
Independence forces the first coefficient to vanish. Replace $p$ by $p+a+b$ to obtain a second
independent vanishing on $u_b$, a contradiction.

\minor{Nonzero restricted norm when $m=4$}
We have $e=2$. In each plane the images of the three $C$ spaces are isotropic planes, closed
under mixed products. If the norm vanished on one it would vanish on all, with equal mixed image
dimensions, by symmetry. A plane of singular two-by-two matrices either has a fixed image line
or kills a fixed line, since two rank-one matrices with different images and kernels sum to an
invertible matrix. Use the matrix product $AB\to C$ and its adjoints
$(x,z)\mapsto\operatorname{adj}(x)z$, $(y,z)\mapsto z\operatorname{adj}(y)$. Two image
restrictions give the full image-restricted plane of $A$, so the adjoint product $AC$ vanishes.
Two kernel restrictions give the dual contradiction. An image restriction then a kernel
restriction gives a line with specified image and kernel. The singular plane in $C$ must
preserve one of them, forcing the corresponding adjoint product to vanish. A kernel restriction
then an image restriction gives either the full matrix space or zero. In the zero case $AC$
cannot also vanish since the kernels of all adjugates of $A$ have zero intersection. This proves
the assertion for $m=4$.

\minor{The external representation when $m=8$}
Fix $d$. On $L/K(d)$ write $V_i=L_i/R_{i|d}$ and $P_i=V_i\oplus V_{i+d}$ for a nonzero coset.
The operator $X_i(x)$ of $x\in L_d$ has square $q_{d,i}(x)$ and commutator polar $B_{d,i}$. Four
symplectic pairs make this sixteen-dimensional module irreducible by the divisibility argument above.

Two facts about this action will be needed even when the external norms are nonzero. First,
$\ker X_i=R_{d|i}$. The plane ideal gives one inclusion. Commuting an operator in the kernel
with all $X_i(w)$ gives the reverse by the polar. Second, for $a\ne0,d$, $u\in R_{a|d}, v\in
R_{a+d|d}, x\in L_d$ and every $b$ we have
\[
 B_{d,b}([u,v],x)=B_{a,b}(u,[v,x])+B_{a+d,b}(v,[x,u])=0 .
\]
Indeed each inner bracket belongs to the same radical as its partner by the plane ideal. Apply
cyclic isotropy. Thus $[u,v]\in N_d$ and acts trivially on every $P_i$.

Suppose all external norms on radicals vanished. Set $W=\sum_{a\ne0,d} R_{a|d}$. Then $W+[W,W]$
is an ideal of $K(d)$ since $H+L_d$ preserves $W$ and $K(d)=H+L_d+W$. In degrees other than
$0,d$ this ideal has precisely the parts $R_{a|d}$ by containment in $K(d)$. Its neutral part
lies in $H\cap Q_{\rm n}$ by cyclic isotropy. Its $d$ part lies in $N_d$ by the cross-bracket
calculation above. Hence its homogeneous elements are nilpotent on $L$ and the quotient module.
Graded Engel on the quotient module now gives a nonzero common kernel. It is graded and stable
under $L_d$ since the acting algebra is an ideal of $K(d)$. It therefore meets some $P_i$
nontrivially and contains that $P_i$ by irreducibility. Vanishing of the action on a specified
$P_i$ is a constructible condition on $(d,i)$, so binary symmetry gives vanishing on every
$P_i$. Thus for independent $a,b,d$ we have $[R_{a|d},L_b]\subset R_{a+b|d}$. In the plane
quotient for $a,b$ take the image of $R_{i|d}$ at each $i\in\{a,b,a+b\}$. Explicitly this is
$(R_{i|d}+R_{i|j})/R_{i|j}$ for either of the other two indices $j$. These images have dimension
$e$ strictly between zero and eight. Since the same inclusion holds for all ordered pairs in
this plane with the same outside $d$, they are mixed-stable. Their equal-label brackets complete
them to a proper ideal, impossible. The test $q_{a,b}|_{R_{a|d}}=0$ is constructible and
invariant under transport of the ordered independent triple. By the binary symmetry of
Section~\ref{pre}, failure of universal vanishing makes this restriction nonzero for every such
triple.

For independent $a,b,d$ write $c=a+b$. Let $\mathcal Y$ be the action of $R_{a|d}+R_{a+d|d}$
between $P_b$ and $P_c$. The blocks in opposite directions are adjoints for $\Omega_d$. The
actions commute. Indeed the cross bracket kills all $P_i$ by the calculation preceding the
temporary vanishing assumption. For $y,y'$ in one of the two radicals, $[y,y']\in H\cap Q_{\rm
n}$ by isotropy. If $x\in L_d$, both $[y,[y',x]]$ and $[y',[y,x]]$ are in $N_d$ by the cross
assertion. Hence $[y,y']$ commutes on each $P_i$ with $X_i(L_d)$ and is a nilpotent scalar by
Schur, hence zero. To treat squares one must use the restricted identity directly. The element
$[y,x]$ belongs to the opposite radical, so $[y,[y,x]]\in N_d$. This gives $[(\ad y)^2,\ad
x]=\ad[y,[y,x]]$ acting trivially there. The square is therefore scalar separately on $P_b$ and
$P_c$. If one scalar is nonzero, the exchange in that direction is injective and hence
invertible by dimension, so the scalars agree. All squares are therefore scalar. For a
homogeneous action from $y\in R_{a|d}$ the scalar is $q_{a,b}(y)$, read on $V_b$ as an invariant
subquotient for the square.

The nonzero restricted norm gives an exchange in $R_{a|d}$ of square one after scaling. Identify
$P_c$ with $P_b$ by this exchange. Commutation makes both off-diagonal blocks of an action the
same matrix $u$. They span a commuting unital linear space $E'$ (containing the identity). Let
$B$ be the unital algebra generated by $E'$. It is commutative and every element has scalar
square by the Frobenius identity. Consequently $u^2=\eps(u)^2I$ defines a $k$-algebra
homomorphism $\eps:B\to k$. Its kernel consists of square-zero elements and every element
outside the kernel is invertible. Thus $B$ is local. On $E'$ the operators
\[
 C_x(u)=X_c(x)u+uX_b(x),\qquad x\in L_d
\]
preserve $E'$ by Jacobi, since $[L_d,R_{a|d}]\subset R_{a+d|d}$ and conversely. Even after the
identification, $X_c$ denotes the transported operator, which can differ from $X_b$. Left and
right composition commute, so
\[
 C_x^2(u)=(q_{d,c}(x)+q_{d,b}(x))u=q_{d,a}(x)u.
\]
Polarization gives $[C_x,C_y]=B_{d,a}(x,y)I$. Four symplectic pairs therefore give $16\mid\dim
E'$. Moreover, for $u\in E'$,
\[
 [X_b(x),u]=C_x(u)+C_x(1)u\in B .
\]
By Leibniz, $[X_b(x),B]\subset B$. This uses only stability of the algebra generated by $E'$.
Stability of $E'$ under these commutators is not yet needed.

\minor{A dimension bound from the scalar commutators}
Here is a direct argument specific to the representation just obtained. Put
$V=X_b(L_d)\subset\End_k P_b$. It has dimension eight by the kernel calculation. The relation
$[v,w]=\langle v,w\rangle I$ defines a nondegenerate alternating form on $V$, induced by
$B_{d,b}$. In particular $V\cap kI=0$. Every element of $V$ has scalar square.

Choose \emph{any} basis $v_1,\ldots,v_8$ of $V$ and let $v^i$ be the dual basis for
$\langle\ ,\ \rangle$. For a subset $J$ write $v_J$ for the ordered product of its basis
elements, including $v_\varnothing=I$. The commutator $\delta_i=[v^i,-]$ deletes $v_i$ from an
ordered product containing it, and gives zero otherwise. Indeed the bracket with each factor is
scalar and equals its $i$th coordinate. For a nontrivial relation among the $v_J$, choose a
nonzero coefficient of maximal cardinality and apply all the deletions indexed by that set. The
result is this coefficient times $I$, a contradiction. There are $2^8=16^2$ products, so they
form a basis of $\End_k P_b$.

Now let $W=V\cap B$. Commutativity of $B$ makes $W$ isotropic, whence $s=\dim W\le4$. Start the
preceding basis with a basis of $W$. We claim $B=k[W]$. In an expansion of $u\in B$, let $v_J$
occur with nonzero coefficient of maximal degree. If $j\in J$ with $j>s$, delete all the indices
in $J\setminus\{j\}$. The result belongs to $B$ by commutator stability. It is a scalar plus a
vector of $V$ with nonzero $v_j$ coefficient, contradicting $V\cap B=W$ after subtraction of the
scalar. Thus every highest term is already a product in $W$. Subtract those terms and descend in
degree. Conversely the products in $W$ lie in $B$, so $\dim B=2^s$. As $1\in E'$, we obtain
\[
 16\le\dim E'\le\dim B=2^s\le16 .
\]
In particular $E'=B$ and $W$ is Lagrangian. This proves the bound before any assumption on the
size of $R_{a|d}$ beyond the existence of the exchange.

Any nonzero ideal stable under the $\delta_i$ contains a nonzero scalar by the same highest-term
calculation. Thus the ring structure also fits the Harper--Yuan theorem \cite{har,yuan}, in the
form \cite[Theorem~2.4]{dsv}. See \cite{block} for the broader ring-theoretic context. The
direct proof gives the specific action needed below.

\minor{Parity and evaluation}
Relative to $P_b=V_b\oplus V_{b+d}$ the exchange used to identify $P_c$ with $P_b$ preserves the
two summands in order. The operators from $R_{a|d}$ preserve parity and those from $R_{a+d|d}$
reverse it. Since $B=E'$, these two images give precisely $B_0,B_1$. The second contains a unit
by nonvanishing of the external norm with $a+d$ in place of $a$. Every element of $V$, hence of
$W$, reverses parity. The residue $\eps$ cannot vanish on all of $W$, since $W$ generates $B$
and an odd element is a sum of odd products. Choose a basis $w_1,\ldots,w_4$ of $W$ with
$\eps(w_1)=1$ and $\eps(w_i)=0$ for $i>1$. Thus $w_1^2=1$, $w_i^2=0$ for $i>1$. The ordered
products are again a basis. In particular
\[
 B_0=k[w_1w_2,w_1w_3,w_1w_4],\qquad B_1=w_1B_0 .
\]
The three displayed generators square to zero and their eight square-free products give the even
basis.

The even operator $w_1w_2w_3w_4$ is nonzero by independence. Choose a homogeneous vector $p$ on
which it is nonzero, multiplying $p$ by $w_1$ if necessary to have $p\in V_b$. Then
$(1+w_1)w_2w_3w_4p\ne0$ because its two summands have different parities. The algebra $B$ is the
truncated polynomial algebra on the four square-zero generators $1+w_1,w_2,w_3,w_4$, by
generation and dimension. Every nonzero ideal contains their product, by multiplying a
lowest-degree monomial of a nonzero element by its complement. Hence $\Ann_B(p)=0$, and $B\to
P_b$, $u\mapsto up$, is an isomorphism by dimension. In particular $B_0p=V_b$.

Now $S=R_{a|d}\cap R_{a|b}$ has codimension $e$ in $R_{a|d}$. The entire $R_{a|d}$ maps onto
$B_0$, since it gives the parity-preserving operators and $R_{a+d|d}$ gives only the
parity-reversing ones. Therefore the image of $S$ in $B_0$ has dimension at least $8-e$.
Evaluate on $p$ and transport the result to $V_c$ by the original exchange. Evaluation is
injective on $B_0$ and, for an element of $S$, the plane ideal puts the result in the image of
$R_{c|b}$ modulo $R_{c|d}$. This image has dimension $e$. Consequently
\[
 8-e\ \le\ \dim\operatorname{im}(S\to B_0)\ \le\ e\ \le\ 4 .
\]
We get $e=4$, rank four for the action of $S$ from $V_b$ to $V_c$, and $M\ge16$ since $\dim
R_{a|d}=M-8\ge\dim B_0=8$. This finishes the proof of Theorem~\ref{half}.

\section{The boundary of plane multiplicity two}\label{boundary}

Let $m=2<M$. Here $e=1$ by the polar bound and positivity. The even-rank argument at the start
of Section~\ref{inc} gives $Q_{\rm n}L_a\subset N_a$. If $[N_a,L_b]$ has nonzero image modulo
$R_{a+b|p}$ for an independent triple, all such triples have this property at general position.
Apply the switch implication of Section~\ref{inc} with $Z_a=N_a\subseteq S_a$ and $m=2$. It
gives (A) with the full column space $R_{a|p}$ for every independent triple. In the
two-dimensional plane block the annihilator of the radical image line for the other polar is the
line itself. More explicitly the target in (A) is $R_{a+b|p}+R_{a+b|b}$ since the image of
$R_{a+b|b}$ modulo $R_{a+b|p}$ is a Lagrangian line. Projecting to the simple plane for $a,b$,
write $W_i$ for the image of $R_{i|p}$ at each of the three labels. We have just proved $[\bar
L_b,W_a]\subset W_{a+b}$. Permuting the three labels gives all the mixed inclusions. The nonzero
proper lines $W_i$ would therefore extend to a proper ideal by the ideal argument of
Section~\ref{sec}, contradicting simplicity. Thus $[N_a,L_b]\subset N_{a+b}$ for every mixed
pair, giving $N=0$ and $Q=T$.

The same argument in the general simple three-quotient gives zero common radical there. Indeed
Section~\ref{pre} transfers the finite generic tests used in the argument and the plane
quotients agree under nesting. Write $J_a=J_U\cap L_a$. By nesting each $R_{a|b}$ for $b\in
U\setminus\{0,a\}$ contains $J_a$ and gives the corresponding radical $R_{a|b}/J_a$ in the
simple quotient. Their projections therefore have the same pairwise intersection codimensions
inside each projected radical. Distinct plane radicals therefore remain distinct after
quotienting, excluding $M_3=m$. Thus in the quotient the common radical has codimension $m+e=3$
and $M_3=3$.

For the missing norm check, in $k\times k$ the three isotropic lines would, if singular, be
coordinate axes. Equal axes on the first two blocks force the same axis on the third by the
product, and an adjoint product then vanishes. Opposite axes give zero product, and simultaneous
vanishing of both adjoint products would require the third axis to equal both. These contradict
the equal mixed image ranks. Thus for $m=2$ the same conclusion as in Theorem~\ref{half} holds,
with $h=1$.

\section{The coefficient ring as a centroid}\label{coeff}

\minor{Two radicals determine the two coordinates}
For $U=\langle a,b,d\rangle$ of dimension three let
\[
 S_a=R_{a|b}\cap R_{a|d},\quad C_a=R_{a|b}+R_{a|d},\quad
 F_a=L_a/C_a,\quad A_a=F_a^* .
\]
The intersection is independent of the complement by additivity. In $L_a/R_{a|b}$ the images of
the other two radicals are mutually orthogonal isotropic $h$-spaces by Section~\ref{pencil},
hence equal. This proves the assertion for the sum as well, agreeing with the earlier $C_a(U)$.
The dimensions of $L_a/S_a,C_a/S_a,F_a$ are $3h,2h,h$. For $x\in C_a$ set
\[
 X_u(\bar v)=B_{a,u}(x,v),\qquad u\in U.
\]
Isotropy makes this well-defined. The map identifies $C_a/S_a$ with all binary additive
functions $X:U\to A_a$ with $X_a=0$, by its kernel and dimensions. The image of $C_a$ in the
plane quotient at $a,b$ is a Lagrangian $W_a$ identified with $A_a$ by $X_b$. Its mixed products
land in $W_{a+b}$ and are denoted by $*$ on the $A$ spaces. The norm on $W_a$ is the square of a
nonzero linear function $\eps_{a,b}$ by Theorem~\ref{half} and Section~\ref{boundary}.

\minor{The product and two uses of Jacobi}
Put $c=a+b$. For $x\in C_a,y\in C_b,v\in L_c$, the cyclic identity gives
\[
 B_{c,u}([x,y],v)=X_u(\overline{[y,v]})+Y_u(\overline{[x,v]}).
\]
In the plane, pairing with $W_c$ identifies $F_c$ with its dual partner. By adjunction
$[y,-]:F_c\to F_a$ is dual to $A_a\to A_c$, $u\mapsto u*Y_a$. Thus
\[
 Z_u=X_b*Y_u+X_u*Y_a,\quad Z=X([x,y])\pmod {S_c}.
\]
In particular $[S_a,C_b]\subset S_c$. On $F_b\to F_c$, the action of $x$ is dual to $A_c\to A_b$
given by $X_b*-$, with the direction of the dual essential.

For independent $a,b,d$ choose coordinate vectors supported respectively at $b,d,a$ in this
basis, with entries $u,v,w$. Bracketing the first two gives the vector supported at $d$ with
entry $u*v$. Bracketing with the third gives the sum of the dual coordinates at $a,d$ times
$(u*v)*w$. Here the evaluation of the third vector at $a+b$ equals $w$, while evaluation of the
intermediate vector at $d$ gives $u*v$. More explicitly, writing $\alpha,\beta,\delta$ for the
binary dual basis, the three terms have directions $\alpha+\delta,\beta+\alpha,\delta+\beta$.
Comparing the $\alpha,\beta,\delta$ coordinates in Jacobi forces
\[
 (u*v)*w=(v*w)*u=(w*u)*v.
\]
The plane compositions give $u*(u*v)=\eps_{a,b}(u)^2v$. Choose $v,w$ with nonzero product.
Reassociation first on $a,b,d$, then on $a,a+b,d$, gives
\[
 u*(u*(v*w))=(u*(u*v))*w .
\]
Hence $\eps_{a,b+d}=\eps_{a,b}$. The index $b+a$ already gives the same plane and coordinate.
Write $\eps_a$ for this functional. Multiplicativity of the norms implies
$\eps_{a+b}(u*v)=\eps_a(u)\eps_b(v)$.

\minor{Transport with no ambiguity along loops}
This argument works in any binary dimension at least three whenever the $A_a$ and pair products
are defined independently of a third label. Locally this holds within a fixed three-space.
Globally it follows as soon as $C_a(U)$ is independent of $U$, because then $X_b$ and the plane
quotient use only $a,b$.

Choose elements of residue one at basis labels. For a nonempty support $I$ take their product
$e_I$ (using the same symbol $I$ for a support and its nonzero binary label). Rebracketing
disjoint nonempty subsets uses independent triples, so this is well-defined. For distinct supports
\[
 e_I*e_J=e_{I\triangle J}.
\]
Indeed interchange them if necessary to take $i\in I\setminus J$. For $I=\{i\}$ this is the
disjoint case, for $I\setminus\{i\}=J$ it is the repeated-input rule. Otherwise
$i,I\setminus\{i\},J$ are independent. Move $i$ out and induct on $|I|+|J|$.

Identify $A_a\to A_b$ by $u\mapsto e_{a+b}*u$. These maps are inverse in pairs. On independent
triangles the composite agrees with direct transport by associativity for $a,a+b,b+c$. A
dependent triangle can be divided into three independent ones through a point off its plane.
Thus every closed path acts trivially by triangulation, including backtracking. All $e_a$ become
a common $1$. For independent $a,b,c$, multiplication by $e_{b+c}$ on the result of $u*v$ can be
moved to $v$ since $a,b,b+c$ are independent. Change $b$ through an outside point for a
dependent triple. We can thus change the second label to any point distinct from the first,
without changing the transported operation. Symmetry gives the analogous changes of first label.
All ordered pairs are connected by these moves, inserting a spare label if a desired change
would produce equal labels. The resulting product is consequently independent of the labels. It
is commutative, unital and associative, the last property by choosing three independent labels.
In the resulting ring $R$, $u^2=\eps(u)^2 1$ by the repeated-input rule. The kernel of $\eps$ is
its unique maximal ideal.

\minor{The ring of the labelled coefficient system is intrinsic}
Define the centroid of the mixed system to consist of tuples $D=(D_a)\in\prod\End_k A_a$ satisfying
\[
 D_{a+b}(u*v)=(D_a u)*v=u*(D_b v).
\]
This is the degree-preserving part of the ordinary centroid in \cite[\S2.1]{bn} if one takes the
direct sum of the $A_a$ and sets products at equal labels to zero. Indeed the centroid equations
on these extra pairs are then automatic for degree-preserving maps. This observation uses no
Jacobi identity for that auxiliary algebra. The identification on different sections will
require the comparison below.

It is an algebra under composition. In any of the coordinates just constructed, inserting a unit
in one slot identifies all $D_a$. Inserting it in the other shows the common operator is
multiplication by $D(1)$. Conversely each multiplication belongs to the centroid. Thus the
centroid identifies the ring without choosing any units. When two choices give rings $R,R'$,
their coordinate changes have the form
\[
 u\longmapsto w_a\,\sigma(u),\qquad
 \sigma:R\xrightarrow{\sim}R',\quad w_aw_b=w_{a+b},\quad w_a^2=1 .
\]
Indeed conjugation on the centroid gives $\sigma$ and semilinearity gives the first formula with
$w_a$ a unit. The product law gives the second and residue one gives the third. This explains
why arbitrary independently chosen coordinate changes need not be identical.

For $h=1$ one gets $R=k$. For $h=2$ the ring is $k[t]/(t^2)$. For $h=4$ use the even algebra
$B_0$ from Section~\ref{inc}. We proved there that $B_0$ is a truncated polynomial ring on three
square-zero generators, with regular module $V_b=B_0p$.

In the external representation identify $V_b$ with the regular $B_0$-module and transport to
$V_c$ using $y_0\in R_{a|d}$ with $X_b=1$. This change of exchange preserves the spaces of
multipliers. If $Y_*$ is the original identification and $Y_0$ the new one, then $Y_*^{-1}Y_0$
is a unit in $B_0$. Multiplication by its inverse preserves both $B_0$ and $B_1$. The choice is
possible since $C_a/S_a$ admits independent values $X_b=1$ and $X_d=0$, and the latter says
$y_0\in R_{a|d}$. The new exchange has square one since the scalar square equals $\eps(1)^2$.
The image $I=C_b/R_{b|d}\subset V_b$ has dimension four. Its coordinate $Y_d$ identifies $I$
with $R$ and is unchanged by this transport, since $X_b(y_0)=1$ and $X_d(y_0)=0$. For arbitrary
$y\in R_{a|d}$, the action on $I$ is multiplication by $X_b$ by the vector formula. All $B_0$
multiplications arise and all $X_b\in R$ occur. In fact the coefficient at $d$ of the mixed
product with $w\in C_b$ is $X_b(y)Y_d(w)+X_d(y)Y_a(w)=X_b(y)Y_d(w)$. Thus the action is read
without choosing a lift of $Y_d(w)$. In particular $I$ is an ideal of the regular module. Under
the coordinate $Y_d$ the image of $B_0\to\End_k I$ is precisely the algebra of multiplications
on $R$, with a cyclic vector of coordinate $1$. Hence $I$ is cyclic over $B_0$ and $R\simeq
B_0/\Ann I$. Write $I=(f)$. If $f\in\mathfrak m^2$, then $f\mathfrak m\subset\mathfrak m^3$ has
dimension at most one, a contradiction. Thus $f$ has nonzero linear part. Complete its class to
a cotangent basis. The three lifts generate by nilpotence and square to zero, giving the same
monomial basis by dimension. Consequently $\Ann I=(f)$, and
\[
 R\simeq k[t_1,t_2]/(t_1^2,t_2^2).
\]
For each ring denote the top monomial by $\rho$ and its coefficient by $\tau$. If $h=1$, this
pairing functional is the identity. The zero differential used for a scalar ring in
Section~\ref{lift} has a different purpose. Complementary monomials prove that $\tau(uv)$ is
perfect. Identify $F_a$ with $R$ by this pairing. The dual actions become ordinary
multiplication. Under the above change of units the function coordinates are determined by
$\tau'(w_a\sigma(u)f')=\tau(uf)$ for every $u$. This dual transformation is necessary when
comparing sections.

\begin{prop}[Comparison on intersections]\label{centroidrestriction}
Suppose $C_a(U)$ is independent of $U$ through $a$. Use the coefficient space $A_a$ itself at
each point. For any binary subspace $W$ of dimension at least two let $Z(W)$ denote the centroid
of the restricted mixed system. Every restriction $Z(\Gamma)\to Z(W)$ is an isomorphism. On
intersections of dimension one the two images in $\End A_a$ coincide. In all these assertions
the maps refer to the coefficient system, with its given labels.
\end{prop}
\begin{proof}
Use the global $e_a$ constructed above. On a plane with nonzero labels $a,b,c$ the centroid
identities at $(u,1)$ and $(1,u)$ give
\[
 D_c(u)=D_a(u)=D_b(u)=uD_a(1).
\]
For larger $W$ the same calculation on every pair fixes one multiplier throughout $W$. Any such
multiplier extends uniquely to the entire system. At a single common point the images are
precisely these multiplication operators, with evaluation at the unit giving injectivity. For
$h>1$ the entire endomorphism algebra at that point would be too large.

Thus comparison of two local centroids by restriction to a nonzero intersection equals extension
to $\Gamma$ followed by restriction. Around any closed chain these maps compose to the identity.
Conversely, compatible tuples on all three-spaces determine their components at each point. Even
if agreement has only been tested on planes, two three-spaces containing $a$ can be connected
through three-spaces containing $a$ and meeting consecutively in planes. If their intersection
is just $\langle a\rangle$, use the span of $a$ and one additional vector from each. Each mixed
product belongs to a three-space, so the global tuple satisfies the centroid equations. The
construction is natural under isomorphisms respecting the labelled products, since conjugating a
tuple commutes with restriction.
\end{proof}

\minor{The action on function coordinates}
For a ring comparison $\sigma:R\to R'$ there is a unique $j_\sigma\in R'$ with
$\tau'(j_\sigma\sigma(z))=\tau(z)$ for every $z$. It is a unit since multiplication by a nonunit
has a kernel and the old pairing is perfect. The formula for the dual coordinate is therefore
\[
 f'=w_a^{-1}j_\sigma\sigma(f),\qquad
 j_{\sigma'\sigma}=j_{\sigma'}\sigma'(j_\sigma).
\]
The second equality follows by applying the defining trace twice. The unit at $a$ for the
composite is $w'_a\sigma'(w_a)$. This proves compatibility on the dual coordinates as well. The
hypothesis on $C_a(U)$ is indispensable to this argument. Isomorphism of the abstract local
rings alone gives no identification of the quotients of $L_a$.

\section{The first positive layer and the section ideal}\label{first}

\minor{The first possible extra coordinate}
Fix a three-space. Write $f(v)$ for the class of $v$ in its $F$ coordinate. For distinct nonzero
$a,b$ the formulas just obtained are
\[
 f([x,v_b])=X_b f(v_b),\qquad X([x,y])=X_bY+Y_aX
 \quad(x\in C_a,\ y\in C_b).
\]
If $s\in S_a$, then $[s,L_b]\subset R_{a+b|a}$ by the plane ideal, and $[s,C_b]\subset S_{a+b}$.
Modulo $S_{a+b}$ the vector of $[s,v_b]$ kills $a,b$, and therefore has a common value off their
plane. Denote it by $T_{a,b}(s)(f(v_b))$. For independent $a,b,d$ take the function component of
Jacobi on $s,v_b,v_d$. The bracket involving $[s,[v_b,v_d]]$ has zero function. With functions
$Y,Z$ on the other two entries this gives
\[
 T_{a,b}(s)(Y)Z=T_{a,d}(s)(Z)Y.
\]
With $Y=Z=1$ the two maps have the same value at $1$. Taking $Z=1$ and then $Y=1$ identifies
both maps with multiplication by that common value $\theta_a(s)$, even if it is a zero divisor.
This also compares dependent choices of $b,d$ through an outside point.

If $x\in C_b$ and $a,b,d$ are independent, evaluate $[[s,x],v_d]$ at $b$ for $f(v_d)=1$. The
term $[s,[x,v_d]]$ gives $\theta_a(s)X_d$ since $b$ is outside the plane of $a,b+d$. In
$[x,[s,v_d]]$ the inner vector has value $\theta_a(s)$ at $b$, and the term proportional to
$X_b$ vanishes. This gives $\theta_a(s)X_{a+d}$. Consequently
\[
 \theta_{a+b}([s,x])=\theta_a(s)X_a .
\]
Since $X_a$ is arbitrary, taking $1$ in both directions identifies all images and the general
formula makes the common image an ideal $I\subset R$.

\minor{Exact kernel and the possible sizes}
Put $S_a^+=\ker\theta_a$. If $s$ belongs to it and $y=[s,v_b]$, then $y\in S_{a+b}$. Also
$[y,v_b]=(\ad v_b)^2s\in S_a$ by $Q$-stability. Thus $\theta_{a+b}(y)f(v_b)=0$. On the dense
open where $f(v_b)$ is a unit this forces $\theta_{a+b}(y)=0$. The identity is linear in $v_b$
and holds everywhere. Hence the $S_a^+$ give a proper ideal after adjoining $\sum_{a\in
U\setminus\{0\}}[S_a^+,L_a]$ as in the proof of Theorem~\ref{sectionthm}. Conversely $J_U$ meets
each plane in a proper ideal since every block survives, so its nonzero parts lie in every
corresponding radical and therefore in $S_a$. If $s\in J_U\cap L_a$, then $[s,v_b]\in J_U\cap
L_{a+b}\subset S_{a+b}$, so a function-one lift $v_b$ gives $\theta_a(s)=0$. This proves
\[
 J_U\cap L_a=S_a^+,\qquad M_3=3h+\dim_k I. \tag{B}
\]
No surjectivity onto a positive symbol has been assumed. The quotient preserves $F$, $X$ and the
plane products since its kernel is contained in every relevant radical. In particular the plane
ideals on the quotient are exactly the old plane ideals modulo their intersections with $J_U$.

For $m=2$ the ideal $I$ is zero by Section~\ref{boundary}. For $m=8$ the map
$S_a\to\operatorname{Hom}_k(V_b,V_{a+b})$ in Section~\ref{inc} has rank four. Its kernel
contains $S_a^+$ because $[S_a^+,L_b]\subset S_{a+b}\subset R_{a+b|d}$. Consequently the
external action factors through $\theta_a(S_a)$ and has rank four. Thus $\dim I\ge4=h$ and
$I=R$. In particular the action of $S_a$ detects its full surviving part, and $M_3=16$.

For $m=4$, work on the sum $V$ of the two blocks of the simple three-quotient at $b,a+b$. It is
a module for $\mathfrak a=L_a+I_a$, with $I_a=[L_a,L_a]$, and a subquotient of the corresponding
plane section. Put $J=J_{\langle a,b\rangle}$. Every homogeneous element of $J$ acts nilpotently
on that section. Indeed, for a nonzero label its square kills the surviving quotient blocks, and
for a neutral element the action itself does. The single-eigenvalue property on the original
blocks and nilpotence on the neutral block give the assertion. Graded Engel now gives a strict
flag on the plane section. Restricting the operators to $\mathfrak a\cap J$ therefore gives
nilpotent action on $V$ and all its $\mathfrak a$-subquotients. On each simple factor of $V$ the
ideal $\mathfrak a\cap J$ acts trivially because its common kernel is nonzero and $\mathfrak
a$-stable.

Here the nonzero degree-$b$ and degree-$(a+b)$ spaces of $V$ are the original blocks modulo
$J_U$ in those degrees. Thus no assertion that $J$ annihilates all of $V$ is required. In
$\mathfrak a/(\mathfrak a\cap J)$ the four-dimensional $a$-space has all its brackets in the
central line $k t_a$ of the plane model, where $t_a$ annihilates $a$ and takes value one at $b$.
A lift of $t_a$ given by a symplectic pair has sole eigenvalue one on $V$. Thus $t_a$ acts as
the identity on each simple factor by Schur. The four $a$-operators have scalar commutators
there, and their squares commute with the generators, so are scalar as well. The two-pair
divisibility argument of Section~\ref{inc} gives dimension divisible by four on each factor.
Summing their dimensions gives $4\mid 2M_3$. Therefore $I=0$ or $I=R$, and the only
multiplicities for $m>2$ are
\[
 (m,M_3)=(4,6),\quad (4,8),\quad (8,16).
\]

\section{Overlap of four directions}\label{overlap}

\minor{The parity obstruction}
For $r\ge4$ take independent $a,b_1,b_2,b_3$, abbreviate $E_i=E_{a|b_i}$, $B_i=B_{a,b_i}$,
$q_i=q_{a,b_i}$, and put $T_0=\bigcap E_i$, $l=\dim T_0$, $n'=h-l$. In $E_i$ with the inverse
symplectic form, $D_{ij}=E_i\cap E_j$ is Lagrangian. Indeed $B_i$ maps $R_{a|b_j}$ into that
intersection by isotropy for $B_i$ and gives the full dimension $h$. Choose $U_i$ complementary
to $T_0$ in $D_{jk}$, for $\{i,j,k\}=\{1,2,3\}$. Then
\[
 W=T_0\oplus U_1\oplus U_2\oplus U_3 .
\]
A dependence would put each $U_i$ component in $E_i$, hence in $T_0$.

Choose a basis $t_p$ of $T_0$. In $E_i$ the perpendicular of $T_0$ is $D_{ij}+D_{ik}$ by
dimension. Modulo $T_0$ the two complements are transverse Lagrangians. Their sum itself is
symplectic, and in its perpendicular complete the $t_p$ to a symplectic basis. Here the support
of a bivector is the image of its contraction map from $L_a$ to $L_a^*$. Inverting the block
matrix of the symplectic form in the indicated basis gives
\[
 B_i=G_i+\sum_{p=1}^{l}t_p\wedge v_{ip},
 \qquad G_i\in U_j\wedge U_k
\]
with invertible cross matrix. Two distinct lists $(v_{ip})_p,(v_{jp})_p$ are jointly independent
modulo $W$ since $E_i+E_j$ contains $W$ and has dimension $3h=\dim W+2l$.

Write the subscript $w$ for a binary sum with coefficients $w_i$. For $w=(1,1,0)$ the support of
$G_w$ consists of $U_3$ plus a graph between $U_1,U_2$ with both projections invertible. The
support of $B_w$ adds $T_0$ and the list $v_{1p}+v_{2p}$. Adding $E_3$ now gives $W$ together
with the lists $(v_{1p}+v_{2p})_p$ and $(v_{3p})_p$. Its dimension is again $3h$ by the pair
calculation for $b_1+b_2,b_3$. Since $\dim W=3h-2l$, the two lists are jointly independent
modulo $W$. So the list of their pairwise sums $(v_{1p}+v_{2p}+v_{3p})_p$ is independent there
as well. Consequently the $t_p\wedge v_{wp}$ part of each nonzero $B_w$ contributes rank $2l$ on
a support disjoint from that of $G_w$. Thus $\rk G_w=2h-2l=2n'$.

If $n'>0$ choose bases normalizing the first two cross matrices to identities. The matrix of
$G_w$ becomes
\[
 \begin{pmatrix}0&w_3 A&w_2 I\\ w_3 A^t&0&w_1 I\\ w_2 I&w_1 I&0\end{pmatrix}.
\]
At $(1,1,1)$ its nullspace consists of triples $(z,z,Az)$ with $(A+A^t)z=0$. Dimension $n'$
forces $A=A^t$. To show alternation one needs the quadratics, not just the polars. With $t_p=0$
the quadratic $q_i$ consists of its cross term, squares on the two $U$ lists and $\sum
c_{ip}v_{ip}^2$. It factors through the support since it vanishes on the radical. Setting the
$U$ lists to zero and the two lists $v_{ip},v_{jp}$ equal arbitrarily gives a radical vector for
the pair sum. These evaluations exist by joint independence modulo $W$. Since the quadratic for
the pair sum vanishes on its radical, the coefficients satisfy $c_{ip}=c_{jp}$. More precisely,
the chosen values kill the $G_i+G_j$ part and the $t_p\wedge(v_{ip}+v_{jp})$ part. Taking a
single common value $1$ and all remaining entries zero therefore gives $c_{ip}+c_{jp}=0$ for
that index.

For each $w\ne0$ prescribe the independent coordinates $t_p=v_{wp}=0$ and the values on the
three $U$ lists to be $(w_1z,w_2z,w_3Az)$. These annihilate $B_w$ by the displayed matrix. In
$q_w=0$ the $v$ terms cancel by their equal coefficients. Indeed their total is $\sum_p
c_{1p}(\sum_i w_i v_{ip})^2=0$. Individual $v_{ip}$ values need not be prescribed
simultaneously. Only their weighted sum is prescribed at each binary point. Summing over all
eight binary points, including zero with zero input, removes all square contributions since each
uses at most two bits. The cross terms contribute $w_1 w_2 w_3 z^tAz$ three times. Their sum
over the binary cube is therefore $z^tAz$, forcing $z^tAz=0$ for every $z$. Thus $A$ is
nonsingular alternating and $h-l$ is even.

\minor{The two endpoints}
For $l=h$ the intersection $E_{a|b}\cap E_{a|d}$ is unchanged when $d$ varies. Use the triple
intersection for independent quadruples and the complement change of Section~\ref{coeff}
otherwise. Swapping $b,d$ connects all choices. Its annihilator is the desired common $C_a$. In
rank three no comparison is needed.

For $l=0$, every $E_{a|p}$ lies in $E_{a|b}+E_{a|d}$ for fixed independent $a,b,d$. Outside
their span the two intersections inside $E_{a|p}$ are complementary, and inside use additivity.
Hence $S_a(U)=N_a$ for every $U$. For fixed $a,b$ take the three-spaces through them obtained by
two further independent directions. The two $C_b$ spaces span $L_b$ since their annihilators
intersect trivially. Using $[S_a,C_b]\subset S_{a+b}$ in both spaces gives mixed stability of
$N$, so $N=0$ and $M=3h$. Here $Q=T$. Indeed for $i\ne a$ the nilpotent part of an element of
$Q_i$ has image in $R_{a|i}$ and preserves each radical. It kills $R_{a|j}$ whenever $j$ is
independent of $i$ modulo $a$ by the zero pair intersection. Three independent such indices
modulo $a$ can be chosen avoiding the class of $i$. Their radicals span $L_a$ since the
annihilator of their sum is a triple intersection of dimension $l=0$. For $i=a$ all plane images
are zero. Hence the nilpotent part kills the generators. Since $m=8$ requires $M\ge16$, this
endpoint gives only $m=4,M=6$. For $h=1$ parity had already forced $l=h$.

\minor{An intersection of operator spaces}
For $m=8$ suppose $l<4$. Use the external $P_i$ of Section~\ref{inc} for fixed $d$. All coset
indices below are nonzero modulo $d$. Put $B_s'=R_{s|d}+R_{s+d|d}$ and for $s=i+j$ let $\mathcal
Y_{ij}$ be its space of actions $P_i\to P_j$. With $Y_0$ any invertible action, $\mathcal
A_{ij}=Y_0^{-1}\mathcal Y_{ij}$ is the full sixteen-dimensional commuting algebra above.
Changing $Y_0$ multiplies by a unit of that algebra since matrix inverses belong to it by
Cayley--Hamilton. Write $\mathcal C_x(Y)=X_j(x)Y+YX_i(x)$ for $x\in L_d$. These maps preserve
$\mathcal Y_{ij}$ and their squares on it equal $(q_{d,j}(x)+q_{d,i}(x))I=q_{d,s}(x)I$. As this
last quadratic has polar rank eight, the four-pair divisibility test makes the action
irreducible on the sixteen-dimensional space $\mathcal Y_{ij}$. Moreover
\[
 X_i(L_d)\cap\mathcal A_{ij}=X_i(R_{d|j}).
\]
For $x\in R_{d|j}$ one has $X_j(x)=0$, hence $X_i(x)=Y_0^{-1}\mathcal C_x(Y_0)$. This proves the
inclusion from the right. An operator on the left commutes with the right side. By the
commutator polar its class in $L_d/R_{d|i}$ is perpendicular to the image of $R_{d|j}$, a
Lagrangian. This proves equality.

\minor{Comparing two kernels}
Take $d,s,i,k$ independent, $j=i+s,p=k+s$. The maps of $B_s'$ onto $\mathcal Y_{ij}$ and
$\mathcal Y_{kp}$ have kernels of equal dimension. Both maps intertwine the bracket by $x\in
L_d$ with $Y\mapsto X_j(x)Y+YX_i(x)$ and its counterpart for $k,p$, by Jacobi. Thus if the two
kernels differ, the second kernel has nonzero invariant image in the first space of operators,
necessarily the whole space by irreducibility. For any $Y$ in the first image choose such a lift
$y$. Its reverse action at $P_p$ is also zero by adjunction. Take $u\in B_{j+k}'$ giving an
invertible $Y':P_j\to P_k$. Then $[u,y]\in B_{i+k}'$ acts on $P_i$ as $Y'Y$, since the other
order passes through $P_p$. Thus $Y'\mathcal Y_{ij}=\mathcal Y_{ik}$ by dimension. Normalize by
$Y'Y_0$ to get $\mathcal A_{ij}=\mathcal A_{ik}$. This equality compares subalgebras of the
\emph{same} $\End_k P_i$. It requires no identification of independent choices of coordinates on
$P_j$ and $P_k$. The preceding identity gives equal images of $R_{d|j},R_{d|k}$ modulo
$R_{d|i}$. In detail, $\ker X_i=R_{d|i}$, so $R_{d|j}+R_{d|i}=R_{d|k}+R_{d|i}$. Taking
annihilators forces
$E_{d|i}\cap E_{d|j}=E_{d|i}\cap E_{d|k}$ of dimension four, contradicting $l<4$.

For $U=\langle d,s,i\rangle$, the kernel of the first action on $L_s\cap B_s'$ is exactly
$J_U\cap L_s$. Indeed, for $y\in J_U\cap L_s$, bracketing with either $L_i$ or $L_{i+d}$ gives
elements in the appropriate nonzero part of $J_U$, hence in the corresponding radical indexed by
$d$. Conversely for $y$ in the kernel, bracket with a vector at $i$ in $C_i$ of coordinate one
at $d$. The coefficient at $d$ of the result is the coordinate of $y$ at $i$, which must vanish.
Thus $y\in S_s$. Bracket next with a function-one lift at $i$. Evaluation at $d$ gives
$\theta_s(y)=0$. Apply (B). The kernel comparison proves independence of $U$ through $s,d$,
since any two different three-spaces through the plane arise from such an independent quadruple.
Any two choices of $d$ occur with $s$ in a common three-space, proving independence through $s$
alone. This compares actual kernels inside $L_s$. Abstract isomorphisms between section
quotients would not suffice. The resulting spaces are mixed stable by taking a section through
any two labels. Simplicity forces them to vanish. Hence $M=M_3=16$.

We have proved the dichotomy needed for descent. In particular at $m=4,M_3=8$ a common quotient
exists even when $M=8$.

\section{Descent of modules and symbols}\label{symbols}

\minor{The module before freeness}
Assume the function kernels $C_a$ are common. By Section~\ref{coeff} form their mixed centroid
once on $\Gamma$. Its restrictions are the local ones, since one common choice of units
restricts to every three-space. Thus no comparison of arbitrary local coordinates is required.
Put $T_R=R\otimes_k T$, write $D_a$ for the image of $C_a\to T_R$ by $x\mapsto X$, and put
$D=\sum D_a$. The kernel on $C_a$ is $N_a$. On each independent triple $a,b,d$ we can specify
$X_b,X_d$ freely by the local isomorphism. For $x\in C_a,y\in C_b,v\in L_b,w\in L_a$ and $a\ne b$,
\[
 f([x,v])=X_b f(v),\qquad X([x,y])=X_bY+Y_aX,\qquad
 b(\pi[x,w])=\tau(X_b f(w)).
\]
The middle identity holds at every coordinate by restriction to a three-space.

If $X\in D_a$ and $X_b=0$, varying $Y_a$ in the middle identity gives $RX\subset D_{a+b}$.
Repeat there with $a,b$ to get $RX\subset D_a\cap D_b$. Hence $D_a\cap\ker b=D_a\cap D_b$ is a
submodule. For independent $a,b,d$ one has
\[
 D_a=(D_a\cap D_b)+(D_a\cap D_d),
\]
by choosing the $b,d$ values separately. Thus all are submodules. The same identity gives
$D_d\subset D_a+D_b$, then $D_{a+b}\subset D_a+D_d$ with $d$ outside the plane. Consequently
$D=D_a+D_b$ and $D_a=D\cap\ker a$ by testing the $D_b$ summand. Evaluation on an independent
triple is split surjective since one can first set the first coordinate and then adjust the
other two in its kernel. In particular
\[
 \operatorname{codim}_{L_a}N_a=\dim_k D,\qquad
 3h\le\dim_k D\le rh,\qquad \tau(D)\subset\pi H .
\]
Indeed $L_a/C_a$ has dimension $h$ and $C_a/N_a$ has dimension $\dim_k D_a=\dim_k D-h$ by
surjectivity of evaluation at $a$. For the last inclusion apply $\tau$ coefficientwise, use
$f(w)=1$ and vary $a$. No $R$-basis of $D$ has been used.

\minor{The filtered symbols}
We use the positive recursion of the filtration associated with a pair of subspaces, as in
Weisfeiler \cite{wei} and \cite[\S2.4]{survey}, with the whole algebra in degree $-1$ of the
filtration. The standard theory often starts from a maximal subalgebra and an irreducible first
quotient. Only the recursion is used here. The assertions about the resulting symbols are proved
from the products.

Set $G_{-1}=L$, $G_0=H+\sum C_a$, $G_{i+1}=\{x\in G_i:[x,L]\subset G_i\}$ for $i\ge0$. Write
$\mathfrak g_i=G_i/G_{i+1}$. On $F_a$ each $Q_i$ acts by its eigenvalue because for $i\ne a$ the
difference maps into $R_{a|i}$ and for $i=a$ it has zero plane images. Thus
\[
 G_1=(H\cap Q_{\rm n})+\sum N_a,\quad
 \mathfrak g_{-1}=\bigoplus_{a\ne0}z_a R,\qquad
 \mathfrak g_0=\pi H+\sum_{a\ne0}z_aD_a .
\]
Here $z_a z_b=z_{a+b}$. To see the kernel statement for $G_1$, test the action of $x\in C_a$ on
a function-one lift at each $b\ne0,a$. The resulting values $X_b$ all vanish exactly for $x\in
N_a$. At zero the tests give the diagonal evaluations of $\pi H$, which separate $\pi H$. The
vector formula and $Q$-stability of the radicals make $G_0$ a subalgebra. Inductively $G_i$ are
graded and $Q$-stable by Jacobi. For $i,j\ge0$ prove $[G_i,G_j]\subset G_{i+j}$ by induction on
their sum. For positive sum first lower one positive index for containment in the preceding
term, then bracket with $L$ and use the two smaller sums, using $[L,G_j]\subset G_{j-1}$ at the
boundary. The stable term is an ideal of $L$ contained in the proper subalgebra $G_0$, hence
zero by simplicity.

For $x\in(\mathfrak g_{p-1})_a$, $p\ge1$, let $P_x(b_1,\ldots,b_p)$ be the coefficient of the
iterated graded bracket with $z_{b_i}1$, in that order. Set it zero for a zero input label or
zero final label. In the associated graded algebra the negative layer is abelian, with
$\mathfrak g_{-2}=0$, so by Jacobi the tests are symmetric. The last step is a vector action or
a diagonal scalar, binary additive in its test label, including when the output is zero since
the vector kills its own label. For input $z_{b_i}u_i$ this step multiplies by $u_i$. By
symmetry the general coefficient is $P_x\prod u_i$. Repeated test labels can be moved to the
end. After the first $p-2$ tests the remaining class is represented by an element $z\in G_1$.
For a single homogeneous lift $u$ of $z_b1$, the two brackets give $[[z,u],u]=(\ad u)^2z\in G_1$
by $Q$-stability. This uses the square in the original envelope. The negative symbol is zero.
Thus $P_x$ is alternating. Substituting $b_p=a+\sum_{i<p}b_i$ yields $i_a P_x=0$. Binary
multilinearity gives a unique element of $R\otimes_k\Lambda^p T$ by evaluation on a binary
basis. If its coefficients vanish, the bracket with every negative input has zero symbol by the
product rule above. Inducting on $p$ then gives a zero class, since $[G_{p-1},G_0]\subset
G_{p-1}$ and the remaining tests range over $L/G_0$.

After $p-1$ contractions for $p\ge2$, the remaining vector lies in $D$. The sole issue is a zero
intermediate label. In that case $a=\sum_{i<p} b_i$ and the contraction itself is zero by
alternation and $i_aP_x=0$. This avoids assuming $\pi H\subset D$.

\minor{The bracket of the symbols}
The target is
\[
 \left(\bigoplus_a z_a\ker(i_a:R\otimes\Lambda T\to R\otimes\Lambda T)\right)/z_0R,\quad
 [z_aP,z_bY]=z_{a+b}\big((i_bP)Y+P(i_aY)\big).
\]
The formula on the ambient tensor algebra is a biderivation. Alternation follows on homogeneous
elements and by symmetry. Jacobi is a triderivation, zero on generators $z_a$, constant vectors
and $R$ by direct contraction. For $i_aP=i_bY=0$, applying $i_{a+b}$ to the coefficient of the
bracket gives two copies of $(i_bP)(i_aY)$ and no other terms, since contractions commute in
this characteristic and square to zero. Thus the indicated kernels are closed. The removed
constants are central. The symbol map preserves brackets with the negative layer by definition.
In detail, bracketing with $z_bu$ contracts a symbol by $i_b$ and multiplies it by $u$. For a
vector of label $b$ the missing function at zero is harmless because $i_bP=0$. For higher
degrees the neutral output is retained. Induct on the sum of nonnegative layers using Jacobi
with every unit function. A nonnegative target element killed by all these brackets is zero,
since for vectors the only discarded contraction is already zero. This proves the graded
embedding and hence
\[
 M\le h\,2^{r-1},\qquad \dim H\le h(2^r-1).
\]
Indeed $\ker i_a$ for nonzero $a$ is the exterior algebra of $\ker(a:T\to k)$ with coefficients
in $R$. At zero the omitted constants have dimension $h$. Both bounds follow by summing the
dimensions of the finite associated graded spaces.

For $M_3=3h$ all the $S_a(U)$ are section-ideal parts by (B). Intersecting over $U$ through
$a,b$ gives $[N_a,L_b]\subset N_{a+b}$ since each third direction is covered. Thus $N_a=0$ by
simplicity. This last argument also works without a common function quotient.

\section{Vector fields with scalar coefficients}\label{rowfive}

Write $k[\Gamma]$ with basis $z_a$, $z_a z_b=z_{a+b}$, and identify $T$ with the diagonal
derivations $X(z_b)=X_bz_b$. For $D\subset T$ write $D_a=D\cap\ker a$.
\begin{prop}\label{rowfivefields}
Row 5 consists precisely of
\[
 L(D,v)=\bigoplus_{a\in\Gamma}z_a P_a,\qquad
 P_a=\{X\in T:X+X_a v\in D\},\qquad P_0=D,
\]
where $3\le\dim D=M\le r$, distinct nonzero labels restrict independently to $D$, and $v\in T$.
Use the commutator of derivations of $k[\Gamma]$,
\begin{equation}\label{rowfivebracket}
 [z_aX,z_bY]=z_{a+b}(X_bY+Y_aX).
\end{equation}
\end{prop}
\begin{proof}
Start at a general marking with $M>m=2$. We use $Q=T$, $N_a=0$ and the common coefficient
argument with $R=k$. Recall exactly what the first two coordinates give. The common hyperplane
$C_a=\ker f_a$ identifies with $D_a$ via its vector coordinate. Write $x_a(X)$ for its point of
coordinate $X$. For $c=a+b$ with $a,b$ nonzero and distinct, the formulas are
\begin{align*}
 [x_a(X),w]&=f_a(w)X\quad(w\in L_a),&
 q_{a,b}(x_a(X))&=X_b^2,\\
 [x_a(X),x_b(Y)]&=x_c(X_bY+Y_aX),&
 f_c([x_a(X),y])&=X_b f_b(y).
\end{align*}
Here $D=\sum_a D_a$ equals $H$ because the first identity gives all self-brackets by alternation
and codimension one. Also $\dim D=M$, every independent triple restricts independently to $D$,
and $R_{a|b}=x_a(D_a\cap D_b)$.

\smallskip
\emph{Scalar action on the intersection.}
For $f_b(y)=1$ and $X\in D_a\cap D_b$, the plane ideal gives
\[
 [x_a(X),y]=x_c(AX),\qquad A\in\End(D_a\cap D_b).
\]
We show that $A$ is scalar. This is immediate if $M=3$. Otherwise make a formal switch in
direction $y$ with parameter $t$, varying the idempotent dual to $b$ in a basis starting with
$a,b$. For $w\in L_a$ its new projection is
\[
 w_t=w+t[y,w]+t^2 q_{b,a}(y) w+O(t^3)
\]
because $Q=T$. The new hyperplane pulls back to a hyperplane over $k[[t]]$ reducing to $C_a$. To
see why there is no inseparable choice of a functional here, one can work directly with the
moving brackets. Indeed the centralizer in the envelope still has dimension $r$ by the weight
projections, hence is the moving torus. Expressing the equal-label brackets in the moving torus
basis uses a unit minor. Their coordinates give the moving polars, since the semisimple-part
projection on the torus is the identity. The expressions are therefore integral already over
$k[[t]]$. The two polar row spaces for $b$ and any third independent label have ranks two and
sum of rank three at both the closed and generic points. Their intersection line therefore
extends by unit minors and cuts out the claimed hyperplane.

Take $f_a(u)=1$. For $x=x_a(X)$ in $C_a$ the moving hyperplane consists of
$x_t+g_t(X)u_t$, with $g_t=t g_1+t^2g_2+\cdots$ linear in $X$. Bracket this element with the one
for $z=x_a(Z)$. The bracket is identically zero. Indeed the generic point of the switch stays in
the open set used for the preceding reductions. There the self-bracket of the hyperplane
vanishes because all the polars vanish on it, and a neutral element is determined by its
diagonal evaluations since $Q=T$. The identity thus holds over the fraction field and hence
coefficientwise over $k[[t]]$. Its coefficient of $t$ is $g_1(X)Z+g_1(Z)X$ by Jacobi, giving
$g_1=0$. In degree two the two pure projection terms are both $q_{b,a}(y)[x,z]=0$, and the terms
involving $g_1$ have vanished. The coefficient of $t^2$ gives
\[
 [[y,x],[y,z]]=g_2(X)Z+g_2(Z)X.
\]
For $X,Z\in D_a\cap D_b$ the left side vanishes. This intersection has dimension at least two,
so $g_2$ vanishes on it. Keep $X$ there and choose $Z\in D_a$ with $Z_b=1$. The left side is now
$AX$ as $f_c([y,z])=1$ and $[y,x]=x_c(AX)$. Thus $A=g_2(Z)I$ on the whole intersection. On $C_b$
scalar action follows directly from the hyperplane product. We thus have a linear scalar
$p_b(y)_a$ for all $y\in L_b$.

\smallskip
\emph{Recovering an additive vector.}
Applying $y$ twice on this nonzero intersection gives
\[
 p_b(y)_a p_b(y)_c=q_{b,a}(y).
\]
Polarize with $x_b(Y)$ for $Y_a=1$. Both factors take value one there, so
$p_b(y)_a+p_b(y)_c=f_b(y)$. Put $p_b(y)_b=f_b(y)$ and $p_b(y)_0=0$. For independent $a,b,s$
choose $X\in D_a\cap D_b$, $Z\in D_s\cap D_b$ with $X_s=Z_a=1$. Their product has vector
$X+Z\ne0$ in $D_{a+s}\cap D_b$. Acting by $y$ and using Jacobi gives
\[
 p_b(y)_{a+s}(X+Z)=(p_b(y)_a+p_b(y)_s)(X+Z),
\]
since translating the labels by $b$ does not change the evaluations of $X,Z$. These two
identities cover all cases of binary additivity. Indeed for a pair of distinct nonzero labels
dependent together with $b$, either one label is $b$ or their sum is $b$. Thus $p_b:L_b\to T$ is
linear and injective, as it restricts to the vector coordinate on $C_b$ and evaluation at $b$
gives $f_b$.

\smallskip
\emph{The two possible errors.}
Use $P_a=p_a(L_a)$ and write $z_aX$ for an element in these coordinates. For $X\in D_a$ and
$Y\in P_b$ the mixed bracket has coefficient
\begin{equation}\label{rowfiveerror}
 X_bY+Y_aX+X_bY_b W_{a,b}\qquad (W_{a,b}\in T).
\end{equation}
Indeed the error vanishes for $X_b=0$ by the intersection computation and for $Y_b=0$ by the
hyperplane product. The function identity gives $W_{a,b}(c)=0$. Take $X_b=Y_b=1$. By
multiplicativity of the plane norms and the formula for $q_{b,a}$,
\[
 (Y_a+W_{a,b}(a))(1+Y_a+W_{a,b}(a))=Y_a(1+Y_a).
\]
Thus $W_{a,b}(a)=W_{a,b}(b)\in\mathbb F_2$. This value is constant on ordered distinct pairs at
a general marking. Indeed for $R=k$ the unit in every coefficient line is uniquely fixed by
residue one. All subsequent maps are intrinsic to the labelled products and obtained by linear
operations and unique square roots. The two possible values are constructible, so generic
symmetry applies. Denote the common value by $\kappa$.

For independent $a,b,s$ choose $X\in D_a$ with $X_s=0$, $X_b=1$, $Y\in D_b$ with $Y_s=1$, and
$Z\in P_s$ with $Z_s=1$. Subtract the vector field Jacobi identity from the actual one. In the
term starting with $[z_aX,z_bY]$ the intermediate coefficient $Y+Y_aX$ takes value one at $s$.
In the term starting with $[z_bY,z_sZ]$ the inner error is $W_{b,s}$ and the full intermediate
coefficient takes value one at $b+s$. The third term has no error since its inner coefficient is
$Z_a X\in D_{a+s}$. Hence
\[
 W_{a+b,s}=W_{b,s}+W_{b,s}(a)X+W_{a,b+s}.
\]
Evaluation at $s$ cancels two copies of $\kappa$, leaving $W_{a,b+s}(s)=0$. For fixed distinct
nonzero $a,t$ put $b=t+s$. The labels $s$ outside $\langle a,t\rangle$ span $\Gamma$, so $W_{a,t}=0$.

For unrestricted $X\in P_a,Y\in P_b$ the only remaining error in \eqref{rowfivebracket} has the
form $X_aY_b Z_{a,b}$. Start with $X\in D_a$ satisfying $X_b=1$ and apply $z_bY$ twice with
$Y_b=1$. The first step has no error and its coefficient $Y+Y_a X$ takes value one at $c$. The
second step contributes $Z_{c,b}$. Both squares act by $Y_a(Y_a+1)$, the actual one by $Q=T$ and
the intersection identity, the vector field one by direct calculation. Indeed, with $U=Y+Y_aX$,
one has $U_b=Y_c=1+Y_a$ and $U_bY+Y_cU=Y_a(Y_a+1)X$. Thus $Z_{c,b}=0$ for every pair.
Equal-label brackets already agree by alternation and the hyperplane identity.

Finally $Y+Y_aX$ from the first step belongs to $P_c$ and represents the same class as $Y$
modulo $D$. This compares any two distinct labels $b,c$ by taking $a=b+c$. Evaluation-one
elements at any one label differ by a vector of its hyperplane $D_b$, so all such elements give
a single coset $v+D$. To check equality with the stated parameter space, choose $V_a\in P_a$
with $(V_a)_a=1$. If $X+X_a v\in D$, then $X+X_a V_a\in D_a$, proving $X\in P_a$. The reverse
inclusion follows from the same decomposition.

\smallskip
\emph{Converse.}
For the stated data the coefficient $Z=X_bY+Y_aX$ satisfies $Z_{a+b}=X_bY_b+Y_aX_a$, hence
$Z+Z_{a+b}v\in D$. This proves closure including the neutral label. For $a\ne0$ add an element
of $D$ to $v$ to obtain evaluation one at $a$, giving $\dim P_a=M$. Equal-label brackets span
$D_a$, and these span $D$. On $k[\Gamma]$ the square of $z_a X$ is diagonal with value
$X_b^2+X_a X_b$ at $b$. A general $X\in D_a$ is nonzero on every label outside $\{0,a\}$ by pair
separation. The coefficient $X_a$ vanishes for this choice, so the square acts at $b$ by
$X_b^2$. These squares give all exchanges, distinguish every two labels by taking $a$ different
from their sum, and split ideals by interpolation. Every nonzero block vector brackets with its
own block to give a nonzero element of $D_a$. A nonzero element of $D$ acts invertibly on some
nonzero block. Hence every nonzero ideal contains a whole block, then all by exchange and
generation. All homogeneous squares on $k[\Gamma]$ belong to $T$. The action of $L+T$ on $L$ is
faithful, since commuting with $D$ eliminates every nonzero component and commuting with all
blocks kills the diagonal. The squares and Moore interpolation give envelope $L+T$ and absolute
rank $r$ by the self-centralizing torus argument.

At the displayed marking the polar on each plane has rank two, by the formula for the square and
pair separation. At a general nearby marking, the action on $k[\Gamma]$ still has
one-dimensional weight spaces with nonzero augmentation, by constant projector ranks and
openness. Indeed by the faithful identification with $L+T$ each marking of the adjoint envelope
acts by commuting idempotent derivations on $k[\Gamma]$. At the given marking the weight lines
there are $kz_a$, all of augmentation one after choosing the indicated generators. Normalize the
nearby eigenvectors $Z_a$ to augmentation one. The derivation rule and multiplicativity of
augmentation imply $Z_a Z_b=Z_{a+b}$. Each weight-$a$ derivation $u$ has the form $Z_a X$ with
$X$ diagonal in this basis, since $Z_a u$ is a degree-zero derivation and $Z_a^2=1$. The same
square formula bounds the polar rank by two. The original rank and all exchanges persist as
lower bounds on an open set, proving that the generic row is 5.
\end{proof}

\minor{Full directions}
When $D=T$, all $P_a=T$ and the parameter $v$ disappears. With the variables from
Section~\ref{rowfour}, the $\delta_i=(1+x_i)\partial_{x_i}$ are a free basis of the derivations
over the truncated polynomial ring. Indeed the values of a derivation on the $x_i$ are
arbitrary, as each relation $x_i^2=0$ has derivative zero. Each $1+x_i$ is a unit. Hence the
span of the $z_a\delta_i$ is exactly the height-one Jacobson--Witt algebra $W(r;\mathbf1)$. For
the derivation and generalized Witt constructions see \cite{jac,ree} and
\cite[\S\S1.7--1.8]{bglss}. For a proper direction subspace the condition on $P_a$ is essential
in the preceding proof.

\section{Vector fields over the dual numbers}\label{six}

\minor{The plane kernel detects a derivation}
Assume $m=4,M_3=6$ and write $R=k[t]/(t^2)$, $\partial=\tau$, $\partial t=1$. We have just
proved $N_a=0$. Without common quotients we already know $Q=T$. Otherwise $q\in Q_{\rm n}$ takes
$L_a$ into $C_a$ by the scalar action on $F_a$. For $x\in C_a$ and $w\in L_a$ we have
$B_{a,b}(qx,w)=B_{a,b}(x,qw)=0$ by isotropy of the common $C_a$. Thus $qx\in N_a=0$. For
independent $a,b,d$ and $v\in L_a$ take $y\in C_b$ with $Y_a=0,Y_d=1$. Then $[y,v]\in C_{a+b}$, so
$0=q[y,v]=[y,qv]$. Here $qy=0$. At $d$ the vector formula gives $X(qv)_b=0$. Vary $b$ to get
$qv=0$. Thus $Q=T$ in both cases.

Work in a simple three-quotient on $U$. The neutral space is precisely
$T_U=\operatorname{Hom}_{\mathbb F_2}(U,k)$. Indeed all its actions are diagonal, and the
pairings $\tau(X_i f)$ span every hyperplane annihilating a given label as $X$ varies there.
Faithfulness follows from simplicity. Here $S_a=0$. For $a,b,d$ independent and $c=a+b$,
identify $R_{a|b},R_{c|b}$ with $R$ by evaluation at $d$, independent of the outside point. A
vector $y\in L_b$ with function $g$ acts in the two directions by $A,A'$. Then
\[
 A'A=q_{b,a}(y)I,\qquad A'M_u+M_u A=\tau(gu)I
\]
where $M_u$ denotes multiplication. The second formula polarizes with a vector of coordinate $u$
at $a$, whose two actions both equal $M_u$. Taking $u=1,t$ in turn gives
\[
 A'=A+(\partial g)I,\qquad AM_t+M_tA=\tau(gt)I+(\partial g)M_t=M_g .
\] As $[g\partial,M_t]=M_g$ in characteristic two, $A+g\partial$ commutes with $M_t$. The
commutant of $M_t$ consists of multiplications since $1$ is cyclic. Consequently
\[
 A=M_{Y_a}+g\partial,\qquad Y_{a+b}=Y_a+\partial g .
\]
Define $Y_b=\partial g,Y_0=0$. To see additivity take $x,z$ in $R_{a|b},R_{d|b}$ respectively
with $X_d=Z_a=1$. Their product in $R_{a+d|b}$ has coordinate one at $a$. In
$[y,[x,z]]=[[y,x],z]+[x,[y,z]]$ evaluation at $a$ gives $Y_{a+d}=Y_a+Y_d$ since the coefficient
derivatives kill $1$. Explicitly $X+Z$ has value one at $a$, $[y,x]$ has value $Y_a$ at $d$ and
zero at $a$, and $[y,z]$ has value $Y_d$ at $a$. The vector product therefore gives the two
asserted summands. This covers all pairs together with the line relation. Expansion of $A'A$ yields
\[
 q_{b,a}(y)=Y_a^2+(\partial g)Y_a+g\partial Y_a\in k.
\]
Indeed $(M_{Y_a}+g\partial)^2=M_{Y_a^2+g\partial Y_a}+g(\partial g)\partial$, and adding
$(\partial g)A$ cancels the derivative term. The map $y\mapsto(Y,g)$ agrees with the old vector
coordinate on $C_b$, hence identifies $L_b$ with all such pairs by dimension.

\minor{No undetected mixed correction}
On $k[U]\otimes R$ let $z_a(X+f\partial)$ have $X_a=\partial f$, with $X$ acting diagonally on
group monomials and killing $R$. Omitting the label, the commutator is
\begin{equation}\label{fields}
 (X_bY+Y_aX+f\partial Y+g\partial X,\quad X_b g+Y_a f+f\partial g+g\partial f).
\end{equation}
At $a+b$ the vector evaluates to $\partial(X_bg+Y_af)$ since the two $X_bY_a$ terms cancel. The
extra function terms sum to $\partial(fg)$, a scalar. For equal labels the vector is
$\partial(fY+gX)$ and the function is zero. For $D=z_a(X+f\partial)$, evaluation on $t$ and each
$z_i$ gives
\[
 D^2t=X_a f+f\partial f=0,\qquad
 D^2z_i=(X_i^2+(\partial f)X_i+f\partial X_i)z_i .
\]
In the latter coefficient the two contributions to the coefficient of $t$ agree and cancel. Thus
the square is diagonal over $k$, with the eigenvalues just computed on the plane kernels.

For $x\in C_a$ the difference from \eqref{fields} has zero function and depends only on $X_b,g$,
by the action on $R_{a|b}$ and the old vector formula. Write it $W_{a,b}(X_b,g)$. It kills
$a+b$. For $z\in R_{b|a}$, the diagonal $[y,z]$ kills $L_a$. Thus $[[x,y],z]=[y,[x,z]]$. On the
right $[x,z]$ lies in $R_{a+b|b}$ and both operations are known. On the left the final operation
with $z$ is known too. Subtract the field identity to see that $W$ kills $R_{b|a}$. For $Z$ in
that radical the ordinary vector product is $W_bZ+Z_{a+b}W=W_bZ$. Choosing the outside value of
$Z$ equal to one forces $W_b=0$. It therefore vanishes on the entire plane.

For independent $a,b,d$ take $x\in C_a,y\in C_b,z\in L_d$ with $X_b=u,X_d=0,Y_d=1,f(z)=g$.
Compare $[[x,y],z]=[x,[y,z]]+[y,[x,z]]$ with the field identity. The left discrepancy is
$W_{a+b,d}(u,g)$. The last term is exact as $X_d=0$. The other discrepancy is
\[
 W_{a,b+d}(u,g)+uW_{b,d}(1,g)+W_{b,d}(1,g)_a X .
\]
Evaluation at $d$ leaves only $W_{a,b+d}(u,g)_d=0$. This outside coordinate and the plane
determine the vector, so all these corrections vanish. The remaining discrepancy factors through
both functions. For $y$ of unit function $g$ take $x\in C_a$ with $X_b=u$. Then $[x,y]$ has
function $ug$ and is exact. Applying $y$ again agrees by the square formula. As $ug$ ranges over
all of $R$, the discrepancy vanishes for every second function, then for all first functions by
density. For equal labels the two diagonal actions on every other nonzero block agree by Jacobi,
since all products used there are mixed. On their own block both actions vanish, the first by
the plane model and diagonality of the neutral space, the second by
$\partial(fY_a+gX_a)=\partial^2(fg)=0$. This proves the local field model.

\minor{Recovering constant directions}
Assume common quotients. Write $E=\eps D$ and $D_{ab}=D_a\cap D_b$. Now $C_a=D_a$. For $y\in
L_b$ the action on the plane kernel from $a$ to $a+b$ identifies with an endomorphism of
$D_{ab}$. At every outside $d$ it has the form
\[
 (A_{b,a}(y)X)_d=p^d_{b,a}(y)X_d+g\partial X_d
\]
by projection to the three-quotient using the same coefficient bases. The map to the simple
quotient identifies the old $C_a/S_a$ with the vector coordinates there, by (B) and $M_3=3h$. In
particular $D_{ab}$ maps to the full kernel coordinate at $d$. Here $p^d_{b,a}(y)$ depends a
priori on the three-space, but all the evaluations of $X$ use the same coefficient coordinates
by Proposition~\ref{centroidrestriction}. For $tW\in D_{ab}$ with $W\in T$, take $g=1$. Its
image has residue $W$ at every outside coordinate, and both sides vanish at $a,b$. Thus $W\in
E$. More generally, for $tW\in D$ choose $Z\in D$ with residue agreeing with $W$ at $a,b$ by the
split evaluation in Section~\ref{symbols}. Apply the preceding observation to $tW+tZ\in D_{ab}$
to get $W+\eps Z\in E$. Hence $W\in E$ and $tW\in tD$, proving $D\cap tT=tD$. Lifts of a basis
of $E$ freely generate by reduction, then multiplication by $t$. Hence $M=\dim_k D=2\dim E$.

If $\dim E\ge4$, compare $d,e,d+e$ for which $d,e$ restrict independently to $E\cap\ker
a\cap\ker b$. Both values $X_d,X_e$ may be prescribed since an invertible residue minor lifts.
Additivity then forces $p^d=p^e=p^{d+e}$. Proportional restrictions are each nonzero by triple
separation and can be joined through a third independent restriction since binary evaluations
span the dual. This avoids assuming four-point generality. In detail the derivative terms in the
equality at $d+e$ cancel, leaving
\[
 (p^d+p^{d+e})X_d+(p^e+p^{d+e})X_e=0
\]
for arbitrary $X_d,X_e$, with the indices $b,a,y$ suppressed. Taking $g=1$ and subtracting the
common multiple of $X$ gives $\partial D_{ab}\subset D$. These intersections span $D$ by
Section~\ref{symbols}. Thus for $X=X^0+t X^1\in D$ both $X^1=\partial X$ and $X^0=X+t\partial X$
lie in $D$. This gives $D=R\otimes E$. If $\dim E=3$ then $M=6=M_3$. In that case
Section~\ref{gluing} applies directly using the local fields, with no assumption of a constant
lift of $E$. If the equality $D=R\otimes E$ is known separately in that dimension, evaluating
the action on a constant generator of $D_{ab}$ also gives a common multiplier since this
generator is nonzero off the plane.

\minor{The global field and the converse}
With constant directions the common multiplier defines $Y_a$ and $Y_b=\partial g$ as above.
Every additive relation for $Y$ is read on a three-space containing $b$ and the two test labels.
For the commutator of labels $a,b$, each test coordinate belongs to a three-space together with
$a,b$. The values of $Y$ there agree with the local ones by construction of the common
multiplier, proving \eqref{fields} in every coordinate. This also recovers the neutral brackets
globally. Namely at a test label $d\ne0,a$, the class of $[L_a,L_a]$ in any three-quotient
containing $a,d$ acts by the original diagonal value at $d$ since the $d$-block survives. At
$d=a$ both values are zero. The class of $Y$ modulo $D$ depends only on $g$, say $\psi_b(g)$.
Bracket with a vector in $D_a$ of $X_b=u$. Then
$\psi_{a+b}(ug)=u\psi_b(g)$ by derivative stability. Taking $u=1$ identifies the maps and
arbitrary $u$ gives $R$-linearity. Lifting their common value at $1$ to $v\in T_R$ gives precisely
\[
 E+\bigoplus_{a\ne0} z_a\{X+f\partial:X+fv\in R\otimes E,\ X_a=\partial f\}.
\]
Each fibre is a translate of $D_a$. Equal-label products lie in $E$ by cancellation of
$fgv+gfv$, and they span $E$ by $\tau(D)\subset\pi H$.

Conversely take $E$ separating all binary triples and any $v$. Closure follows from
\eqref{fields}. Modulo $D$ substitute $X\equiv fv$, $Y\equiv gv$. The vector of the product becomes
\[
 (X_bg+Y_af+f\partial g+g\partial f)v+(fg+gf)\partial v .
\]
The last term vanishes. For equal labels the vector is constant and lies in $D\cap T=E$, since
the function is zero. Each fibre exists by evaluation onto $R$. The squares are diagonal. Choose
a constant $X\in E_a=E\cap\ker a$ nonzero on every binary label outside $\{0,a\}$ by separation.
The square of $z_a X$ acts with values $X_b^2$. Their only binary kernel is $\{0,a\}$, so
successive squares span all toral functionals vanishing on $a$ by Proposition~\ref{moore}.
Varying $a$ gives $T$. The envelope is $L+T$ since the remaining homogeneous squares and those
of $T$ stay there. This action by adjoints is faithful since a centralizing derivation in $L+T$
first centralizes $E$ and then kills each root block. Every ideal splits by labels. If $f\ne0$,
choose $g=0$ and $Y=uY^0$ with $0\ne Y^0\in E_a$ and $\partial(fu)=1$ by the perfect trace
pairing. The bracket gives $Y^0$. If $f=0$ and $X\ne0$, choose $g$ so that $\partial(gX_i)\ne0$
for a nonzero coordinate $X_i$, then choose any permitted $Y$. The bracket is again a nonzero
neutral element. A nonzero neutral element acts invertibly on some block, and the exchanges by
$z_a X$ just constructed then give all blocks. Their equal-label brackets span $E$ since the
choice $f=1$, $g=0$, $Y=tY^0$ realizes every $Y^0\in E_a$, and the different hyperplanes $E_a$
span $E$. Simplicity follows. Moreover the resulting equal-label brackets separate any two
labels, including zero, because $E$ separates labels. This gives the neutral-action hypothesis
of Section~\ref{gluing} when $r=3$. The label torus is self-centralizing in the envelope. A
general element of this torus has centralizer dimension $r$, which bounds the generic power rank
by the open-minor argument in Section~\ref{sec}.

\minor{Full directions and the extra variable}
For $E=T$ we can also identify the field model directly. In the notation of
Section~\ref{rowfour}, preserve $\omega\wedge\mathrm dt$ on $k[\Gamma]\otimes k[t]/(t^2)$. The
divergence of $z_a(X+f\partial)$ is $z_a(X_a+\partial f)$, by the product rule and
$\partial=\partial_t$. Compare the divergence convention in \cite[\S1.8]{bglss}. The full
divergence-free algebra therefore has the same nonzero blocks and neutral part $T+tT+k\partial$.
The bracket of the neutral part with itself is $T$, since $[\partial,tX]=X$ for $X\in T$ and the
diagonal fields commute. By \eqref{fields} equal-label products lie in $T$, and bracketing with
$T$ recovers every nonzero block. The displayed model is thus the first derived algebra of this
divergence-free algebra. Finally $t'=gt$ is a valid coordinate since $g$ is a unit. Wedging
$\mathrm dt'=g\,\mathrm dt+t\,\mathrm dg$ with all the $\mathrm dx_i$ shows that the volume
becomes the ordinary coordinate volume in $(x_1,\ldots,x_r,t')$.

\section{The product on a binary plane}\label{line}

\minor{One normalized biderivation}
In Sections~\ref{line}--\ref{local} we have $m=4$ or $8$ and $M_3=4h$, $h=m/2$. We first work on
the seven nonzero labels in one binary three-space. All calculations with a third label refer to
that space. The plane formulas can equally be obtained on the full label set once the function
quotients have been identified. In this case we use a single system of coefficient units
throughout. A line means the three nonzero points of a binary plane. Denote the coefficient
function by $f(x)$, and use $p=X_{a,b}(x),v=X_{b,a}(y)$ for coordinates to be chosen on a line,
$f=f(x),g=f(y)$ and $c=a+b$. Define
\[
 \{f,g\}=\tau(fg)+f\tau g+g\tau f .
\]
For one generator this is zero. For two it is
$\partial_1f\,\partial_2g+\partial_2f\,\partial_1g$ by Leibniz. We must derive this deviation
from the Lie product.

Choose a $k$-linear section $\sigma_a:R\to L_a$ of each function map. Initially define
$X_{a,b}(x)$ by the vector of $x+\sigma_a(f)$ at $b$. Thus $x\mapsto(f,X_{a,b})$ is onto $R^2$
and its kernel is $R_{a|b}$ by Section~\ref{coeff}. Replacing $X_{a,b}$ by $X_{a,b}+P(f)$ for a
linear map $P:R\to R$ preserves this kernel and fixes $C_a$ pointwise in its vector coordinates.
If the $C_a$ are common, use the same $\sigma_a$ for every third label. Bilinearity and the
action on the function quotients give
\[
 f([x,y])=X_b g+Y_a f+W_{ab}(f,g).
\]
Modulo terms $P(f)g+fQ(g)$ there is a unique representative zero at a unit input equal to $1$,
obtained by adding
$W(f,1)g+W(1,g)f+W(1,1)fg$.
Indeed this normalization annihilates every term of the indicated type.

Take independent $a,b,d$, $x\in C_a$ with $X_b=u,X_d=0$, and section lifts at $b,d$ of $g,l$. In
function Jacobi the term with $[x,[y,z]]$ is $uW_{bd}(g,l)$. The mixed inner brackets have
functions $ug,0$ respectively, so their vector contributions are a linear function of $g$ times
$l$ and a linear function of $l$ times $g$. For instance $X_{a+b,d}([x,y])l$ is of the first
type. The initial coordinates of the two section lifts vanish, so that no other vector terms
occur. The remaining equation is
\[
 W_{a+b,d}(ug,l)+uW_{bd}(g,l)=P(g)l+Q(l)g .
\]
At $u=1$ this compares normalized products across independent triangles, hence all ordered pairs
by changing one point at a time through an outside label. More explicitly, join two possible
first points $b,b'$ for fixed second point $d$ by taking $a=b+b'$ when $b,b',d$ are independent.
In the dependent case join each to a point outside their plane. Interchanging inputs gives the
same connectivity for the second point. The common representative $B$ is symmetric by
interchanging the two inputs. Substitution of $B$ in the last display only modifies $P,Q$.
Setting $l=1$ and then $g=1$ gives $B(ug,l)=uB(g,l)+gB(u,l)$. Symmetry makes this a
biderivation. Absorb the discarded terms into the two coordinates on each unordered edge. Now
the function is $pg+vf+B(f,g)$, and $(p,f)$ gives all of $R^2$ with kernel $R_{a|b}$ by the
$C_a$ coordinates.

\minor{Alternation is forced by a square}
Write $X_{a,c}=p+L_a(f)$ on this line, similarly at the other points. With $y\in C_b$ let
$r=X_{c,a}([x,y])$. In the plane quotient the function component of $[x,[x,y]]=q_{a,b}(x)y$ gives
\[
 f\big(r+(p+L_a(f))v+B(f,v)\big)=v B(f,f).
\]
Indeed the intermediate function is $fv$ and the second function is $(p+L_a(f))fv+rf+B(f,fv)$.
Its vanishing uses only that the returned function of $y$ vanishes. With $p=0,v=1$ this says
$f\rho'(f)=B(f,f)$ for a linear $\rho'$. At $1$ we get $\rho'(1)=0$. Adding the equations at
$1+f$ and $f$ gives $\rho'(f)=0$ because $B$ is symmetric and normalized. Thus $B$ is
alternating. Only now may one cancel an invertible $f$ and extend by density to obtain
\[
 r=(p+L_a(f))v+B(f,v),\qquad g=0 .
\]
An arbitrary symmetric biderivation in characteristic two need not be alternating. For instance
$(\partial f)(\partial g)$ on the dual numbers takes $(t,t)$ to one.

Polarize the square with $x'\in C_a$ of coordinate $u$. Evaluate
$[x,[x',y]]+[x',[x,y]]=\tau(uf)y$ at $X_{b,a}$. Here $y\in C_b$ as above. The intermediate
$[x',y]$ has function zero and vector evaluation $uv$ at $a$. Thus the first term is
$puv+B(f,uv)$ since $p$ is shifted twice. For the second term use the preceding formula with
first label $c$, changing the result from $X_{b,c}$ to $X_{b,a}$. This gives
\[
 u\big((p+L_a(f))v+B(f,v)+L_c(fv)\big)+B(fv,u)+L_b(fvu).
\]
Cancel $puv$ and use Leibniz on the three $B$ terms. The result is
\[
 L_b(fvu)+uL_c(fv)+uvL_a(f)+f B(v,u)=\tau(uf)v. \tag{C}
\]
Taking $u=v=1$ yields $L_a+L_b+L_c=\tau$. With $v=1$ we obtain
$L_b(fu)=\tau(fu)+u(\tau f+L_b(f))$, so $L_b(f)=\tau f+\ell_b f$ with $\sum\ell_b=0$ around the
line. In (C) set $f=1$ to get $B=\{-,-\}$ as claimed. Add the same multiplier times the
corresponding function to both coordinates on an edge. This preserves the function formula.
Using multipliers $0,\ell_a,\ell_b$ on $ab,ac,bc$ makes every $L_i=\tau$. The residual change
uses the same multiplier on all three edges.

\minor{The scalar in the composition law}
The preceding formula for $g=0$ is now $pv+f\tau v+\tau(fv)$. With $f=0$ interchange the inputs
and convert from the output coordinate at $b$ to the one at $a$ by adding $\tau(pg)$. This
leaves $pv+g\tau p$. Since the output factors through the two plane quotients, bilinearity
leaves a map of the two functions alone,
\[
 X_{c,a}([x,y])=pv+g\tau p+f\tau v+\tau(fv)+\psi_{ab}(f,g).
\]
At $p=0,g=0$ put $Q(f)=q_{a,b}(x)$. This is well defined by the kernel description, since
$q_{a,b}$ is the norm on the plane quotient pulled back to $L_a$. The intermediate coordinates
are $fv$ and $r=\tau(fv)+f\tau v$. A second action gives
\[
 (\tau f)r+f\tau r+\tau(fr)+\psi_{ac}(f,fv)=Q(f)v .
\]
Indeed $\tau r=(\tau f)\tau v$ and $\tau(fr)=(\tau f)\tau(fv)$, so the first three terms cancel.
For unit $f$ and then by density,
$\psi_{ac}(f,g)=K(f)g$, $K(f)=\psi_{ac}(f,1)$, and $Q(f)=K(f)f$.

To exclude a hidden polar on the functions, let $y,z$ have labels $b,c$, functions $g,l$ and
coordinates $v,r'$ at $a$. For $x'\in C_a$ of coordinate $u$, adjunction gives
$B_{a,b}(x',[y,z])=B_{b,a}(y,[z,x'])$. The two sides are
\[
 \tau\big(u(vl+r'g+\tau(gl))\big),\qquad
 \tau\big(vul+g(r'u+l\tau u)\big)+A_b(g,ul)
\]
where $A_b$ is the remaining function polar after subtracting the two cross terms. The trace
expressions coincide since both extra terms are $\tau(u)\tau(gl)$. Thus $A_b=0$ by taking $u=1$,
and similarly at every vertex. Hence $Q$ is additive. Polarizing $K(f)f$ against $1$ shows
$K(f)=K(1)f$ with $K(1)=Q(1)\in k$. Changing the second label to $a+b$ does not alter this
scalar since $p\mapsto p+\tau f$ preserves $p^2+\tau(pf)$. Write $k_a,k_b$ for the two vertex
scalars on this line. Transposing the inputs and adding the two output coordinates gives
$\tau(fv)+\tau(gp)+(k_a+k_b)fg$. The shift at $c$ gives $\tau(f([x,y]))=\tau(fv)+\tau(gp)$ since
$\tau\{f,g\}=0$. Taking $f=g=1$ proves $k_a=k_b$.

In conclusion there is a single $k_\ell\in k$ on each plane $\ell=\langle a,b\rangle$, and the
complete line table is
\begin{equation}\label{lineeq}
\begin{aligned}
 X_{a,c}(x)&=p+\tau f,\qquad f([x,y])=pg+vf+\{f,g\},\\
 X_{c,a}([x,y])&=pv+g\tau p+f\tau v+\tau(fv)+k_\ell fg,\\
 q_{a,b}(x)&=p^2+\tau(pf)+k_\ell f^2 .
\end{aligned}
\end{equation}
The last line follows by polarizing between vectors and functions. Translation by $s_\ell f$
changes $k_\ell$ by $s_\ell^2+\tau s_\ell$ from that line. To see uniqueness of this residual
change, hold the functions and the coordinates of all $C_a$ fixed. Two systems giving the
displayed function product differ at the two ends of $ab$ by $P(f),Q(g)$ with $P(f)g=fQ(g)$.
Testing with either input one makes both multiplication by the same $s$. The shift
$X_{a,c}+X_{a,b}=\tau f$ fixes this $s$ on all three edges. Conversely the simultaneous change
preserves the function product and shift. The vector formula follows again by uniqueness with
the translated quadratic coefficient.

\begin{lem}[The two successive actions]\label{twopasses}
For arbitrary $p,f\in R$ and $k_\ell\in k$, two successive actions by the same first entry in
\eqref{lineeq} multiply both coordinates by $p^2+\tau(pf)+k_\ell f^2$. This holds as an identity
over the ground field, independently of the origin of the table.
\end{lem}
\begin{proof}
Write $M_w$ for multiplication by $w$, $D_f(g)=\{f,g\}$, $\alpha=\tau f$, $J=M_p+D_f$ and
$A=M_{\tau p+k_\ell f}$. In column order $(g,v)$, the maps out and back are respectively
\[
 \begin{pmatrix}J&M_f\\ A&J+\alpha\end{pmatrix},
 \qquad \begin{pmatrix}J+\alpha&M_f\\ A&J\end{pmatrix}.
\]
Indeed $g\tau p+f\tau v+\tau(fv)+pv+k_\ell fg=Ag+(J+\alpha)v$. Changing $p$ by $\alpha$ leaves
$A$ unchanged. The operators $A,M_f$ commute with $J$ since $D_f(f)=0$. Moreover $D_f^2=\alpha
D_f$. For one variable $D_f=0$. For two, writing $f=c+x t_1+y t_2+\alpha t_1t_2$ gives
$D_f(t_1)=y+\alpha t_1$ and $D_f(t_2)=x+\alpha t_2$. Both sides are derivations and agree on
these generators. The composite is diagonal with entry
\[
 J^2+\alpha J+M_f A
 =M_{p^2+D_f(p)+\alpha p+f\tau p+k_\ell f^2}
 =M_{p^2+\tau(pf)+k_\ell f^2}.
\]
This also verifies exchange wherever the displayed scalar is nonzero.
\end{proof}

\section{The defect of additivity}\label{def}

\minor{From the mixed identity to a derivation}
Work inside $U=\langle a,b,d\rangle$. For $y\in L_b$ of function $g$ set $Y_i=X_{b,i}(y)$ and
\[
 E_b(g)=Y_a+Y_d+Y_{a+d}.
\]
It factors through $g$ by additivity on $C_b$. It depends only on $b,U$, since replacing either
test label by its translate by $b$ adds $\tau g$ twice. The three nonzero directions modulo $b$
are permuted by basis changes.

Take $x\in C_a$ with vector $X$, and $z\in L_d$ with function $l$ and line coordinates $Z_i$.
Write $c=a+b$. Expand function Jacobi on $x,y,z$ using \eqref{lineeq}. The left side is
$(X_b+X_d)(Y_dl+Z_bg+\{g,l\})$. The right side is
\begin{align*}
 &X_{c,d}([x,y])l+Z_c X_b g+\{X_bg,l\}\\
 &\quad+ X_{a+d,b}([x,z])g+Y_{a+d} X_d l+\{X_dl,g\}.
\end{align*}
Use $Z_c=Z_a+Z_b+E_d(l)$ and the analogous $Y$ identity. Leibniz for the biderivation derived in
Section~\ref{line} gives $A(x,y;d)l=A(x,z;b)g$, where $A$ subtracts the first four terms on the
right below from the left. Setting either function to $1$ yields a symmetric $P_a(x;b,d)$ with
\begin{equation}\label{mixcoord}
 X_{c,d}([x,y])=X_bY_d+X_dY_a+\{X_d,g\}
                +X_d E_b(g)+P_a(x;b,d)g .
\end{equation}
In more detail, in the first term put
\[
 A(x,y;d)=X_{c,d}([x,y])+X_bY_d+X_dY_a+\{X_d,g\}+X_d E_b(g).
\]
The equation with $l=1$ gives $A(x,y;d)=A(x,z;b)g$. A second choice of $z$ with function one
gives the same coefficient by setting $g=1$, and interchanging the probes proves symmetry. This
step uses no property of the defect beyond its definition.

Add the identities at $d$ and $a+d$ and the line identity $X_{c,a}([x,y])=X_bY_a+g\tau X_b$. As
$X_a=0$ this gives
\[
 E_c(X_bg)=X_b E_b(g)+
 (P_a(x;b,d)+P_a(x;b,a+d)+\tau X_b)g .
\]
Putting $g=1$ determines the coefficient. Since $X_b=u$ is arbitrary,
\[
 E_c(ug)=uE_b(g)+(E_c(u)+uE_b(1))g.
\]
With $u=1$ all $E_b$ differ by multiplications. Subtracting $e_b g$ with $e_b=E_b(1)$ leaves a
common map $\eta$, and this last equation is its Leibniz rule.

\minor{Restrictions from the squares}
Sum the three quadratic identities at $a,d,a+d$. By additivity in the second label,
\[
 E_b(g)^2+\tau(gE_b(g))+\kappa g^2=0,\qquad
 (\eta g)^2+\tau(g\eta g)=0,
\]
where $\kappa$ sums the three line scalars and the second identity subtracts the first at $1$
multiplied by $g^2$. Replace $g$ by $g+1$ to obtain $\tau\eta=0$. Also $\eta\tau=0$. For one
variable $\eta t=A\in k$ and $A^2=A$. For two variables the absence of top coefficients and
$\tau\eta(t_1t_2)=0$ first give equal diagonal linear coefficients. Substitution of each
generator forces
\[
 \eta t_1=A+C t_1+A^2t_2,\qquad
 \eta t_2=B+B^2t_1+C t_2 .
\]
At this stage $C$ is still undetermined.

\minor{All seven points in the same three-space}
Abbreviate $P(b,d)=P_a(x;b,d)$. In \eqref{mixcoord} add the expressions for $d,d+c$. The output
adds to $\tau(X_bg)$, and $Y_d+Y_{d+c}=Y_a+\tau g+E_b(g)$. Cancelling the two $Y_a$ and two
defect terms gives
$P(b,d)+P(b,d+c)=\tau X_b$ by the deviation formula. Compare this with the sum at $d,d+a$ above,
translating $d$ by $c$ if necessary. It follows that
\[
 P(b,d)+P(b,b+d)=\eta X_b+(e_b+e_{a+b})X_b.
\]
Indeed the sum with shift $a$ is $\eta X_b+(e_b+e_{a+b})X_b+\tau X_b$, while the shift $a+b$
contributes just $\tau X_b$. Cycle over $b,d,b+d$. Symmetry kills the left side, and additivity
kills the derivation terms. Independent choice of $X_b,X_d$ gives $e_b+e_{a+b}=m_a$ independent
of $b$ (use an outside point for dependent pairs). For $a,a'$ distinct use $b$ outside their
plane in two consecutive differences to get $m_{a+a'}=m_a+m_{a'}$. Hence $e_b=e+m_b$ on nonzero
points.

The common derivation is independent of the chosen residual line translations, since these add
multiplication operators to the $E_b$. In detail, line translations change $e_b$ by the sum of
their three multipliers through $b$. Here a multiplier on a line through $b$ enters
$Y_a+Y_d+Y_{a+d}$ once, since the three tests represent the three nonzero classes modulo $b$.
The seven incidence functions are $1+\chi$ for nonzero binary linear $\chi$ on $U$. Their sum is
$1$, so they span the affine functions over $R$. Thus $e_b$ can be made zero simultaneously in
$U$. The square identity at $1$ now gives zero sum of the $k_\ell$ through each point. Translate
further by $\sqrt{k_\ell}\in k$. Additivity of square roots and $\tau(1)=0$ preserve $e_b=0$ and
remove every $k_\ell$. This choice is still local. In particular, if the system of initial plane
coordinates is global, then on restricting to any $U$ one can work with the locally translated
table without changing the derivation $\eta_U$ of the initial table on $U$.

\section{A second-order operator from Jacobi}\label{three}

\minor{The bivector coordinate}
Use $e_b=k_\ell=0$ in one $U$, put $V=U^*$ over $k$ in the binary additive sense and
$L_*=\tau+\eta$. For $x\in L_a$ change to
\[
 X_b=X_{a,b}(x)+\eta f\ (b\ne0,a),\quad X_a=\tau f,\quad X_0=0.
\]
The sum of the three added $\eta f$ on independent directions modulo $a$ is $\eta f$ and cancels
the defect. On the pair $b,a+b$ the two added terms cancel and the line identity gives the value
$\tau f$ at $a$. Thus $X$ is additive. At distinct nonzero labels
\[
 f([x,y])=X_bg+Y_af+\{f,g\}+\eta(fg).
\]
When $f=0$, substitution in \eqref{mixcoord} yields
\begin{equation}\label{mix2}
 i_a P_x=L_*X,\qquad
 X([x,y])=X_bY+Y_aX+\{X,g\}+g\eta X+g i_b P_x ,
\end{equation}
provided $P_x(b,d)=P_a(x;b,d)+\eta X_b+\eta X_d$ for independent $a,b,d$. Indeed changing the
output adds $\eta(X_bg)$ and changing both coordinates of $y$ adds $(X_b+X_d)\eta g$, leaving
the indicated correction after $X_d E_b(g)$.

For fixed $b\ne0,a$, take $g=1$ in the right formula to define a linear function of $d$ after
subtracting the known terms. At $d=a$ the line output is $X_bY_a+gL_*X_b$. At $d=b$ add
$\tau(X_bg)$ to that value and use $\{X_b,g\}$ to find $P_x(b,b)=0$. For the diagonal check the
equality needed is $g L_*X_b+\tau(X_bg)=X_b\tau g+\{X_b,g\}+g\eta X_b$, the deviation formula.
Both computations hold for all $g$. Thus $P_x(b,a)=L_*X_b$. Complete by $P_x(a,d)=L_*X_d$ and
$P_x(0,d)=0$. Symmetry now holds everywhere, including $d=a+b$ by the diagonal computation.
Separate additivity and zero diagonal give a bivector. Extend the map linearly to all inputs
with $i_aP_x=L_*X$, possible since $L_*\tau f=0$ and contraction is exact at a nonzero label.

\minor{A three-function test}
In the usual second-order construction one starts with a square-zero operator and obtains a
bracket from its product deviation \cite[\S1]{get}. Here we must recover an operator from the
low coordinates of Jacobi. The two operators below differ by the term $\eta$, so the comparison
in Section~\ref{lift} alone does not settle this step.

Let $J$ multiply the exterior degree $p$ by its parity. On $R\otimes\Lambda V$ define
\[
 \Delta_a=i_a+L_*+\eta J,\qquad \nabla_a=\Delta_a+\eta .
\]
The degree-preserving parts of $\Delta$ alternate between $L_*$ and $\tau$, those of $\nabla$ in
reverse order. On an input of degree $p$, put $d_p=L_*$ for even $p$ and $d_p=\tau$ otherwise.
The two operators are $i_a+d_p$ and $i_a+d_{p+1}$. The lowering terms of either composite cancel
since $d_{p-1}=d_{p+1}$, and $L_*\tau=\tau L_*=0$. Thus both composites vanish without any
assumption on $\eta^2$.

Write $p_x=f+X+P_x$. Then $\nabla_a p_x$ vanishes in degrees zero and one. For distinct nonzero
$a,b$ and $c=a+b$,
\begin{align}
 (\Delta_c(p_xp_y))_0&=f([x,y]),\notag\\
 (\Delta_c(p_xp_y))_1&=i_c(P_x g+fP_y+XY)+\tau(Xg+fY).\label{lowop}
\end{align}
The first line follows by substituting $X_a=\tau f,Y_b=\tau g$. For $f=0$ the second becomes
$gL_*X+g i_bP_x+X_bY+(Y_a+\tau g)X+\tau(Xg)$, which agrees with \eqref{mix2} by the deviation
formula. By \eqref{mix2} the vector error $D_{ab}=X([x,y])+(\Delta_c(p_xp_y))_1$ vanishes if
either function is zero. It therefore depends bilinearly on $f,g$. Moreover $i_cD_{ab}=0$ by
$\nabla_c\Delta_c=0$.

With labels carried by $z_a$, each term of $\Delta$ is a derivation or a composite of two. In
particular $i_a$ comes from weight derivations paired with exterior partial derivatives.
Expanding Leibniz gives
\[
 \sum_{\rm cyc}\Delta(pq)v=\Delta(pqv)+\sum_{\rm cyc}(\Delta p)qv
 =\nabla(pqv)+\sum_{\rm cyc}(\nabla p)qv .
\]
The second equality uses only that $\eta$ is a derivation. Apply $\Delta$ and take the function
part on $p_x,p_y,p_z$. Terms containing $\nabla p_x$ start at degree two before the last
operation and cannot contribute. For independent $a,b,d$ compare with Jacobi. Indeed, on
replacing the first product by its true coordinate lift, the only change to the final degree
zero comes from contracting $lD_{ab}$ by $a+b+d$. Higher errors have degree at least two and a
single application lowers by at most one. As the error kills $c$ this gives
\begin{equation}\label{cycD}
 lD_{ab}(f,g)_d+fD_{bd}(g,l)_a+gD_{da}(l,f)_b=0 .
\end{equation}
Putting $l=1$ expresses $D_{ab}(f,g)_d$ as $A(f)g+fB(g)$. Changing $d$ to $d+a$ and adding does
the same at $a$. Directly at $a$ the vector on the right of \eqref{lowop} evaluates to
\[
 X_bY_a+gL_*X_b+fL_*Y_a+\tau(fY_a).
\]
The two appearances of $\tau f\,\tau g$ from $XY$ and $\tau(Xg)$ cancel.

\minor{Elimination of the remaining coefficient}
In \eqref{lineeq} insert $p=X_b+\eta f$, $v=Y_a+\eta g$ and add $\eta f([x,y])$ at the output.
The terms $X_b\eta g,Y_a\eta f$ cancel those from $\eta(X_bg+Y_af)$, and $\tau\eta=0$. Subtract
the last display and use $\eta\{f,g\}=(\eta f)\tau g+(\eta g)\tau f$ to get
\[
 D_{ab}(f,g)_a=(\eta f)(\eta g)+\tau(f\eta g)+
              (\eta f)\tau g+(\eta g)\tau f+\eta^2(fg).
\]
The square of a derivation is a derivation in characteristic two. Remove its contribution, which
has the separated form just established. The remaining four terms vanish when either input is
one. The normalization in Section~\ref{line} forces their sum to vanish identically. With two
variables, take $f=t_1,g=t_2$. The constant terms of the four summands are $AB,C,0,0$,
respectively. Thus $C=AB$. Set $u=1+B t_1+A t_2$. Then
\[
 \eta=u(A\partial_1+B\partial_2),\qquad L_*(f)=u\,\tau(uf).
\]
The first identity follows on the two generators. The values of the second on $1,t_1,t_2,t_1t_2$
are $0,Au,Bu,u$. Since $(A\partial_1+B\partial_2)u=0$, $\eta^2=0$. For one variable $\eta=0$ or
$\tau$ by Section~\ref{def}, so $L_*=\tau$ or $0$ and again $\eta^2=0$. Thus $D_{ab}$ kills $a$
and $a+b$, hence the entire plane.

\minor{Absorption of the error}
Let $d_{ab}(f,g)$ be the common outside value of $D_{ab}$. Equation \eqref{cycD} becomes
$l d_{ab}+ f d_{bd}+g d_{da}=0$ with the corresponding functions. At $g=l=1$ this gives
$d_{ab}(f,1)+d_{ad}(f,1)=f d_{bd}(1,1)$. Subtract the same identity at $f=1$ times $f$. Thus
$A_a(f)=d_{ab}(f,1)+f d_{ab}(1,1)$ is independent of $b$ by using an outside point if necessary.
Putting $l=1$ in the cyclic equation gives
\[
 d_{ab}(f,g)=A_a(f)g+f A_b(g)+fg d_{ab}(1,1).
\]
The constants sum to zero on every independent triangle, hence also on a dependent one by
summing the three triangles through an outside point. Fixing one vertex gives
$d_{ab}(1,1)=s_a+s_b$. Let $\omega\in\Lambda^3 V$ take value one on a binary basis, hence on all
such bases. The change
\[
 P_x\longmapsto P_x+(A_a(f)+s_a f)i_a\omega
\]
preserves $i_aP_x$ and \eqref{mix2}. Its effect on \eqref{lowop} has outside value exactly the
error above, and zero on the plane. This proves both low-coordinate formulas simultaneously for
all distinct nonzero labels in the section.

\section{The local exterior algebra}\label{local}

\begin{prop}[The simple three-section for $M_3=4h$]\label{localprop}
Let $h=2$ or $4$. At the marking induced from a general full marking, the simple quotient on a
three-space $U$ with $M_3=4h$ is obtained as follows. On $R\otimes\Lambda V$,
$V=\operatorname{Hom}_{\mathbb F_2}(U,k)$, let $\omega$ be the volume element of
Section~\ref{three}. After compatible changes of coordinates set
\[
 \Delta_a=i_a+\tau,\qquad F=1+\lambda\omega,\quad
 \lambda\in R,\quad \tau(\lambda)=0 .
\]
Take the nonzero blocks $z_a\ker\Delta_a$ and generate under $[z_a p,z_b
q]=z_{a+b}\Delta_{a+b}(Fpq)$ inside the sum of the images of $\Delta$. Divide by the center. No
choice of $\lambda$ in this statement has to agree across different three-spaces.
\end{prop}
\begin{proof}
We first retain the second possibility from Section~\ref{three} for one coefficient variable.
Its exclusion will use the generic marking only at the end of the proof.

\minor{Changing the trace in two variables}
Fix the seven blocks of the generated section. We construct the map to the exterior model there,
then identify the exact kernel on each block before passing to the simple quotient. In the
two-variable case put
\[
 \phi(t_1)=t_1+A t_1t_2,\quad \phi(t_2)=t_2+B t_1t_2 .
\]
The substitution fixes $t_1t_2$ and has square the identity. Evaluating on $1,t_1,t_2,t_1t_2$
gives $\tau(\phi f)=\tau(uf)$ and $u^2=1$. Change $f,X,P$ to $\phi(uf),\phi X,\phi(uP)$. This
preserves the dual pairing and the contraction equations since $\tau\phi(uf)=\tau f$ and
$\phi(uL_*X)=\tau\phi X$. In \eqref{lowop} the product $P_xg+fP_y+XY$ undergoes $\phi$, and
$Xg+fY$ undergoes $\phi(u\,\cdot)$. For the function component, put $W=Xg+fY$. Directly
\[
 i_c\phi(uW)+\tau\phi(fg)=\phi(u\,i_c W)+\tau(ufg)
                         =\phi\big(u(i_c W+L_*(fg))\big).
\]
Thus the transformed operator has $L_*=\tau,\eta=0$. In the one-variable case retain both
possibilities for now.

\minor{Completion in degrees two and three}
Keep $\Delta,\nabla$ as in Section~\ref{three} after the indicated normalization. For $a\ne0$,
put $K_a=\ker\nabla_a$. Contraction has rank $4h$ on this three-space. Both operators have rank
at least $4h$ by their leading contractions, and their composites vanish. Hence
$K_a=\im\Delta_a$ of dimension $4h$. The coordinates $f+X+P_x$ extend uniquely to $K_a$. Indeed
$i_aP_{3,x}=\tau P_x$, with right side killed by $i_a$ since $\tau L_*=0$. In degree two this
kernel is the image of degree three and the lift has scalar coefficients, hence is killed by
$L_*$. The completion is $k$-linear since contraction on degree three is injective. The joint
kernel of $f,X$ on $L_a$ is $S_a$, since on $C_a$ the vector is exactly the one from
Section~\ref{coeff}. All changes so far either depend on $f$ or are invertible on the indicated
coordinates. Before the trace change, on $f=X=0$, use \eqref{mix2} with $g=1$ to see that
$P_x=\theta_a(x)i_a\omega$. In the new coordinates the coefficient is
$\theta'_a(x)=\phi(u\theta_a(x))$. Indeed a probe of new function one has old function $u$ and
the output vector is transformed by $\phi$. In either system this restricted coefficient has
kernel $J_U\cap L_a$ and is onto $R$ by (B) and $M_3=4h$. Thus the completed map on $L_a$ has
exactly this kernel. Its induced injection on $L_a/(J_U\cap L_a)$ is surjective since both sides
have dimension $4h$. In the rest of the proof all comparisons of mixed products take place on
these quotient blocks.

For $\lambda\in R$ put $F=1+\lambda\omega$. In the sum of the images of $\Delta_a$, including
the neutral one, take
\[
 [z_a p,z_b q]=z_{a+b}\Delta_{a+b}(Fpq).
\]
Here $\omega$ has label zero, all directional tensors have coefficients in $R$, and $\tau$ acts
coefficientwise. At label zero take exactly $\im\Delta_0$ at this stage. It can be smaller than
the whole neutral cycle space. Every element of the specified sum is a $\nabla$-cycle. For the
moment this product need only be bilinear. For cycles of $\nabla$ the identity
\[
 \sum_{\rm cyc} Fv\,\Delta(Fpq)=F^2\nabla(pqv)+F(\Delta_0 F)pqv
\]
follows by expanding the deviation of $\Delta$ as a biderivation. For clarity write $\mathcal
D(p,q)=\Delta(pq)+p\Delta q+q\Delta p$. This is a biderivation, including the contribution from
$\eta J$ as a product of derivations. In the cyclic sum the terms $\mathcal D(F,p)qv$ occur
twice. The remaining terms with factor $F^2$ are $\sum_{\rm cyc}\mathcal D(p,q)v$. They equal
$\nabla(pqv)$ since $\nabla$ differs by a derivation and all three inputs are $\nabla$-cycles.
Since $F^2=1$ and $\Delta_0F=(\tau\lambda)\omega$, applying $\Delta$ gives the Jacobi sum
$(\tau\lambda)\Delta(\omega pqv)$. Alternation when $\tau\lambda=0$ follows from scalar squares.

In the actual section compare mixed products first with $\lambda=0$. The first two coordinates
agree. Every remaining error is uniquely $\Delta_{a+b}(B_{ab}(x,y)\omega)$. In fact the
degree-two part of a cycle of order at least two is in $\ker i_{a+b}$ and has the unique form
$B_{ab}(x,y)i_{a+b}\omega$. Subtracting the indicated boundary leaves a cycle of degree at least
three, necessarily zero. In Jacobi on independent labels compare vectors. An error at the outer
bracket starts in degree two, so it makes no contribution. The inner error enters by contraction
of its degree-two term against $a+b+d$, multiplied by the third function. The three coefficients
of $i_d i_{a+b}\omega$ and its cyclic partners are $B_{ab}(x,y)l,B_{bd}(y,z)f,B_{da}(z,x)g$.
Their sum as vectors vanishes. Since any two of the three vectors are independent and the three
sum to zero, the coefficients agree. Fix lifts $e_i$ of function one. With $z=e_d$ the equality
gives $B_{ab}(x,y)=fB_{bd}(y,e_d)$. Taking $x=e_a,z=e_d$ gives $B_{bd}(y,e_d)=gB_{da}(e_d,e_a)$.
This proves $B_{ab}=\lambda fg$ on the triangle with no cancellation in $R$. On inputs of
function one the three edge constants coincide. Two edges sharing a point that lie on the same
line can be compared through an edge to a point outside it. Thus all edges have the same
$\lambda$. Its addition to the factor produces exactly the error because positive exterior
degrees annihilate $\omega$. The preceding Jacobi sum on three functions one has degree-two term
$(\tau\lambda)i_{a+b+d}\omega$. Thus $\tau\lambda=0$. In particular $\lambda$ is scalar in the
one-variable case. In the two-variable local construction we keep the full trace-zero parameter
as input.

\minor{Neutral reconstruction}
Take the subalgebra generated by the nonzero blocks and factor by its center. For a scalar
vector $X$ at $a$ with $X_a=0,X_b=1$, its mixed action on the lowest term $Y$ at $b$ is $Y+X
i_aY$, whose square is the identity in the two successive directions. Hence mixed products are
onto. Equal-label brackets act on the other blocks by the mixed Jacobi formula and then on their
own block by differentiation. Therefore the neutral action in the section is forced. In detail,
a neutral space spanned by brackets of equal labels maps to the span of their actions on the
nonzero blocks. This map has central kernel since the blocks generate. Two algebras with the
same mixed products therefore have the same such image, with the same bracket of each pair of
generators. The action transfers to the entire neutral space by linearity, including every
relation. A neutral element killing all generators is central. No central element has a nonzero
component in a nonzero block, since the homogeneous parts of a central element are central and
exchanges are invertible. Thus the simple section is exactly the stated central quotient. The
converse simplicity argument is given in Section~\ref{reverse}.

\minor{A direct exclusion of the parity differential in general position}
Consider a simple three-section with the parity differential just derived, $F=1+\mu\omega$ with
$\mu\in k$. Suppose it is generated by its nonzero blocks with the prescribed bracket, up to a
central quotient in the neutral block. Work at the maximum marking induced from a general
marking of the source. We need the rank-four condition also at the generic point of the
particular formal switch below. To obtain it, include all finitely many polar ranks on this
quotient among the constructible tests of Proposition~\ref{placementthm}. Equivalently, lift the
switching vector in its nonzero block to the source, leaving the complementary idempotents
fixed. The section and its largest ideal stay fixed and the projected motion is exactly this
switch. The source rank conditions hold on a neighborhood of the starting source marking, so
they hold over the formal fraction field after this lift. This argument uses constancy along the
lifted motion. Equality of ranks at one point alone would be insufficient. We show that this
table cannot hold at a general such marking. Use labels $a,b,p$ and their duals
$\alpha,\beta,\gamma$, $\omega=\alpha\beta\gamma$. For $v,w$ of common label $d$ with functions
$f,g$ and vectors $X,Y$, the neutral action at $b$ has unique eigenvalue
\[
 B_{d,b}(v,w)=\tau(X(b)g+fY(b)).
\]
Indeed $\Delta_0=\tau J$ gives only a scalar vector and a scalar volume term. The volume acts by
raising degree. For a scalar vector $Z$ and an input $Q$ of label $b$, expansion of
$\Delta_b(ZQ)$ gives $Z(b)Q+Z\nabla_b Q=Z(b)Q$.

Take $x=t\beta\gamma+\omega$, $y=\gamma$ at label $a$, and $\xi=1$ at label $p$. All are cycles
for $\nabla$ at their labels since $i_a\omega=\beta\gamma$ cancels $\tau(t\beta\gamma)$. Both
$x,y$ are in the radical at $(a,b)$. The rank is exactly four since $v\mapsto(f,X_b)$ maps onto
the two copies of the dual numbers and $\tau$ pairs these copies perfectly. The two tests $x,y$
are independent even after quotienting since the center is neutral. For $D=\ad\xi$, direct
differentiation gives
\[
 Dx=t\beta+i_{a+p}\omega,\qquad Dy=1,\qquad B_{a+p,b}(Dx,Dy)=1.
\]
Switch the projection dual to $p$ by $F(uD)$ in the formal notation of
Proposition~\ref{placementthm}. This notation for the series is independent of the factor in the
bracket. No nilpotence assumption on $D$ is needed. Let $v_u$ be the new projection of an old
vector of label $a,b$ or zero by the complementary idempotent. The two other idempotents are
fixed and the old $p$-coordinate is zero. Thus the new projection on each of these old blocks
acts by $1+F(uD)$, giving $v_u=v+uDv+u^2D^2v+O(u^4)$. These images of the old bases are bases of
the projected modules over $k[[u]]$, by reduction modulo $u$ and the direct-summand property of
idempotent images. Write $B_u$ for the transported polar from the new $a$ to the new $b$.

For $w=g+Y+\cdots$ at $a$ the cycle condition gives $Y_a=\tau g$. The only possible odd term of
$Fxw$ is $(g+tY_a)\omega$. Its coefficient has trace $\tau g+Y_a=0$. Thus $[x,w]=0$ even before
taking the central quotient. Since $D$ and $D^2$ are derivations, the constant and linear terms
in the projected bracket vanish and the terms in $D^2x,D^2w$ sum to zero. Hence
\[
 [x_u,w_u]=u^2[Dx,Dw]+O(u^3).
\]
Apply the specialization rule of Section~\ref{pre}, p.~\pageref{border}, now with parameter $u$.
On the projected $b$-space the matrix of this bracket divided by $u^2$ is integral in the
parameter and reduces to the old action of $[Dx,Dw]$. Its unique eigenvalue in an algebraic
closure of $k((u))$ is integral and reduces to the old eigenvalue, by taking a high two-power of
the matrix and reading a diagonal entry. Thus $u^{-2}B_u(x,w)$ has residue $B_{a+p,b}(Dx,Dw)$.
Unscaled entries similarly specialize to the old ones.

Choose a nonsingular four-dimensional complement to the old radical. Border its four rows and
columns by the row $x$ and the column $y$. The determinant must vanish by the rank-four
condition along the lifted switch. Divide the last row by $u^2$ and reduce. The upper left block
stays invertible, the last column is zero above its final entry, and that entry equals one. This
contradiction proves the exclusion at general position. Thus in either coefficient ring we
obtain $\eta=0$ after the permitted coordinate changes. This completes the proof of
Proposition~\ref{localprop}.
\end{proof}

\section{A single differential and a free module}\label{module}

\begin{result}[Descent of the direction module]\label{split}
Suppose $M_3=4h$ and the kernels $C_a$ are common. Set $E=\eps D$ and $n=\dim E$. Then $D$ is a
free direct summand of $T_R$ of rank $n\ge3$. If $n=3$ then $M=4h$. If $n\ge4$, or in the
one-variable case for every $n$, one simultaneous trace change gives $D=R\otimes E$ and
\[
 (\operatorname{gr}L)_a=z_a R\otimes\Lambda E_a\quad(a\ne0),\qquad
 M=h\,2^{n-1},\quad E_a=E\cap\ker a .
\]
\end{result}
\begin{proof}
Use the common centroid coordinates before making separate trace changes. For $x,y\in C_a$ the
bracket $q=[x,y]$ is in $H\cap Q_{\rm n}$. Let $F(q)$ be its bivector symbol, zero if it lies
deeper. For $U=\langle a,b,d\rangle$ independent, with local operator $L_U$ of
Section~\ref{three}, we claim
\begin{equation}\label{dettest}
 F(q)(b,d)=L_U(X_bY_d+X_dY_b),\qquad i_aF(q)=0 .
\end{equation}
We regard $F(q)$ as the image of $q$ in the first positive graded quotient $G_1/G_2$. To read
the symbol, bracket $q$ with a function-one lift at $b$ and evaluate its vector at $d$. The
resulting element at $b$ is in $C_b$ since the action of $q$ on $F_b$ is zero. Altering the lift
by an element of $C_b$ changes the bracket by an element of $G_1$, invisible in the vector
quotient. For $b\ne0,a$, the neutral element $q$ is a bracket of two generators of the section
and the test vector belongs to that section. The map to its simple quotient preserves the
function and the vector value being tested by (B). In particular the computation requires no
lift of an arbitrary neutral element from the quotient. In the normalized local model the
product of $x,y$ starts in degree two. The coefficient there after $\Delta_0$ is $\tau(X\wedge
Y)$ in normalized coordinates. Contracting gives the claim for a one-variable ring. With two
variables the normalized vectors are $\phi X,\phi Y$ and the test function is $\phi(u)$. The
output vector transported back is therefore the contraction of $u\tau(uX\wedge Y)$. Both cases
kill $a$, also when one test is on the original plane by the same local calculation. Line
translations have no effect on the vectors of $x,y$. The parity possibility was excluded at the
end of Section~\ref{local}.

Write $L_U(g)=u_U\tau(u_U g)$, $u_U$ of residue one and equal to $1$ in one variable. For fixed
$a,b$ choose $X=\rho W$ with $W\in E_a\cap E_b$ and $Y_b=1$. To realize $X$, lift $W$ to an
element of $D$ with that residue. Multiplication by $\rho$ kills all terms in the maximal ideal,
giving $\rho W\in D\cap\ker a=D_a$. This step does not require $W\in D$. The lift $Y$ exists by
the two free evaluations on $D_a$. Then
\[
 (i_b F(q))_d=u_{\langle a,b,d\rangle}W_d
\]
off the plane. When $n\ge4$ any two independent restrictions $d,e$ to $E_a\cap E_b$ allow
independent scalar values $W_d,W_e$. Comparing with $d+e$ by additivity identifies the three
$u$'s. Every outside restriction is nonzero by triple separation. Two proportional restrictions
can be compared through a third since the restrictions span the dual of a space of dimension at
least two. Three-spaces are connected by steps sharing a plane, obtained by replacing one basis
direction at a time to increase intersection with the target. Hence $u_U$ is constant for $n\ge4$.

For freeness we do not need constancy. Fix distinct nonzero $a,b$. For $\rho W\in D$, $W\in T$,
first subtract an element of $\rho E$ so that $W$ vanishes on $a,b$. This is possible because
evaluation on $E$ at $a,b$ is onto $k^2$. Apply \eqref{dettest} with $X=\rho W,Y_b=1$. Reduction
of $i_b F(q)\in D$ gives $W$, including on the plane. Thus
\[
 D\cap\rho T=\rho E .
\]
Lift a basis of $E$ inside $D$ and complete it to an ambient basis using a nonzero residue
determinant. Any nonzero intersection of $D$ with the chosen complement contains a nonzero
element killed by the maximal ideal, by taking its last nonzero ideal power. The socle of $T_R$
is $\rho T$, so the equality just proved puts that element in the first summand, a
contradiction. This proves the direct summand assertion.

Every nonzero-label $p$-symbol lies in $\Lambda_R^p D_a$. Indeed in a completed basis a
coefficient involving any complementary vector would survive as a complementary component after
$p-1$ contractions. Binary labels span the dual after extension to $R$. The condition $i_a P=0$
then removes one more basis direction by split evaluation. Thus $M\le h2^{n-1}$, which settles
$n=3$ since $M\ge4h$.

\minor{A single change on all oriented edges}
Assume $u_U=u$ is constant, including the one-variable case with $u=1$. The common derivation is
$\eta=L_U+\tau$, since the line translations used in Section~\ref{def} do not change it. In two
variables the two linear coefficients of $u$ fix the same substitution $\phi$ of
Section~\ref{local} everywhere. In one variable take $\phi$ to be the identity. In the original
common system of line coordinates, before the separate local translations, put
\[
 f'=\phi(uf),\qquad p'=\phi(p+\eta f),\qquad
 p=X_{a,b}(x),\quad p'=X'_{a,b}(x).
\]
On $C_a$ the vector change is simply $\phi X$. This is the dual change of the function
coordinate, since $\tau(\phi X_b\,\phi(uf))=\tau(X_bf)$. The shift on a line is preserved by
$\tau f'=\tau f$. Moreover
\[
 \{f',g'\}=\phi\bigl(u(\{f,g\}+\eta(fg))\bigr).
\]
Indeed the three trace terms on the left give $\tau(ufg)+\phi(uf)\tau g+\phi(ug)\tau f$. On the
right use $L_U(z)=u\tau(uz)$ and $u^2=1$. The extra $\eta(fg)$ cancels by Leibniz against the
changes to $p,v$, so the function law is preserved. The norm coefficient $k_\ell$ is also
unchanged, since $(f')^2=f^2$ and
\[
 (p')^2+\tau(p'f')=p^2+\tau(pf)+(\eta f)^2+\tau(f\eta f)
                  =p^2+\tau(pf)
\]
by Section~\ref{def}.

For the vector law, write $W=pg+vf+\{f,g\}$ and $r=X_{a+b,a}([x,y])$. Substitute the primed
inputs into the vector formula of \eqref{lineeq}, apply $\phi^{-1}$ to its output, and add
$r+\eta W$. Since $L_U\eta=0$, the remaining expression is
\[
 (\eta f)(\eta g)+\tau(f\eta g)+\eta\{f,g\}.
\]
It vanishes by the four-term identity of Section~\ref{three}. Thus the primed coordinates
satisfy the same complete line table.

Finally, on any three-space write the old defect at $b$ as $e_b g+\eta g$. The three added terms
sum to $\eta g$, so
$E'_b(g')=\phi(e_b g)=\phi(ue_b)g'$.
All the transformed derivation parts vanish simultaneously. The multipliers $e_b$ may still
depend on the three-space. Their removal is the subject of Section~\ref{global}.

In agreement with this edge calculation, testing a neutral symbol on two new function-one inputs
uses two old functions $u$, with $u^2=1$. For $g=X_bY_d+X_dY_b$ the new determinant is $\phi(g)$
and the transformed symbol is
\[
 F'(q)(b,d)=\phi(uL_U(g))=\tau(ug)=\tau(\phi(g)).
\]
We resume unprimed notation. Using $\rho W$ again yields $i_b F(q)=W$ without taking residue.
The subspaces $E_a\cap E_b$ span $E$ by taking a basis dual to binary restrictions. Hence
$D=R\otimes E$ by freeness.

Use $X=\rho V,Y=W$ for $V,W\in E_a$ in \eqref{dettest}. The neutral symbols include $V\wedge W$
and as $a$ varies these span $\Lambda^2 E$ by the same basis argument. Their graded brackets
with $z_b R E_b$ give all $z_b R\otimes\Lambda^2 E_b$ since $i_b(\Lambda^2 E)=E_b$. Indeed
$[v\wedge w,z_bY]=z_b(b(v)w+b(w)v)\wedge Y$, and $Y$ may have arbitrary coefficients in $R$.
Suppose $2\le p<n-1$ and the $p$-symbols are full. Write $c=a+b$ with $a,b$ independent and
choose dual vectors $v_a,v_b$ for their two restrictions, $D'=E_a\cap E_b$. Bracket $z_a v_b P$
with $z_b v_a Q$ for $P\in\Lambda^{p-1}D'$, $Q\in D'$. This gives $z_c(v_a+v_b)PQ$. Replacing
$v_a Q$ by any bivector of $D'$ gives the other summand $z_c\Lambda^{p+1}D'$. Arbitrary $R$
coefficients may be put in either input. These span the full next degree because
$E_c=k(v_a+v_b)\oplus D'$. Induction proves the assertion.
\end{proof}

No comparison of two proportional outside directions was used without an intervening independent
direction. When $n=3$ with two variables the argument only gives $M=M_3=16$ and freeness. The
separate local construction is retained there.

\section{Simultaneous translation on all planes}\label{global}

\begin{result}[Simultaneous translation]\label{translations}
Suppose the function quotients agree and every operator $L_U$ in that common coefficient system
is $\tau$. A single translation on each line makes all $k_\ell$ zero and all vector coordinates
additive. This includes $n=3$ whenever the stated operator condition holds.
\end{result}
\begin{proof}
Start from \eqref{lineeq}. Choose one lift $v_a$ of function one at every nonzero label. Set
$u_{ab}=X_{a,b}(v_a)$ for distinct labels and temporarily put
\[
 X_b=X_{a,b}(x)+u_{ab}f,\qquad X_0=0,\quad X_a=\tau f .
\]
Here $u_{ab}=u_{a,a+b}$. Since $\eta=0$, each local defect is just $e_a f$, and testing on $v_a$
shows the new coordinates are additive. Put $s(a,b)=u_{ab}+u_{ba}$, zero on diagonal and zero
inputs. Then
\[
 f([x,y])=X_bg+Y_af+\{f,g\}+s(a,b)fg.
\]
The three edge values of $s$ on a line sum to zero since the two contributions from each first
vertex are equal. Within each three-space the normalized coordinates of Section~\ref{def} differ
from the temporary ones by $fl_a$. Indeed both changes from the initial line table are
multiplications on the function coordinate, and setting $f=1$ expresses $l_a$ as the difference
of two additive vectors with the same value at $a$. In particular $l_a(a)=0$. Hence locally
$s(a,b)=l_a(b)+l_b(a)$. We must prove this globally.

\minor{One number on each four-space}
Write
\[
 C(a,p;b,d)=\sum_{i\in(a,p,a+p)}\sum_{j\in(b,d,b+d)}s(i,j)
\]
using lists with repetitions. This double difference vanishes for dependent quadruples by the
local expression. Fix $x\in C_a$. For $b\ne0,a$ take a function-one lift $y_b$ with temporary
vector $Y$, chosen once for each $b$. Set
\[
 A(b,d)=X([x,y_b])_d+X_bY_d+Y_a X_d,\quad
 A(0,d)=0,\quad A(a,d)=\tau X_d .
\]
This is additive in $d$. In a local normalized system, \eqref{mix2} shows
\[
 A(b,d)=P_x(b,d)+X_b(l_{a+b}(d)+l_b(d))+X_d l_b(a)
\]
with $l_0=0$, also valid at $0,a$. For $b=a$ this uses $P_x(a,d)=\tau X_d$. Symmetry of $P_x$
and local additivity give
\[
 A(b,d)+A(d,b)=X_b(s(a+b,d)+s(b,d))
                 +X_d(s(a+d,b)+s(d,b)).
\]
Although the individual $l_i$ are only local, this last identity contains solely the globally
defined $A,X,s$. Thus it holds for every $b,d$, using the three-space generated by $a,b,d$ or
any extension if their span has smaller dimension. Take the double difference in $b,p$ and
$d,e$. The left side vanishes and the right is
\begin{align*}
 &X_b(C(a,b;d,e)+C(a,b+p;d,e))\\
 +{}&X_p(C(a,p;d,e)+C(a,b+p;d,e))\\
 +{}&X_d(C(a,d;b,p)+C(a,d+e;b,p))\\
 +{}&X_e(C(a,e;b,p)+C(a,d+e;b,p)).
\end{align*}
Take $p=d$ for independent $a,b,d,e$. For any function its second difference satisfies
\[
 C(a,b;d,e)+C(a,b+p;d,e)=C(a+b,p;d,e)+C(b,p;d,e).
\]
At $p=d$ both terms on the right vanish. In particular $C(a,b+d;d,e)=C(a,b;d,e)$ and
$C(a,d+e;b,d)=C(a,e;b,d)$. The $X_b,X_e$ terms vanish. Since $C(a,d;d,e)=C(a,d;b,d)=0$, we get
$X_d(C(a,b;d,e)+C(a,e;b,d))=0$.
Use $X_d=1$. The within-pair transpositions, interchange of the pairs and this equality generate
the full permutation symmetry of the four entries. Adding one basis index to another preserves
$C$ within a pair, hence everywhere. Thus inside each four-space $W$ it has a single value
$\lambda_W$ on bases.

\minor{Integrating a zero double difference}
Restrict to $W$ and write $\lambda=\lambda_W$. Add $\lambda$ to $s$ on distinct nonzero pairs to
obtain $s'$. Complementary planes contribute nine such pairs and intersecting planes contribute
eight or six. If either list defining the difference contains a zero and a repeated entry, its
terms cancel directly. Thus all double differences of $s'$ vanish. On a binary basis choose
$l_i(i)=\lambda$ and choose $l_i(j)+l_j(i)=s'(i,j)$ for distinct basis elements. For nonbasis
points prescribe $l_a(i)=s'(a,i)+l_i(a)$ and extend all rows additively, $l_0=0$. After
subtracting the symmetric sum the remainder vanishes against every basis element. Any
first-variable second difference of it is additive in the other variable, hence zero. The
remainder itself is now additive in the first variable and therefore zero. Consequently
\[
 s'(a,b)=l_a(b)+l_b(a),\qquad l_a(a)=\lambda\quad(a\ne0).
\]
Indeed summing along a line gives the sum of its three diagonal values equal to $\lambda$, so
the diagonal plus $\lambda$ on nonzero points extends additively and vanishes on the basis.

Change $X$ within $W$ by $fl_a$. Now $X_a=\tau f+\lambda f$, and on distinct nonzero points the
function product is
\[
 W_{ab}=X_b g+Y_a f+K(f,g),\qquad K(f,g)=\{f,g\}+\lambda fg.
\]

\minor{Why the diagonal defect vanishes}
For three distinct nonzero labels let $U_{ab}$ be the new vector of their mixed bracket at
$a+b$. Consider
\[
 \sum_{\rm cyc}\big((U_{ab})_d\,l+Z_{a+b}W_{ab}+K(W_{ab},l)\big).
\]
It is zero on independent triples by Jacobi. For $d=a+b$ this is a formal expression, with each
term equal to $(\tau+\lambda)(W_{ab}l)$ by the two diagonal formulas. Also $\sum
W_{ab}l=\tau(fgl)$, since additivity combines the two occurrences of each vector, the six
$\lambda$ contributions cancel, and the remaining terms are the second-order Leibniz expansion.
Thus the sum is $\lambda\tau(fgl)$ on dependent triples. No equal-label product has been
assigned a fictitious function.

Choose complementary binary planes $A,B$ in $W$ and the graph $P$ of an isomorphism $A\to B$.
The three planes are pairwise disjoint off zero. In particular every pair that is multiplied to
form $W_{ab}$ or $U_{ab}$ consists of distinct nonzero labels. Choose lifts at their nonzero
points with functions respectively $f,g,l$, fixed at each point. Sum the preceding expression
over all $27$ triples. The $U$ term vanishes by additivity in the outside label. In the last
term both vector contributions sum to zero by additivity, as does $Z_{a+b}K(f,g)$ in the middle
term. Of the remaining products, $X_b Z_a g$ sums to zero over $b$. The term $X_b Z_b g$ from
$Z_{a+b}W_{ab}$ occurs again in $X_{b+d}W_{bd}$ on that very triple. Explicitly, the entire
coefficient of $g$ from these two vector products is $Z_{a+b}X_b+X_{b+d}Z_b=Z_aX_b+X_dZ_b$,
whose sum over the nonzero $b$ in $B$ is zero. The same two cancellations dispose of all cyclic
terms and their transposes. Finally $27$ is odd so the three terms involving $K$ alone retain
coefficient one. Exactly three triples are dependent, one for each nonzero point of $A$. Therefore
\[
 \sum_{\rm cyc}K(K(f,g),l)=\lambda\tau(fgl).
\]
Set $g=l=1$. The first and last terms cancel, leaving $\{\lambda,f\}+\lambda^2 f=\lambda\tau f$.
At $f=1$ this gives $\lambda^2=0$. With one variable use $f=t$ to get $\lambda=0$. With two use
$t_1,t_2$ to kill both partials of $\lambda$, hence $\lambda$ is scalar and zero.

Thus every double difference vanishes on $\Gamma$, also for $r=3$. The basis integration just
proved works in every dimension with $\lambda=0$. Now $u_{ab}+l_a(b)$ is unchanged by swapping
$a,b$ or replacing $b$ by $a+b$. It is the multiplier of a genuine single translation on each
line. These translations make the coordinates additive. Finally every point sum of the three
$k_\ell$ in any three-space is zero by the square identity. Translating each line by
$\sqrt{k_\ell}$ removes all scalars without changing additivity on any three-space, by
additivity of square roots. This proves the theorem.
\end{proof}

\section{Exterior models with coefficients}\label{reverse}

\minor{The hypotheses of the lifting theorem are now consequences}
For row 7, and for row 9, Sections~\ref{overlap} and \ref{module} give common quotients and a
single normalized operator. Section~\ref{global} gives a single set of additive coordinates. Set
$f=0,X=\pi$ on $H$. At distinct nonzero labels the model function is exactly the second formula
of \eqref{lineeq}. At $a$ the model vector is the expression computed after \eqref{cycD} with
$L_*=\tau$. By \eqref{lineeq} with $k_\ell=0$ it is the actual value. The calculation at $b$
follows by exchange. For equal nonzero labels the function is zero after the neutral correction.
The model vector $\tau(Xg+fY)$ vanishes at $a$ because $\tau((\tau f)g+f\tau g)=2(\tau f)(\tau
g)=0$. The true vector vanishes there by the polar. For $h\in H$ and a nonzero input of label
$b$, the function is $b(\pi h)g$ on both sides by the action on $F_b$. The vector difference is
killed by $b$ because the two functions agree and the output has the contraction rule. Two
neutral inputs satisfy both tests trivially. Theorem~\ref{filterthm} now gives an embedding with
a closed $F$. These checks use the two separate contractions in degree one.

\minor{A presentation retaining only a graph at each nonzero label}
Choose $E\subseteq T$ of dimension $n$ with every independent binary triple still independent on
$E$. Use $R=k[t]/(t^2)$ and $3\le n\le r$ in row 7. Use $R=k[t_1,t_2]/(t_1^2,t_2^2)$ and $4\le
n\le r$ in row 9. Take $F=1+\sum_{j=3}^r F_j$ with $F_j\in R\otimes\Lambda^jT$ and $\tau F_j=0$,
and let
\[
 K_a(T)=\ker(i_a+\tau:R\otimes\Lambda T\to R\otimes\Lambda T)
 \quad (a\ne0).
\]
Fix $w_a\in E$ with $a(w_a)=1$. Take $T_a=E_a\oplus Z_a$ for a complement inside $\ker a$. There
is a linear isomorphism
\[
 R\otimes\Lambda T_a\longrightarrow K_a(T),\qquad
 U\longmapsto U+w_a\tau U.
\]
Indeed use the decomposition into terms without and with $w_a$. The cycle condition says the
second coefficient is $\tau$ of the first, and $\tau^2=0$. It preserves the lowest degree. In
these coordinates choose a graph from $R\otimes\Lambda E_a$ into the sum of terms containing a
factor in $Z_a$, by any $k$-linear map strictly increasing exterior degree. Let $V_a$ be its
image in $K_a(T)$. Require only the mixed inclusions
\[
 \Delta_{a+b}(F V_a V_b)\subset V_{a+b},\qquad a,b\ne0,\quad a\ne b .
\]
These are explicit finite coefficient equations, obtained by projecting onto the domain and
comparing the other component with its graph value. For $E=T$ there are no graph parameters.

The image supplied by the lifting theorem has exactly this form. The filtration by exterior
order at least $p$ agrees on the image with $G_{p-1}$. Here the assertion is made on all labels
at once and $G_i$ is the filtration of Section~\ref{symbols}. For $p=1$ this is the definition
of $f$, for $p=2$ it is the kernel of the vector test on $G_0$. At a greater order, bracket with
a unit-function lift. The leading term at order one less is contraction, and some label detects
every nonzero leading term. For a term of order $p\ge2$ its own function is zero, so no neutral
correction is made. More explicitly, if the term has label $a$ and leading tensor $P$, the cycle
condition gives $i_aP=0$. The order $p-1$ term of its bracket with a function-one lift at $b$ is
$(i_a+i_b)P=i_bP$. Some nonzero $b$ detects $P$, necessarily with $b\ne a$. This proves that an
element in $G_{p-1}$ of exact order $p$ cannot belong to $G_p$. Conversely brackets decrease
order by at most one. Induction proves equality and identifies the symbols by successive
contractions. For each nonzero label $a$, Theorem~\ref{split} identifies this initial space with
$R\otimes\Lambda E_a$. Projection onto this summand is a filtered isomorphism by finite
induction, and the other projection strictly increases degree. Thus the graph is forced in these
splittings.

\minor{An independent plane check for every graph}
There is a direct calculation of the return map for the retained differential $i_a+\tau$,
including when a graph has higher-degree components outside $E$. Fix two distinct nonzero labels
$a,b$ and choose $A,B\in E$ dual to them. Write
\[
 T=kA\oplus kB\oplus W,\qquad W=T_a\cap T_b .
\]
On the three labels $a,b,c=a+b$ filter by the number of factors from $W$. Neither contraction
lowers this number. The degree-zero term of $F$ for this filtration is $1$ since every exterior
tensor of degree at least three contains a factor in $W$.

For an input at $a$ let $f$ be its function and $p=X_b$ its vector evaluation. Its term without
$W$ factors is, by the cycle equation,
\[
 f+A\tau f+Bp+AB\tau p.
\]
For each fixed $W$-monomial of the lowest order of an input at $b$, its coefficient has the
corresponding form $g+B\tau g+Av+AB\tau v$. Their product followed by $\Delta_c$ has function
and $A$ coefficient
\[
 pg+vf+\{f,g\},\qquad pv+g\tau p+f\tau v+\tau(fv).
\]
For example, the $AB$ coefficient before applying $\Delta_c$ is
$g\tau p+f\tau v+(\tau f)(\tau g)+pv$ and the trace of the $A$ coefficient is $(\tau f)(\tau
g)+\tau(fv)$. These two terms give the displayed $A$ coefficient. The dual pair for $a,c$ can be
taken to be $A+B,B$, so the coordinate of the intermediate result at $a$ is unchanged. The next
action uses $p+\tau f$ in place of $p$. By Lemma~\ref{twopasses}, the return is the scalar
\[
 q_{a,b}(x)=p^2+\tau(pf)
\]
on each successive quotient. Equivalently, $(\ad x)^2-q_{a,b}(x)I$ raises the number of $W$
factors on the entire block at $b$. This proof also applies on invariant subspaces with the
induced filtration. There is no assumption that the graph splits over the plane. The polar has
rank $2h$ because the graph maps onto $(f,p)\in R^2$ by lifting a function and then adjusting
the vector in $R E_a$, and $\tau$ gives a perfect pairing.

\begin{prop}[Reverse construction]\label{back}
With the indicated mixed inclusions, take the generated algebra in \eqref{target} and quotient
by its center. The output is ordinary simple, has nonzero multiplicity $h2^{n-1}$ in the given
grading and has absolute rank at least $r$. The same conclusions hold for the full local models
of Section~\ref{local} in dimension three with block size $4h$.
\end{prop}
\begin{proof}
The neutral space generated is the span of same-label brackets. By Jacobi each of these
preserves $V_b$ for any other label. To prove mixed surjectivity, choose $X\in E_a$ with scalar
coefficients and $X_b=1$, possible by independence of the restrictions. Take a lift of $X$ with
zero function. Its leading action on a lowest term $P$ at $b$ is $P+X i_aP$ since $i_bP=0$. In
the return the formula is the same because $X_{a+b}=1$ and the acting label is still $a$. The
square of $P\mapsto P+X i_aP$ is the identity, as $i_a X=0$, $i_a^2=0$ and $X^2=0$. Thus the
return induces the identity in the associated graded space. This proves surjectivity and
invertibility on the filtered spaces. Express $V_a$ by such products of two other blocks to
prove stability there too. Jacobi then closes the neutral span under commutation. This proves
that the chosen blocks do not grow upon generation.

A same-label bracket has vector $\tau(Xg+fY)$ with scalar coefficients. In \eqref{target} it has
zero function. In the raw local construction its possible constant is scalar when $L_*=\tau$ and
is absent when $L_*=0$. We now explain how that scalar is removed from the action. More
precisely, for $L_*=\tau$ embed the raw model into the algebra of cycles whose neutral function
is in $k$, before the central quotient of Proposition~\ref{liekernel}. Here $F$ is central since
$\Delta_0 F=0$ and $\Delta(F^2 Q)=\Delta Q=0$ on cycles. In two variables $F$ need not belong to
$\im\Delta_0$, since $\lambda$ can have a nonzero linear term while every coefficient of an
element of $\im\Delta_0$ is scalar. Subtracting the scalar times $F$ in the larger algebra
leaves the action on the generated subalgebra and the vector part unchanged. Thus a neutral
element with vector $U$ acts on each nonzero block with leading scalar $U_b$. In fact $U$ has
scalar coefficients, so $\Delta_b(UQ)=U_bQ+U\Delta_b Q$ for a cycle $Q$ when the differential is
$i_b+\tau$. After subtracting this scalar action, terms involving a higher component of the
neutral lift or of $F-1$ raise exterior degree. For action on the neutral block subtract the
scalar multiple of $F$ from both inputs in the larger cycle algebra. They now start in degree at
least one, and $\Delta_0=\tau$ does not lower degree. Hence each application strictly raises the
order of the positive-degree part, and the removed central part is killed. This proves
nilpotence on that block.  For the parity differential the scalar vector identity used in
Section~\ref{local} gives the same conclusion. For distinct labels $b,d$, possibly zero, choose
$a\ne0,b+d$ and take a vector lift with $X_{b+d}=1$ and a same-label function lift with
$f=\rho$. Their bracket separates $b,d$ since the difference of the two eigenvalues is
$\tau(\rho)=1$. High two-powers are exactly scalar on every block and zero on the neutral part.
These scalar functions are additive by mixed surjectivity. They have trivial common binary
kernel, so a general linear combination avoids zero at every nonzero label.
Proposition~\ref{moore} gives the whole label torus, also after passing to the central quotient
since the nonzero blocks survive. Already before quotienting, high powers preserve every
ordinary ideal and separate all blocks. Polynomial interpolation in their general linear
combination therefore makes each ideal graded, even though it need not have been defined by the
grading. Every central vector belongs to the joint zero space and is neutral.

An ideal properly containing the center must meet some nonzero block. Otherwise it kills the
generators. By successive brackets with function-one lifts, lower a positive leading degree by a
contraction which is nonzero and whose label differs from the current one. This gives an ideal
element of nonzero function $f$ at some $a$. Bracket it with a vector lift there. The vector
lift has zero function, and its value $X_b$ at any fixed $b\ne 0,a$ ranges over $R$ by the
independent restrictions of $a,b$ to $E$. Perfection of the trace makes it possible to arrange
$\tau(fX_b)\ne0$. The resulting operator is invertible at $b$. Thus the ideal contains that
entire block, whence all blocks by mixed surjectivity. This proves simplicity after the central
quotient. No nonzero block was lost.
\end{proof}
A simple source equals the subalgebra generated by its nonzero blocks, so the embedding recovers
it exactly under this reverse construction. In the two-variable case quotienting all neutral
cycles by one scalar direction and then assuming every class has zero function would enlarge the
construction incorrectly. We always use the restriction in Proposition~\ref{liekernel}.

\section{Gluing over binary three-spaces}\label{gluing}

We isolate the part of the gluing argument that needs no choices of a common coefficient
algebra. In particular it does not presume that the function hyperplanes in two local models
agree. It concerns the case where transporting the nonzero blocks requires no quotient of those
blocks.

\begin{result}\label{gluethm}
Let $r\ge3$ and let finite-dimensional nonzero spaces $V_a$ be given for all nonzero labels. For
each binary three-space $U$ take a finite-dimensional $U$-graded ordinary simple algebra $K^U$
generated by its nonzero blocks and linear isomorphisms $V_a\to K^U_a$ for nonzero $a\in U$.
Assume $[K_a^U,K_b^U]=K_{a+b}^U$ for every pair of distinct nonzero labels in $U$, where
brackets of subspaces denote linear span. Each individual equal-label bracket must act with one
eigenvalue on each nonzero block. For any two different labels in $U$, including zero, require
that some such bracket separates their eigenvalues, counting the value at zero as zero.

The transported mixed products $x*y$ are independent of the three-space containing their two
labels if and only if there exists a centerless graded Lie algebra generated by the $V_a$ with
these nonzero blocks and products, in which the subalgebra generated over each $U$ has central
quotient $K^U$ by the specified identifications. It is unique up to the identity on the $V_a$
and is ordinary simple. Its absolute rank is at least $r$.
\end{result}
\begin{proof}
Necessity follows by transporting the given mixed products. For sufficiency put $V=\bigoplus
V_a$. If $x,y\in V_i$ define the operator $D_{x,y}$ on $V_b$, $b\ne i$, by
\[
 D_{x,y}w=x*(y*w)+y*(x*w).
\]
On $V_i$ temporarily use the local action of the equal-label bracket in a three-space containing
$i$. If two such spaces share a second independent label $b$, both actions agree on
$V_b,V_{b+i}$ by the displayed formula and hence on their spanning products $V_i$ by the
derivation law. Otherwise join them by the span of $i$ and one additional label from each space.
Thus $D_{x,y}$ is well defined on all blocks. The intermediate three-space in the latter case
meets both given spaces in a plane. In particular every linear relation among the spanning
products is respected. It is a derivation of the mixed products, since the labels $i,a,b$ fit in
one three-space.

For $v,w\in V_j$ and $D=D_{x,y}$,
\[
 [D,D_{v,w}]=D_{Dv,w}+D_{v,Dw}.
\]
Indeed expand the formula on each $V_b$, $b\ne j$. Terms in which $D$ reaches the input cancel
in pairs, leaving the two differentiated entries. Both sides are derivations of mixed products,
giving the equality also on $V_j$. Thus the span $H$ of the $D_{x,y}$ is closed under
commutators. Use $H$ as the neutral block with this action and commutator bracket. Put
$[x,y]=D_{x,y}$ at equal labels, and use the given products otherwise.

This definition gives a bracket on the direct sum of the given spaces and the actual operator
space $H$. It therefore imposes no choice of representatives of $H$ in the local algebras.
Alternation holds by the local formulas. Jacobi with a neutral entry follows from the derivation
rule, the commutator relation and the representation on $V$. On three nonzero labels with
nonzero sum, including a repeated label or three equal labels, Jacobi takes place inside one
local algebra. Every intermediate neutral element in this test occurs as the action of a single
equal-label bracket, for which we proved agreement even on its own block. With zero sum the
Jacobi expression belongs to $H$. To evaluate on any fourth block $V_b$, put the two-dimensional
span of the original labels and $b$ into a three-space. In detail, if $c=a+b$ then for $x\in
V_a,y\in V_b,z\in V_c$ we must check the operator
\[
 D_{x*y,z}+D_{y*z,x}+D_{z*x,y}.
\]
Each summand evaluated on a vector of any fixed block is the action of the corresponding local
bracket in one common three-space. Local Jacobi makes this value zero. In particular, a separate
compatibility assumption on four independent labels is unnecessary. Faithfulness of
$H\subseteq\operatorname{End}V$ proves the identity. This fourth-block test is needed since
agreement of the mixed tables supplies no preassigned common neutral space.

For a fixed $U$, the section generated by its nonzero labels has neutral part spanned by their
equal-label brackets by the commutator rule. Map these to the corresponding local brackets. Any
relation among the operators acts as zero on the local generators, so the corresponding local
element is central and vanishes by simplicity. Conversely a relation holding locally acts as
zero on all those generators and hence gives an element central in the generated section. The
map on the neutral span preserves brackets by the displayed commutator identity and the local
derivation law. Its action on the generators is the prescribed one, so it preserves all
remaining brackets. Thus the section maps onto $K^U$ with central kernel in degree zero. The
converse inclusion of its center in the kernel follows from $Z(K^U)=0$. Any centerless
completion generated by the blocks must have faithful neutral action, and that action is forced
by the formulas already proved. This gives uniqueness.

High two-powers of $\ad D_{x,y}$ are scalar on each block by the single-eigenvalue condition.
They kill $H$ since they act there by commutation with a block scalar. The separation hypothesis
puts each ideal in graded form by interpolation. These scalar functions are additive on labels
by the derivation rule and mixed surjectivity. Their common binary kernel is zero. Taking a
general linear combination with no nonzero binary zero and applying Proposition \ref{moore}
supplies rank $r$ in the envelope.

For clarity, the hypotheses on eigenvalues have global force. For fixed $x,y\in V_i$, each block
$V_b$ is tested in a space containing $i,b$. To separate two labels choose one three-space
containing them and use the separating bracket there. Its global action agrees on the two blocks
by construction. An ideal supported at label zero kills all the generators, hence vanishes. An
ideal meeting $V_a$ nontrivially intersects each section through $a$ in an ideal with nonzero
image in its simple quotient. Thus the image is the entire local algebra. The kernel being
neutral, gradedness gives every block in the section. Every pair of labels lies in some such
section. This proves ordinary simplicity and in particular centerlessness.
\end{proof}

\minor{How to apply the construction}
For $m=4,M=6$ use Section~\ref{six} on each three-space $U$ with $E=T_U$ and $v=0$. Indeed then
$R\otimes E$ is the whole space of directions and the quotient class of $v$ is zero. For
$m=8,M=16$ use the trace-zero local parameters in Proposition~\ref{localprop}. In this case the
ordinary local model is the central quotient in that proposition. It is simple for every
indicated $\lambda$ by Proposition~\ref{back}. Use all three-spaces with isomorphisms on their
nonzero blocks. Require equal mixed products on intersections. The mixed exchanges and the
separating self-brackets were proved for the fields in Section~\ref{six} and for the kernels in
Proposition~\ref{back}. Hence the gluing theorem applies. Conversely whenever $M=M_3$, the map
to every simple three-quotient is an isomorphism on each nonzero block. Those identifications
give precisely the common mixed products of the original algebra. This explains why having no
common function quotient is harmless at these endpoints.

\section{The scope of the family theorem}\label{finish}

\begin{proof}[Assembly of the proof of Theorem~\ref{recognition}]
Proposition~\ref{minrank} and Theorem~\ref{ranktwo} give row 1 and leave $r\ge3$.
Theorems~\ref{dich} and \ref{orthothm} settle row 2 and leave the full branch. A general full
marking has a uniform table by Section~\ref{pre}. If $M=m$, use
Proposition~\ref{planesrowthree}. If $m=1<M$, the outside pairing has rank at most four. A
nonzero derivative gives scalar exterior coordinates. Without derivatives, rank two gives fields
or compatible two-dimensional blocks. Rank four gives either the scalar exterior coordinates or
a five-dimensional quotient with a volume form. Sections~\ref{rowfour} and \ref{scalar} supply
the models and their converses for row 4. The earlier exclusion of multiplicity eight in
Section~\ref{front} is confined to the alternating support branch at rank at least three. It is
the divisibility $2^m\mid4m$ on four outside blocks there that excludes $m=8$. In a simple
rank-two plane the relevant divisibility was $2^{m/2}\mid 2m$, with equality for $m=8$. There is
consequently no such exclusion for a full-branch plane quotient.

For $m>1$ with a proper plane kernel put $h=m/2$. Sections~\ref{inc}--\ref{first} give
\[
 \begin{array}{c|c|c}
 m & M_3 & \text{image of the first positive coordinate}\\\hline
 2&3&0\\
 4&6,\ 8&0,\ R\ \text{respectively}\\
 8&16&R
 \end{array}
\]
There is no missing intermediate value. The ideal calculation (B) makes $M_3-3h$ an integer in
$[0,h]$. The boundary argument makes it zero for $h=1$, divisibility excludes one for $h=2$, and
the external representation makes it four for $h=4$. Section~\ref{overlap} gives the following
implications.
\[
 \begin{aligned}
 h=1&\ \Longrightarrow\ \text{common function quotients},\\
 h=2,\ \text{failure of common quotients}&\ \Longrightarrow\ M=M_3=6,\\
 h=4,\ \text{failure of common quotients}&\ \Longrightarrow\ M=M_3=16.
 \end{aligned}
\]
In particular, the two endpoint constructions do not need to decide which choices of local
models admit global function quotients. Proposition~\ref{rowfivefields} gives row 5. When
$m=4,M_3=6$, Section~\ref{six} gives row 6, gluing at $M=6$ and using the global field for $M>6$.

In the remaining cases $M_3=4h$. For $h=4$ and $M=M_3$, use Proposition~\ref{localprop} with its
trace-zero volume coefficient and Theorem~\ref{gluethm}. This gives row 8 whether or not the
function quotients agree. Otherwise they agree. Theorem~\ref{split} gives the directions and the
simultaneous operator, since $n=3$ implies $M=4h$. Theorem~\ref{translations} gives common
vector coordinates. Section~\ref{reverse} verifies the hypotheses of Theorem~\ref{filterthm} and
recovers a filtered graph. Its block size is
\[
 M=h\,2^{n-1}=
 \begin{cases}
 2^n&\text{in row 7},\quad 3\le n\le r,\\
 2^{n+1}&\text{in row 9},\quad 4\le n\le r .
 \end{cases}
\]
Proposition~\ref{back} proves the converse using the leading action and the perfect coefficient
pairing. These implications cover every source because $m\le M_3\le M$, and the dichotomy and
plane theorem exhaust the possible supports and values of $m$. Conversely each construction
above has ordinary simplicity proved in the indicated section, including the use of
Theorem~\ref{gluethm} for the two endpoint constructions. No implication from the converse back
to genericity of a chosen marking is needed.
\end{proof}

\minor{The role of rank in the reverse direction}
A list of ordinary Lie algebras can contain the same isomorphism class more than once. The table
uses a maximum marking for recognition. The grading chosen for a construction need not have been
proved general. This distinction is important for the local two-variable parameters and for
filtered subspaces.

To extract the algebras of prescribed absolute rank $r$, use the following additional finite
test on the table with input dimension $r$. Compute the restricted envelope by adjoining squares
of a basis and commutators until the span stabilizes. For a basis $p_i$ of the resulting algebra
take $Z=\sum t_i p_i$ with independent indeterminates and form
\[
 C(Z)=
 \left(\operatorname{vec}(Z^{2^j}),\ldots,
 \operatorname{vec}(Z^{2^{j+r}})\right),\qquad 2^j\ge\dim L .
\]
Require the first $r$ columns to have rank $r$ and the full matrix to have rank $r$ over
$k(t_i)$. The equivalence is Proposition~\ref{moore}, since the first powers up to the dimension
of their eventual span are independent. Coverage at each prescribed rank follows from the use of
a maximum marking in the forward argument. This criterion is a polynomial test. If the generic
full matrix has rank exactly $r$, all its $(r+1)$-minors vanish identically, whereas some
$r$-minor of the first $r$ columns is nonzero on a dense open. Conversely a single element of
power rank greater than $r$ has independent first $r+1$ columns by the Moore calculation, giving
a nonzero polynomial minor. This uses ranks of matrices with polynomial entries over the
rational function field, without applying a Jordan decomposition over that field.

The theorem does not assign unique parameters. It does not assert that different graph subspaces
give nonisomorphic ordinary Lie algebras, or that the extra rank test is redundant in a theorem
prescribing rank for every input.

\minor{Consequences at multiplicity eight}
Suppose a general marking is in the full branch and its plane multiplicity is eight. At rank two
there is just the orthogonal quotient on p.~\pageref{matrixeight}. At higher rank the argument
gives the following necessary alternatives for the block dimension. The case $M=8$ goes to row
3. A drop from $M$ to the plane forces $M_3=16$. Hence at rank three the only size in this
latter case is $16$. At rank four the only possible sizes with a drop are $16$ and $32$. More
generally a strict increase after a three-section forces $32\le M\le 2^{r+1}$, with $M$ a power
of two. These are necessary bounds. They do not assert existence for each input rank and size.

Three different dimensions enter this conclusion. The $16$ in Section~\ref{sec} is the dimension
of two blocks of a plane. The $16$ in the ordered-monomial argument of Section~\ref{inc} is the
dimension of a commutative algebra of operators on a coset module. Only after evaluation and the
calculation of the image ideal in Section~\ref{first} do we get $M_3=16$, the dimension of one
surviving block in a three-section. In particular the orthogonal example alone implies no
assertion about the last two rows.

\minor{Reproducibility}
For the $26$-dimensional case, the accompanying matrix calculation reads the coordinate table in
Section~\ref{sec} directly from the source. It constructs the $8$ by $8$ operators over $\mathbb
F_2$, reduces modulo $I_V$, and separately uses the Zorn product with its two polar adjoints.
The comparison involves $26^2$ ordered brackets. The program also checks the $\binom{26}{3}$
Jacobi triples of distinct basis entries and the squares of all $3\cdot 2^8$ binary block
vectors. The structure constants are binary and the change of basis is invertible over the prime
field, so the bracket comparison extends by bilinearity. Elimination of $N$ in the forward
direction is the argument of Section~\ref{sec}.

The accompanying calculations check the two-dimensional local table of Section~\ref{rowfour} by
clearing denominators over a polynomial ring in characteristic two. They also evaluate Jacobi on
a basis for the five-dimensional quotient model over the prime field and for two scalar exterior
models. The coefficient calculations separately test the plane identities, centroid equations,
translations and local operators. An additional coefficient calculation tests the Jacobi
obstruction in Proposition~\ref{localprop} for both differentials over the dual numbers and the
ordinary differential in two variables. More explicitly, write $\lambda=\sum\lambda_i t^i$ in
the square-free monomial basis. In the raw product the coefficient of $\lambda_i$ has exterior
order at least two, so a second volume correction on that output is zero. The Jacobi sum is
therefore affine in the $\lambda_i$. The program compares its constant and linear coefficients,
even for nonzero $\tau\lambda$, with those of $(\tau\lambda)\Delta(\omega pqv)$ on a basis of
the full images of $\Delta$. An independent polynomial calculation for Section~\ref{module}
takes the coefficients of $f,g,p,v$ and $A,B,k_\ell$ as nineteen indeterminates over $\mathbb
F_2$. It expands both sides of the changes in the complete line law in the basis
$1,t_1,t_2,t_1t_2$, including the output vector, orientation shift and quadratic form. The proof
of the classification proposal makes no inference from finite samples.

\section*{Declaration of AI use}
OpenAI's ChatGPT and Codex were used extensively to develop the proposed
classification and to generate, critique and revise substantial parts of the
proofs, including the argument for root multiplicity eight. These tools also
helped locate references, draft and edit the manuscript, and write and run the
accompanying Python scripts. The scripts check selected identities and examples.
The AI-assisted review does not constitute independent peer review or formal
verification of the classification. The authors remain responsible for the
mathematical claims, citations and code.

\end{document}